\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=26mm,left=26mm,right=26mm,headheight=14pt,headsep=9mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{242424}
\definecolor{body}{HTML}{000000}
\usepackage{etoolbox}
\definecolor{quiet}{HTML}{494949}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Rational primes of prescribed order in varying number fields},pdfauthor={Mack Grenfell},pdfsubject={Multiplicative orders and rational primes},bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\patchcmd{\section}{\bfseries}{\bfseries\color{ink}}{}{}
\patchcmd{\subsection}{\bfseries}{\bfseries\color{ink}}{}{}
\pdftrailerid{}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{ink}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\ff}{\mathfrak f}
\newcommand{\fw}{\mathfrak w}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fc}{\mathfrak c}
\newcommand{\fl}{\mathfrak l}
\newcommand{\N}{\mathrm N}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\logstar}{\log^*}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\axis}[1]{\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\color{body}
\thispagestyle{plain}
\begingroup
\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Rational primes of prescribed order\\
in varying number fields\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize\color{quiet}16 December 2026}\par}
\endgroup
\vspace{10pt}

\noindent\begingroup\small\textbf{Abstract.}
Let $\alpha$ be a nonzero algebraic number of infinite order, and let
$m$ be the least degree of a positive power of $\alpha$. At each prime
ideal where $\alpha$ has residue order $n$, weight its log norm by
its multiplicity in $\alpha^n-1$. For every $\eps>0$, outside a common
set of $O_\eps(N^{1/(56e^2\log 2)+\eps})$ orders in $[N,2N]$,
asymptotically all this weight lies over rational primes exceeding
\[
 n\exp\!\left((1+o(1))\frac{z}{14e^2\log z}\right),
 \qquad z=\frac{\log n}{m}.
\]
This holds unconditionally and uniformly for all bases of degree at most
$(\log n)^{0.18}$, including those with an inverse conjugate up to torsion.
We obtain the full fourth coefficient in the exponent. For odd $m$
there are no exceptions. A smaller cutoff holds at every large order
in bounded degree. For one fixed generator and any positive $G(n)\to\infty$,
a single set of density one gives $n^{3/2}/G(n)$ for all nonzero
integer powers and their torsion twists. Separate pointwise results
assume a least-nonresidue bound or a quantitative number-field $abc$
inequality.\par\endgroup

\section{The order and the rational prime}\label{sec:statement}

Let $\alpha\in\overline{\Q}^{\,\times}$ have infinite multiplicative
order. Write $K=\Q(\alpha)$, $d=[K:\Q]$ and $H=h(\alpha)$ for its
absolute logarithmic Weil height. Given $n\ge2$, let $\PP_n$ consist
of the prime ideals $\fp$ of $K$ at which $\alpha$ is a unit of
residue order exactly $n$. Write
\[
  p\Z=\fp\cap\Z,\qquad a_\fp=v_\fp(\alpha^n-1),\qquad
  W_n(\mathcal B)=\frac1d\sum_{\fp\in\mathcal B}a_\fp\log\N\fp
           \quad(\mathcal B\subseteq\PP_n).
\]
Valuations are integral ideal exponents. We use conditions on $\fp$
as arguments of $W_n$. For instance, at an inert prime of a quadratic field the norm
is $p^2$, but the cutoff applies to $p$. The difficulty is that $n$
divides $p^2-1$ and even a single prime can carry large multiplicity.
The inversion action below produces the progression $p\equiv-1$
modulo a divisor of $n$. We count the orders for which many such
primes can occur together.

\subsection{Two scales in bounded degree}

Write $\omega(a)$ for the number of distinct prime factors of $a$
and $\tau_0(a)$ for its number of positive divisors.
Logarithms are natural except that $\log_2$ has base two.
For a real variable $x$ tending to infinity
and a positive integer $b$, write
\[
  s=\log x,\quad Y=\log s,\quad R=\sqrt{s/Y},\quad
  z_b=s/b,\quad V_b=\log z_b.
\]
With $\lambda=1/(7e^2)$, $A_0=1-\log\lambda$ and
$r_b=\lambda/(2b)$, we use the cutoffs
\begin{align}
 B_b(x;c)&=x\exp\!\left(c\,\frac{R}{b}\log(bY)\right),\label{eq:B}\\
 X_b(x;\rho)&=x\exp\!\left(\frac{\lambda z_b}{2V_b}
       \left(1+\frac{A_0+r_b}{V_b}+\frac{\rho}{V_b^2}\right)\right).
       \label{eq:X}
\end{align}
At $\rho=0$ the second is exactly \cite[(1.3), p.~3]{PM}.
The third coefficient is
\[
                C_b=A_0^2+2+r_b(2A_0+r_b-1).
\]
Set $K_0'=A_0^3+6A_0+7/2$ and define the fourth coefficient and cutoff by
\begin{align}
 K_b&=K_0'+r_b(3A_0^2-3A_0+4)
              +r_b^2(3A_0-5/2)+r_b^3,\notag\\
 \mathcal X_b(x;\delta)&=X_b\big(x;C_b+(K_b-\delta)/V_b\big)
                  \qquad(\delta\ge0).\label{eq:fourcut}
\end{align}
Write $\mathcal X_b(x)=\mathcal X_b(x;0)$. A fifth term in the local
estimate allows us to retain $K_b$ in full. Put
$m=\min_{j\ge1}[\Q(\alpha^j):\Q]$, so $m\mid d$.
The main exceptional-set estimate is Theorem~\ref{thm:thin}.
Theorem~\ref{thm:growing} extends it to growing degrees.

\begin{theorem}[Every order]\label{thm:all}
There are absolute $c,\eta_0>0$ such that, uniformly over
$1\le d\le\eta_0 R/Y$ with $x=n$,
\begin{equation}\label{eq:all}
 W_n(p\le B_d(n;c))=o(\ph(n)H),\qquad
 W_n(\PP_n)=(1+o(1))\ph(n)H .
\end{equation}
\end{theorem}

\begin{theorem}[A common exceptional set]\label{thm:thin}
Fix an integer $D\ge1$ and
$\eta>1/(56e^2\log 2)=0.00348656\ldots$.
For every sufficiently large $N$ there is a set
$\mathcal E_N\subseteq[N,2N]\cap\Z$ of size $O_{D,\eta}(N^\eta)$
such that, uniformly for $n$ outside that set in the interval and
for every $\alpha$ of degree $d\le D$,
\begin{equation}\label{eq:thin}
              W_n(p\le \mathcal X_m(n))=o(\ph(n)H).
\end{equation}
For a specified even $m$ one may take any $\eta>1/(28me^2\log 2)$.
For odd $m$ there are no exceptions.
\end{theorem}

\begin{theorem}[Individual multiplicities]\label{thm:individual}
For fixed $D$ as above, uniformly for $d\le D$ and
\emph{every} sufficiently large $n$, at each $\fp\in\PP_n$
above $p\le \mathcal X_m(n)$ one has
\begin{equation}\label{eq:individual}
                      a_\fp\le nH(\log n)^{-3+o(1)} .
\end{equation}
Thus a fixed positive fraction of $\ph(n)H$ below this cutoff
requires at least $(\log n)^{2-o(1)}$ distinct rational primes there.
\end{theorem}

\subsection{Arbitrary abelian extensions and radicals}

Let $M=\Q(\alpha^j)$ for a power of least degree. This field is
unique, since taking a common multiple of two exponents produces
a subfield of both, still of degree at least $m$. It is contained
in every power field. Define
\begin{equation}\label{eq:reduced}
  k_\alpha=[M^{\rm ab}(\alpha):M^{\rm ab}],\qquad
  g=\gcd(n,k_\alpha),\qquad v=n/g,
\end{equation}
where $M^{\rm ab}$ is the maximal abelian extension of $M$ in
$\overline{\Q}$. We will see that $k_\alpha\mid d/m$.
In particular $v=n$ when $K/M$ is abelian, or when
$n$ is coprime to $d/m$. The former includes all twists
$\alpha=\xi\beta$ by any root of unity $\xi$ when every positive
power of $\beta$ generates $\Q(\beta)$.

\begin{theorem}[No bound on the ambient degree]\label{thm:lift}
Use $x=v$ in the parameters above and let $v\to\infty$.
There is no bound on $d$ in the following statements.
\begin{enumerate}
\item For $m\le\eta_0 R/Y$, with absolute $c,\eta_0>0$ sufficiently
small, $W_n(p\le B_m(v;c))=o(\ph(n)H)$ at every such $v$.
\item For $m\le D$, the conclusion $W_n(p\le \mathcal X_m(v))
=o(\ph(n)H)$ holds with the common exceptional set and exponents
of Theorem~\ref{thm:thin}, now counted in $v\in[N,2N]$.
For each single rational prime $p$ below this cutoff, even at the
exceptional $v$, one has $W_n(\{\fp\in\PP_n:\fp\mid p\})\le
\ph(n)H(\log v)^{-2+o(1)}$.
\end{enumerate}
In either small-mass assertion, if all prime divisors of $n$ are
at most the indicated cutoff, then the weight above it is
$(1+o(1))\ph(n)H$. This condition holds in particular for $g\le v$.
All error terms are uniform in the stated ranges.
\end{theorem}

\begin{corollary}[Cutoffs in the original order]\label{cor:original}
With $x=n$ in the parameters, the following estimates hold without
a bound on $d$.
\begin{enumerate}
\item For sufficiently small absolute $c,\eta_0>0$, if
$m\le\eta_0 R/Y$ and $\log g\le c(R/m)\log(mY)$, then
$W_n(p>B_m(n;c))=(1+o(1))\ph(n)H$ at every sufficiently large order.
\item Fix $D$, $\delta>0$, $\mathcal L\ge0$ and $m\le D$. If
$\log g\le \mathcal L\lambda z_m/(2V_m^3)$, then
\[
 W_n(p>X_m(n;C_m-\mathcal L-\delta))=(1+o(1))\ph(n)H
\]
outside a common exceptional set in $n$ with the exponents of
Theorem~\ref{thm:thin}. If instead $\log g\le\mathcal L\lambda z_m/(2V_m^4)$, one can
use $\mathcal X_m(n;\mathcal L+\delta)$ in the same conclusion.
For example, the third coefficient in the displayed estimate
is positive even for $\mathcal L=20$ and $\delta=1$.
\end{enumerate}
In either part one may replace $g$ in the hypothesis by $d/m$.
\end{corollary}

The qualification on the primes dividing $n$ has a simple explanation.
Take an odd prime $v$, let $b$ be the product of the distinct prime
divisors of $2^v-1$, and set $n=bv$ and $\alpha=2^{1/b}>0$.
Then $M=\Q$ and $k_\alpha=b$. Indeed $X^b-2$ is Eisenstein.
Any smaller positive exponent $j<b$ with $\alpha^j\in\Q^{\rm ab}$
would put $2^{1/f}$, where $f=b/\gcd(b,j)>1$,
in a real abelian extension of $\Q$ by B\'ezout's identity.
Its odd-degree Eisenstein polynomial has nonreal roots, which is
impossible in such an extension. The description of $k_\alpha$
in Lemma~\ref{lem:radical} below proves the claim.
At a putative primitive ideal above $p$, the order of
$\alpha^b=2$ would be $v$, so $p\mid b$ and $p\mid n$,
a contradiction. In this example the reduced order tends to infinity
and there are no primitive ideals.

\begin{theorem}[A sufficient condition on the order]\label{thm:divisor}
Fix $D$ as in Theorem~\ref{thm:thin} and
$2\le \nu<(9+\sqrt{33})/6$. There is an absolute $\kappa_0>0$.
For integer $x$ let $P(x)$ be the product of the full prime powers
in $x$ at $2$ and at odd primes $q$ satisfying at least one of
\begin{equation}\label{eq:test}
   q\equiv3\pmod4,\quad q\le(\log x)^\nu
   \qquad\text{or}\qquad
   2^{v_2(q-1)}\log q\le\kappa_0\log\log x .
\end{equation}
Set $T_D=\lcm(1,\ldots,2D^4)$.
Unconditionally, \eqref{eq:thin} holds at every sufficiently
large $n$ for which $P(n)\nmid 2T_D$.
For arbitrary ambient degree and $m\le D$ the second assertion
of Theorem~\ref{thm:lift} holds without discarding any orders
along which $P(v)\to\infty$.
\end{theorem}

For example, at bounded degree, any prime divisor
$2D^4<q\le(\log n)^{12/5}$ congruent to $3$ modulo $4$
forces the large cutoff at that order. This test requires no
knowledge of the field or its discriminant.

\subsection{When the least power field has small discriminant}

There is a range in which the subscript of $X$ can be reduced all
the way to one, at \emph{every} order. For a number field $M$ write
$\Delta_M$ for its discriminant. Put $c_M=1$ if $M$ is at the top
of a tower from $\Q$ with each step Galois, and $c_M=m!$ otherwise.

\begin{theorem}[The degree-one cutoff]\label{thm:field}
Fix $0<\epsilon<1$ and $A>0$. Take $x=v$ as in
Theorem~\ref{thm:lift}. Suppose that
\begin{equation}\label{eq:control}
 (m+c_M)\log(2|\Delta_M|)\le Y^{1-\epsilon},
 \qquad
 |\Delta_E|\le Y^A
 \quad\text{for every quadratic subfield }E\subseteq M.
\end{equation}
Uniformly as $v\to\infty$, without a bound on $d$,
\[
               W_n(p\le \mathcal X_1(v))=o(\ph(n)H).
\]
If every prime divisor of $n$ is at most this cutoff, the
complementary weight is $(1+o(1))\ph(n)H$.
\end{theorem}

This includes any fixed least power field and arbitrary torsion
twists of a generator whose powers all generate that field.
In odd degree the quadratic condition is vacuous. The proof
uses Siegel's theorem and does not give an effective threshold.
It adapts the exact-height construction of
\cite[Lemma 5.3, pp.~21--22]{PM} to varying fields.
The varying-discriminant estimate in \cite[Corollary 7.5, p.~30]{PM}
gives any fixed leading coefficient below $\lambda/2$ for fixed
ambient degree and $\log|\Delta_M|=o(Y)$.

A different case allows $|\Delta_M|$ to be arbitrarily large.
If $M$ has odd degree $b$ over any fixed subfield, then $X_b$
with third coefficient $C_b-\delta$ works at every reduced order
for $b\le c_\delta s/(Y\log Y)^2$. See
Proposition~\ref{prop:relative}.

\subsection{The least-nonresidue input}

Write $b(p)$ for the least positive quadratic nonresidue modulo
an odd prime $p$. The preceding theorems use classical estimates.
The pointwise result at the larger cutoff below has an extra hypothesis.

\begin{theorem}[Conditional pointwise estimate]\label{thm:conditional}
Suppose for a fixed $\nu\ge2$ that
\begin{equation}\label{eq:nr}
             b(p)\le(\log p)^{\nu+o(1)}\qquad (p\to\infty).
\end{equation}
If $\nu<(9+\sqrt{33})/6$, the exceptional sets in
Theorem~\ref{thm:thin}, part 2 of Theorem~\ref{thm:lift} and
part 2 of Corollary~\ref{cor:original} can be empty, under the other
hypotheses of those statements.
For any $\nu\ge2$ these conclusions hold at every large order
on replacing each large cutoff by
$x\exp(c_1\lambda\log x/(m\log\log x))$ for any
\[
          0<c_1<\min\left\{\frac12,
                    \frac{2(2\nu-1)}{\nu(3\nu-1)}\right\}.
\]
\end{theorem}

Dirichlet GRH gives \eqref{eq:nr} with $\nu=2$
\cite{Ankeny,LLS}. More precisely, \cite[Corollary 1.1]{LLS}
gives $b(p)<(\log p)^2$ for primes $p\ge5$ under GRH.
Two recent sources report sufficient results. The zero statement for
Dedekind zeta functions in \cite[Theorem 1.1]{ERH} suffices by
factorization in cyclotomic fields. Alternatively, specialize the
regularized Artin statement recorded in \cite{Artin} to the
one-dimensional characters of $\Gal(\Q(\zeta_p)/\Q)$.
A nontrivial character has no invariants, including under inertia
at $p$, so its local factor there is one and its remaining Euler
product is the primitive Dirichlet $L$-function. The trivial
representation gives $(s-1)\zeta(s)$. Uniqueness of continuation
identifies the functions in the strip. The sieves below are independent of these
reports. Neither external proof was replayed here. We use \eqref{eq:nr} only where explicitly indicated.

\subsection{Growing degrees at the larger cutoff}

The preceding results also give a uniform range without any
discriminant restriction on the least power field. Set
\[
       \nu_*=\frac{9+\sqrt{33}}6,\qquad
       \sigma_*=1-\frac2{\nu_*}=\frac{\sqrt{33}-5}4
                      =0.18614\ldots .
\]

\begin{theorem}[A growing least power degree]\label{thm:growing}
Fix $0<\sigma<\sigma_*$ and
$\eta>1/(56e^2\log2)$. In the large-cutoff conclusions of
Theorem~\ref{thm:lift} and Corollary~\ref{cor:original}
one may replace $m\le D$ by $m\le(\log x)^\sigma$, with $x=v$
and $x=n$ respectively, retaining $\delta>0$ in the corollary.
Also, \eqref{eq:thin} holds uniformly for $d\le(\log n)^\sigma$
outside a common exceptional set in $n$. The single-prime bound in
Theorem~\ref{thm:lift} then becomes
\[
    W_n(\{\fp\in\PP_n:\fp\mid p\})
          \le\ph(n)H\,m^9(\log v)^{-2+o(1)} .
\]
The common exceptional set has size $O_{\sigma,\eta}(N^\eta)$
for all these $m$ together, with dependence also on the fixed $\mathcal L,\delta$
in Corollary~\ref{cor:original}. There are no exceptions for odd $m$.
For any specified $m$ the number needed in $[N,2N]$ is at most
\begin{equation}\label{eq:varcount}
     N^{\left(\lambda/(2\log 2)+o(1)\right)
                \frac{\log\log N}{m\log((\log N)/m)}} ,
\end{equation}
uniformly in the range. For fixed even $m$ the sharper exponent of
Theorem~\ref{thm:thin} still applies.
Under \eqref{eq:nr} with $\nu<(1-\sigma)\nu_*$ all the exceptional
sets here can be empty.
\end{theorem}

The degree range in \cite[Theorem A.1]{PM}
is wider for norms and for the case excluding inverse conjugacy.
Here the rational-prime assertion includes the inversion case.

\subsection{One set of orders for a whole family}

The scale $n^{3/2}/G(n)$ calls for a different quantifier.
Fix a nontorsion $\beta\in\overline{\Q}^{\,\times}$ and let
\[
  \mathcal D_\beta=
   \{\alpha:\alpha^i=\beta^j\ \text{for some }i\ge1,\ 
                                      j\in\Z\setminus\{0\}\}.
\]
This family includes all rational powers and all their torsion
twists. Its members share the same least power field $M$, since
they have a common power up to inversion and taking further powers
does not change the least power field. For $v\ge2$ let
\[
  A_v(X)=\sup_{\substack{\alpha\in\mathcal D_\beta,\ n\ge2\\
                   n/\gcd(n,k_\alpha)=v}}
          \frac{W_n(p\le X)}{\ph(n)h(\alpha)} .
\]
The supremum is taken separately at each order.

\begin{theorem}[Simultaneous powers and twists]\label{thm:mean}
Uniformly in $\beta$ of least power degree $m$, for real $2\le N\le X$,
\begin{equation}\label{eq:meanfamily}
  \sum_{N\le v\le2N} A_v(X)\ll_m X^{2/3},\qquad
  \sum_{N\le v\le2N} A_v(X)^2\ll_{m,\rho}
                  N(X/N^{3/2})^\rho \quad(0<\rho<1).
\end{equation}
In particular, for each $\beta$ and each positive function
$G(v)\to\infty$ there is a set of reduced orders of natural
density one on which
\[
 W_n(p>v^{3/2}/G(v))=(1+o(1))\ph(n)h(\alpha)
\]
simultaneously for all $\alpha\in\mathcal D_\beta$ and $n$
giving that $v$ with $n/v\le v$.
For the subfamily $\alpha=\xi\beta^j$ with $\xi$ torsion and
$j$ any nonzero integer, the same density-one conclusion holds
in the original order $n$, with cutoff $n^{3/2}/G(n)$.
\end{theorem}

For instance one can choose a different integer $j\ge1$
at every order $n$ and apply the last conclusion simultaneously
to all the bases $3^j$. For $0<\theta<1/2$ and $0<\eta\le1$
the second moment also gives at most
$O_{m,\epsilon}(\eta^{-2}N^{1-\theta+\epsilon})$ reduced orders
$v\in[N,2N]$ at which $A_v(v^{3/2-\theta})>\eta$.
The starting estimate \cite[Theorem 1.4, p.~4]{PM} sums the
primitive weight for a single base. Corollary 9.6 there (pp.~43--44) gives a density-one set
after that base is fixed. We estimate the maximum
over multiples of an order and then sum over the losses under twists.

\begin{corollary}[All roots at the original order]\label{cor:allroots}
Fix $\beta$, $\epsilon>0$, and any two positive functions
$G(n),H_0(n)\to\infty$. There is a set of original orders $n$
of natural density one on which, simultaneously for every
$\alpha\in\mathcal D_\beta$ with $v=n/g\ge H_0(n)$,
\[
 W_n\left(p>\frac{v^{3/2}}{G(n)(1+\log g)^{1+\epsilon}}\right)
                     =(1+o(1))\ph(n)h(\alpha).
\]
There is no restriction on the prime divisors of $n$.
\end{corollary}

For example one can test every radical of $2$ at every retained
order $n$, provided its reduced order is at least $\log n$.
It matters that $H_0$ is chosen before the set. For each odd
prime $v$ let $b$ be as in the example after
Corollary~\ref{cor:original}. Every set of density one contains
arbitrarily large odd multiples $n$ of $bv$. Take
$\alpha=2^{1/(n/v)}$. The same odd-degree argument gives
$k_\alpha=n/v$ and there are no primitive ideals. Thus one
cannot use a single set for all sequences with $v\to\infty$
at an unspecified rate.

\subsection{One set for bases in different fields}

At the scale $\mathcal X_m(v)$ even the generator
$\beta$ can be left unspecified. We use Theorem~\ref{thm:growing}
to count the original orders $n$ without any restriction
on the primes dividing $n$.

\begin{corollary}[A common set in the original order]\label{cor:common}
Fix $0<\sigma<\sigma_*$. On one set of original
orders $n$ of natural density one, uniformly for \emph{all}
nontorsion $\alpha$ with
\[
       v\ge(\log\log n)\log\log\log n,\qquad
       m\le(\log v)^\sigma ,
\]
we have
\begin{equation}\label{eq:originalcommon}
       W_n(p>\mathcal X_m(v))=(1+o(1))\ph(n)H .
\end{equation}
For each fixed $D\ge1$ and $G(n)\to\infty$, a density-one set
depending on $D,G$ gives \eqref{eq:originalcommon} uniformly
for $m\le D$ and $v\ge G(n)\log\log n$.

Fix $0<\vartheta\le1$ and $\eta>1/(56e^2\log2)$. For
$m\le(\log v)^\sigma$ and $v\ge n^\vartheta$,
\eqref{eq:originalcommon} holds uniformly outside a separately chosen
set of $O_{\sigma,\vartheta,\eta}(N^{1-\vartheta(1-\eta)})$
orders $n\in[N,2N]$.
\end{corollary}

Section~\ref{sec:growing} controls the loss at primes $p\mid n$
by bounding common divisors of $n$ and $p\pm1$, simultaneously
over the bases.

\axis{Closest results}
For a fixed ambient field, Pineda Montoya
\cite[Theorem 1.1, p.~3]{PM} gives $X_1(n;0)$ at every large order.
For varying fields \cite[Theorem 1.2, p.~4]{PM} gives $X_m(n;0)$
for ideal norms and for rational primes if no conjugate of $\alpha$
is its inverse up to torsion. Theorem 1.3 there gives $X_d(n;0)$
with $O_{d,\eps}(N^{1/2+\eps})$ common exceptional orders.
Section 11, p.~50 asks for the pointwise result in the remaining
even-degree case. Theorem~\ref{thm:all} treats every order at a smaller
scale. Theorem~\ref{thm:conditional} addresses the stated scale
conditionally. Theorem~\ref{thm:thin} reduces the common exceptional
set. A positive third term is already implicit in the fixed-field
and positive-sign arguments of \cite[(4.2), (6.3), pp.~17, 25]{PM}.
There the available coefficient is $A_0^2/3+r_b(2A_0+r_b-1)$,
and the calculation on p.~18 permits replacing $A_0^2/3$ by
$A_0^2/2$ with an arbitrarily small loss. Averaging the logarithms
of the auxiliary heights and adjusting the number of primes gives
$A_0^2+2$ and the full fourth term in \eqref{eq:fourcut}.
Theorem~\ref{thm:lift} also allows unbounded ambient degree.

For rational bases and Lucas or Lehmer numbers, Jaswal
\cite[Theorems 1.1 and 6.1, pp.~2, 16]{Jaswal} obtains the
exponent $3/2-\epsilon$ for almost all orders, with uniform
exceptional-set bounds for each input. The determinant in
\cite[Section 9]{PM} adapts that method. We include the required part of
\cite[Theorem 1.4]{PM} in Appendix~\ref{sec:minor}.
For a fixed real Lehmer pair \cite[Theorem 1.3(i), p.~5]{PMbig}
reaches a larger, near-quadratic scale counting each primitive
prime once. The estimates here include the full valuations.
The twists in \cite[Section 3.4 and Theorem E.1, pp.~15, 100--101]{PMbig}
and the conditional estimates in
\cite[Theorems 9.3 and 10.3, pp.~14, 16]{PMsimple}
address multiplicity one under height hypotheses. We use twists
to compare the orders before and after descent without assuming
a radical inequality. In Section~\ref{sec:abc} we separately
combine the simple-ideal argument of \cite[Theorem 10.3]{PMsimple}
with the two Frobenius actions to locate the \emph{rational primes}
at a scale proportional to $\ph(n)^2 H$ in bounded degree. The
argument extends to any fixed power of $\log n$ in the degree, with
a factor for the admissible residue classes. Both this result and
its extension to radicals assume \eqref{eq:abc} alone.

\axis{Proof outline}
We first transfer cyclotomic weights through a radical and a
root-of-unity twist. The reduced problem uses the lifted Frobenius
argument of \cite{PM}. For the inversion action, we need many small
elements with independent square classes in one residue coset.
We use an auxiliary field from the algebraic nonresidue method of
Brox \cite{Brox} and Cogentic \cite{Cogentic}. Cyclic subfields
of prime conductor then give a sieve at every order. At the larger
cutoff we count orders that admit many prime cofactors at once.
Quartic reciprocity and a factorial moment over overlapping lists
of cofactors yield the smaller exceptional exponent.

Appendix~\ref{sec:witness} supplies the auxiliary field for
Sections~\ref{sec:box}--\ref{sec:all}. The exceptional-set proofs
also use it through the individual bound. The subfield results
in Section~\ref{sec:positive} need only
Sections~\ref{sec:descent}--\ref{sec:local}, and the mean estimate in
Section~\ref{sec:maximal} can be read after
Sections~\ref{sec:descent}--\ref{sec:reduction}.

\section{Passing through radicals and roots of unity}\label{sec:descent}

In this section we deduce Theorem~\ref{thm:lift} and
Corollary~\ref{cor:original} from the bounded-degree estimates
and the growing-degree estimate proved below. For this purpose we
keep all positive valuations of the cyclotomic polynomial, even
at primes dividing the order.

For any nonzero nontorsion $y$, integer $a\ge1$ and set of rational
primes $\mathcal S$, define
\[
 Z_a(y;\mathcal S)=
 \frac{\displaystyle\sum_{\fq\mid p,\ p\in\mathcal S}
           \max(0,v_\fq(\Phi_a(y)))\log\N\fq}
      {[F:\Q]\ph(a)h(y)} ,
\]
in any number field $F$ containing $y$. The local degree formula
makes this independent of $F$. Omit $\mathcal S$ for all primes.
The only places that contribute are units of $y$. For $p\nmid a$,
the roots of $\Phi_a$ in characteristic $p$ have order exactly $a$,
and the valuation is that of $y^a-1$. Thus if every prime
dividing $n$ is at most $X$,
\begin{equation}\label{eq:Z}
  W_n(p>X)=\ph(n)H\big(Z_n(\alpha)-Z_n(\alpha;p\le X)\big).
\end{equation}
For arbitrary $X$ the normalized primitive contribution below
$X$ is at most $Z_n(\alpha;p\le X)$.

\subsection{Two algebraic comparisons}

\begin{lemma}[A radical over the abelian closure]\label{lem:radical}
Write $k=k_\alpha$, $\gamma=\alpha^k$ and $w=|\mu(M)|$.
Then $k$ is the least positive exponent with $\alpha^k\in M^{\rm ab}$,
$[K:\Q(\gamma)]=k$ and $k\mid d/m$. There are a root of unity
$\xi$ and $\theta\in M$ such that
\[
                \gamma^w=\xi\theta,\qquad
                \Q(\theta^j)=M \quad(j\ge1).
\]
In particular $\gamma$ is a root of unity times a number of
degree at most $mw$, and $w\le 2m^2$.
\end{lemma}
\begin{proof}
Some positive power of $\alpha$ lies in $M$ and $M^{\rm ab}$
contains all roots of unity. The extension formed by adjoining
$\alpha$ to $M^{\rm ab}$ is Galois and its group embeds into the roots
of unity by $\sigma\mapsto\sigma(\alpha)/\alpha$. The image has
order $k$ and is therefore $\mu_k$. This proves the minimality claim.
All $k$ conjugates are also conjugate over $\Q(\gamma)$, where
$\alpha$ satisfies $X^k-\gamma=0$. This gives the degree identity
and divisibility.

For completeness we give the abelian binomial argument of
Schinzel \cite[Theorem 2, p.~245]{Schinzel}. Choose $a$ with
$\gamma^a\in M$. The extension $M(\gamma,\zeta_a)/M$ is abelian.
For its automorphisms write
$\sigma\gamma=\gamma\zeta_a^{b_\sigma}$ and
$\sigma\zeta_a=\zeta_a^{c_\sigma}$, where $\zeta_a$ is a primitive
$a$th root of unity. Commutation gives
\[
  (c_\sigma-1)b_\tau\equiv(c_\tau-1)b_\sigma\pmod a .
\]
The greatest common divisor of $a$ and all $c_\sigma-1$ is
$|\mu_a\cap M|$, which divides $w$. Take a linear combination in
$\tau$ so that $\sum t_\tau(c_\tau-1)\equiv w\bmod a$.
With $b=\sum t_\tau b_\tau$ it follows that
$\gamma^w/\zeta_a^b$ is fixed. Call this number $\theta$.
A power of $\theta^j$ is a positive power of $\alpha$, which proves
the assertion on fields. Finally $\ph(w)\le m$ and
$\ph(w)^2\ge w/2$ by the prime-power formula.
\end{proof}

\begin{lemma}[Orders in a product of two orbits]\label{lem:orbits}
Let $a,t\ge1$ and let $L$ be the order of the product of two
independent uniformly chosen primitive roots of orders $a,t$.
For any root of unity $\xi$ of order $t$ and any $\theta$ of degree
$m$ as above,
\begin{equation}\label{eq:twist}
        Z_a(\xi\theta;\mathcal S)
              \le m\,\mathbb E\,Z_L(\theta;\mathcal S).
\end{equation}
In particular, with $v$ as in \eqref{eq:reduced}, take
$a=v/\gcd(v,w)$ and $t=\ord(\xi)$ from Lemma~\ref{lem:radical}.
Then
\begin{equation}\label{eq:transfer}
 Z_n(\alpha;\mathcal S)=Z_v(\gamma;\mathcal S)
       \le w Z_a(\xi\theta;\mathcal S)
       \le mw\,\mathbb E\,Z_L(\theta;\mathcal S).
\end{equation}
\end{lemma}
\begin{proof}
For $j\ge1$, if $a'=a/\gcd(a,j)$ then
\[
       \prod_{z^j=y}\Phi_a(z)
                   =\pm\Phi_{a'}(y)^{\ph(a)/\ph(a')}.
\]
Indeed, taking $j$th powers maps primitive $a$th roots onto primitive
$a'$th roots with equal fibre sizes, by reduction of the unit groups.
The sign is immaterial. At places where $y$ is a unit every valuation
of a factor is nonnegative. Elsewhere all their positive parts vanish.
Taking the norm from $\Q(z)$ to $\Q(y)$ uses just one orbit of
roots in this identity. Since $h(y)=j h(z)$, it gives
\[
      Z_a(z;\mathcal S)\le
      \frac{j}{[\Q(z):\Q(y)]} Z_{a'}(y;\mathcal S),
\]
with equality if the degree is $j$. Apply this first with $j=k$,
then with $j=w$. No separability of the reductions is needed.

For the twist, multiply $\Phi_a(\xi'\theta)$ over all primitive
$t$th roots $\xi'$. Up to a root of unity the product is
\[
          \prod_{\ell\mid at}
             \Phi_\ell(\theta)^{\ph(a)\ph(t)\Pr(L=\ell)/\ph(\ell)}.
\]
The multiplicity is constant on the primitive roots of each order
by Galois symmetry, and inversion preserves the uniform law.
For the norm from $\Q(\theta,\xi)$ to $\Q(\theta)$ we take
only those $\xi'$ conjugate to $\xi$ over $\Q(\theta)$. There are
$[\Q(\theta,\xi):\Q(\theta)]\ge\ph(t)/m$ of them, since the
compositum contains $\Q(\xi)$. Positivity at units
and $h(\xi\theta)=h(\theta)$ give \eqref{eq:twist}, as before.
\end{proof}

\subsection{The size of the new order}

The following finite estimate works even when we fix the second
root. This lets us control losses without any bound on $t$.

\begin{lemma}[Cancellation under a fixed twist]\label{lem:loss}
Let $g$ have order $a$ in a finite abelian group and fix any
element $y$. Choose $u$ uniformly among the units modulo $a$.
Write $L_u=\ord(g^u y)$ and $J_u=a/\gcd(a,L_u)$. Then for every
$r\mid a$,
\begin{equation}\label{eq:loss}
                 \Pr(r\mid J_u)\le1/\ph(r).
\end{equation}
For any nonnegative weights $c(r)$ we have
$\mathbb E\sum_{r\mid J_u}\ph(r)c(r)\le\sum_{r\mid a} c(r)$.
\end{lemma}
\begin{proof}
If $r\mid J_u$ and $r\mid J_{u'}$, both $\gcd(a,L_u)$ and
$\gcd(a,L_{u'})$ divide $a/r$. The order of
$g^{u-u'}=(g^u y)/(g^{u'}y)$ divides
\[
 \gcd(a,\lcm(L_u,L_{u'}))
       =\lcm(\gcd(a,L_u),\gcd(a,L_{u'}))\mid a/r .
\]
Thus $u\equiv u'\bmod r$. The reduction map on unit groups is
surjective by the Chinese remainder theorem and has fibres of
size $\ph(a)/\ph(r)$. This proves \eqref{eq:loss}. Interchange the
finite sums to obtain the weighted assertion.
\end{proof}

Return to $L$ in Lemma~\ref{lem:orbits}, and put
$s=\log v$, $Y=\log s$, $J=a/\gcd(a,L)$. Use Lemma~\ref{lem:loss}
in $\mu_{at}$, conditioning on the second root. Write $\sigma=1/Y$
and let $D_\sigma$ be the multiplicative function with
$D_\sigma(\ell^j)=\ell^{j\sigma}-\ell^{(j-1)\sigma}$
for primes $\ell$ and $j\ge1$. Since
$\sum_{r\mid J}D_\sigma(r)=J^\sigma$, the choice
$c(r)=D_\sigma(r)/\ph(r)$ gives
$\mathbb E J^\sigma\le\sum_{r\mid a} D_\sigma(r)/\ph(r)$.
Taking logarithms of the Euler product yields
\begin{align}
 \log\mathbb E J^\sigma
 &\le\sum_{\ell\mid a}\sum_{j\ge1}
       \frac{\ell^{j\sigma}-\ell^{(j-1)\sigma}}{\ph(\ell^j)}
 \ll \sigma\sum_{\ell\mid a}\frac{\log\ell}{\ell^{1-\sigma}}
 \ll 1 .\label{eq:moment}
\end{align}
For $\ell\le s^2$ use $\ell^\sigma\le e^2$ and Mertens' estimate.
For larger $\ell$ use $\sum_{\ell\mid a}\log\ell\le s$.
In particular,
\begin{equation}\label{eq:tail}
   \Pr(J>e^B)\ll e^{-B/Y},\qquad L\ge a/J\ge v/(wJ)
                            \quad(B>0).
\end{equation}
The bound $Z_L(\theta)\le 1+\log 2/h(\theta)\ll m^4$ follows
from $h(\Phi_L(\theta))\le\ph(L)(h(\theta)+\log 2)$ by factorization
and the height lower bound in \cite[Lemma 4.2]{BGH}. This also
works when $L=1$. Thus the contribution in \eqref{eq:transfer}
from $J>e^B$ is $O(m^7 e^{-B/Y})$.

\subsection{Total finite weight}

\begin{lemma}\label{lem:twistmass}
Uniformly for $m\le s$ one has $Z_n(\alpha)=1+o(1)$ as
$v\to\infty$.
\end{lemma}
\begin{proof}
By \eqref{eq:transfer} it suffices to treat $Z_v(\gamma)$.
Write $\gamma=\zeta\beta$ with $\zeta$ torsion and
$b=[\Q(\beta):\Q]\le mw$ by Lemma~\ref{lem:radical}.
In particular $h(\gamma)=h(\beta)\ge1/(4b^4)$.
The product formula gives the positive finite weight before
normalization as the finite denominator contribution
$\ph(v)\sum_{\text{finite}}\log^+|\gamma|$ plus the mean of
$\log|\Phi_v(\gamma)|$ over the complex embeddings. Here and below
place sums use absolute height weights. At infinity we compare
with $\ph(v)\log^+|\gamma|$ by averaging over the twists.

For each embedding, replace $\gamma$ by its inverse when its modulus
exceeds one. Since $\Phi_v$ is reciprocal for $v>1$, the resulting
logarithm is exactly the error in that comparison. By M\"obius
inversion it suffices to bound, for $j\mid v$, the average absolute
value of $\log|1-\gamma^j|$ after the same replacement.
Condition on an image of $\beta$ in $\Q(\beta,\zeta)$, using its
inverse in the replacement case, and denote the resulting complex
number by $z$. Then $|z|\le1$. If $l$ is the order of $\zeta^j$,
the remaining twist is uniform on at least $\ph(l)/b$ primitive
$l$th roots. Indeed, over the fixed image of $\Q(\beta)$, embeddings
induce a uniform orbit on $\zeta^j$. Its size is the degree of
$\Q(\beta,\zeta^j)$ over $\Q(\beta)$, at least $\ph(l)/b$. The sum of negative parts over \emph{all} such roots
is at most
\[
             \ph(l)\log 2-\log|\Phi_l(z^j)|.
\]
For each fixed $\epsilon>0$ the last negative logarithm is at most
$O_\epsilon(b^5 h(\beta)(jl)^\epsilon)$.
Indeed, expand by M\"obius inversion into logarithms of
$|1-z^{jr}|$ for $r\mid l$. Their positive parts are at most
$\log 2$ and their negative parts are bounded by factoring
$1-z^{jr}$ into cyclotomic polynomials and applying
\cite[Proposition 8.1(2), p.~16]{BGH}. The divisor bound absorbs
the numbers of divisors and the factors $2^{\omega(jr)}\log(2jr)$.

Since $l^\epsilon/\ph(l)$ is bounded for $0<\epsilon<1/2$, the
conditional mean of the absolute logarithm is
$O_\epsilon(b^6 h(\beta) j^\epsilon)$, uniformly in the twist.
Sum over $j\mid v$ and divide by $\ph(v)h(\gamma)$.
The relative error is $O_\epsilon(b^6 v^{-1+2\epsilon})$
by the divisor and totient bounds, hence tends to zero for
$b\le2s^3$. This also deals with twists whose degree grows faster
than any function of $v$.
\end{proof}

\subsection{Transfer of the cutoffs and exceptional sets}

The estimates used here for $\theta$ at order $L$ are proved in
Sections~\ref{sec:reduction}--\ref{sec:many}. Their statements
are unchanged for $Z_L$ in place of $W_L/(\ph(L)h(\theta))$,
up to $O(m^4\log L/\ph(L))$, by Lemma~\ref{lem:mass}.
For the normalized small-prime weight
the proof of Theorem~\ref{thm:all} gives an error
$O((\log L)^{-10})$ on decreasing its degree constant.
We also use the fact that, if $L\to\infty$, $m\le\sqrt{\log L}$
and $p<L/(2m^4)-1$, only the discarded ideals of
Lemma~\ref{lem:actions} contribute to $W_L$.

To compare nearby orders, we prove the direct estimates at
\[
  \mathcal X_b^+(x)=\mathcal X_b(x)
           \exp\!\left(\frac{\lambda z_b}{2V_b^5}\right).
\]
Here and below the parameters $z_b,V_b$ are evaluated at the displayed
argument. Section~\ref{sec:positive} supplies the extra term.
The negative-sign estimates use only the leading asymptotic of
$\log(\mathcal X_b^+(x)/x)$.

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
For part 1 put $F=(R/m)\log(mY)$, with $x=v$. In
\eqref{eq:tail} take $B=cF$. The exceptional contribution is $o(1)$
since $R/m\ge Y/\eta_0$, on choosing $\eta_0$ small enough in
terms of $c$. For $J\le e^B$ one has $L\ge v e^{-2cF}$,
since $\log w=O(Y)=o(F)$. The function $B_m(x;c')$ increases
for large $x$ and $F$ changes by a factor $1+o(1)$ at this lower
endpoint. Thus $B_m(v;c)\le B_m(L;4c)$.
Take $4c$ within the range of Theorem~\ref{thm:all} and $\eta_0$
small enough to allow its degree range also at the lower endpoint.
The factor $mw\le2m^3$ in \eqref{eq:transfer} is absorbed by the
stated error bound. This proves part 1.

For part 2 take $B=s/(mY^6)$ in \eqref{eq:tail}. The tail is smaller
than any fixed negative power of $s$. For $J\le e^B$ we have
$L\ge v\exp(-2B)$. Uniformly for $m\le D$,
\[
             \mathcal X_m(v)\le \mathcal X_m^+(L).
\]
Indeed the derivative of $\log\mathcal X_m^+(x)$ with respect to
$\log x$ is $1+O(1/Y)$ near the lower endpoint and is positive
thereafter. The cost $O(B+\log w)$ is $o(z_m/V_m^5)$.
All primitive contributions are discarded when
\mbox{$L>2m^4(\mathcal X_m(v)+1)$}. For the intervening $L$ we apply
the stronger direct estimates proved below for
Theorems~\ref{thm:thin} and~\ref{thm:individual} at $\mathcal X_m^+(L)$.
For one prime the latter gives the asserted
bound on its normalized weight, using $L/\ph(L)\ll\log\log L$
and $\sum_{\fq\mid p}\log\N\fq\le m\log p$.
All these bounds are uniform in the relevant $L$.

It remains to count $v$ admitting even one exceptional intervening $L$.
For $N\le v\le2N$ this range is within
$[N^{1-o(1)},N^{1+o(1)}]$. Cover it by $O(\log N)$ dyadic intervals,
using an intermediate exponent strictly below the requested $\eta$
in the estimate for $L$. Given $L$, write
$a=J b$ with $b\mid L$, and $v=a\gcd(v,w)$.
The number of possibilities for $v$ is at most
$N^{o(1)}\tau_0(L) w_{\max}=N^{o(1)}$, since
$J\le\exp(s/Y^6)$ and $w_{\max}$ is bounded in terms of the degree
bound on $m$. The union therefore has size $O(N^\eta)$ and is
independent of the base. There is no exceptional set if $m$ is odd.
Under \eqref{eq:nr} the same argument applies to the pointwise
conclusions, increasing $c_1$ slightly within its open range
when necessary. Finally use Lemma~\ref{lem:twistmass}
and \eqref{eq:Z} for the assertion on the complementary weight.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:original}]
In part 1 decrease the two absolute constants so that replacing
$n$ by $v$ and $c$ by $3c$ in the first cutoff covers $B_m(n;c)$
and preserves the degree condition, just as in the preceding proof.
For part 2 the loss in $\log X_m$ in moving from $n$ to $v$
is at most $(1+O(1/Y))\log g$. For the third-term assertion the reduced cutoff
$\mathcal X_m(v)$ affords a coefficient difference
$\mathcal L+\delta+O(1/V_m)$ at $n$. For the fourth-term assertion
the difference in the fourth coefficient is $\mathcal L+\delta$.
In both cases the margin more than compensates. The possible $g$ number $N^{o(1)}$ in
$[N,2N]$ for $n$, and $v$ ranges from $N^{1-o(1)}$ to $2N$.
Use the same dyadic covering and intermediate exponent to count
$n=gv$. In both cases $g\le v$ for large $n$. The same reasoning
with a slightly larger $c_1$ applies in the conditional tradeoff.
\end{proof}

We now return to $x=n$ to prove the direct estimates used in
the transfer. When we return to the reduced order we specify this
explicitly.

\section{Reduction to two Frobenius actions}\label{sec:reduction}

We give a version of \cite[Sections 2--3 and Appendix A]{PM} valid for
$d\le\sqrt{s}$. Two variables suffice here. We give variants for
larger degrees in Propositions~\ref{prop:relative} and~\ref{prop:abc}. We write $\omega(n)$
for the number of distinct prime factors and $\tau_0(n)$ for the
number of positive divisors. We use $\tau_0(n)=n^{o(1)}$,
$\omega(n)\ll s/Y$ and $n/\ph(n)\ll Y$. The second estimate follows
from $\omega(n)!\le n$. For the third, use Mertens' product estimate on
primes up to $s$ and bound the remaining product by
$(1-1/s)^{-\omega(n)}$.

\begin{lemma}[Full mass]\label{lem:mass}
Uniformly for $d\le\sqrt{s}$ we have
\begin{equation}\label{eq:mass}
 H^{-1}\le4d^4,\qquad
 W_n(\PP_n)=\ph(n)H+O\big(d^5H\,2^{\omega(n)}\log(2n)\big)
           =(1+o(1))\ph(n)H .
\end{equation}
\end{lemma}
\begin{proof}
Use \cite[Lemma 4.2 and Propositions 8.1--8.2]{BGH}. The height of the
cyclotomic value $\Phi_n(\alpha)$ differs from $\ph(n)H$ by at most
$2^{\omega(n)}\log(\pi n)$. Compute this height on the reciprocal.
At a primitive ideal every proper cyclotomic factor is a unit, so the
primitive terms give exactly $W_n(\PP_n)$. Each archimedean contribution
before averaging is at most $10^{14}d^5H\,2^{\omega(n)}\log(2n)$.
For $n\ge2^{d+1}$, true here for large $n$, each nonprimitive positive
valuation is at most $v_\fp(n)$, contributing in total at most $\log n$
after averaging. The first bound in \eqref{eq:mass} follows from the
height lower bound in the cited lemma and absorbs the other errors.
\end{proof}

\begin{lemma}[Two actions]\label{lem:actions}
Uniformly for $d\le\sqrt{s}$, after discarding ideals of total weight at most $n^{9/10+o(1)}H$,
each remaining $\fp\in\PP_n$ is unramified. There exist
$\epsilon\in\{+1,-1\}$ and an integer $1\le t\le2d^4$ with the
following property. For every positive multiple $T$ of $t$ put
\[
 \theta=\alpha^T,\qquad M=\Q(\theta),\qquad
 \fq=\fp\cap M,\qquad u=n/\gcd(n,T).
\]
Then $\theta$ has residue order $u$ at $\fq$ and
\begin{equation}\label{eq:sign}
    u\mid p-\epsilon,\qquad a_\fp\le v_\fq(\theta^n-1).
\end{equation}
The completion $M_\fq$ is unramified of degree one for $\epsilon=+1$
and degree two for $\epsilon=-1$. Arithmetic Frobenius preserves $M$ and
sends $\theta$ to $\theta^\epsilon$.
\end{lemma}

\begin{proof}
Write $E$ for the normal closure of $K$. Its degree is at most
$d!=n^{o(1)}$ in our range. Choose for each $\fp$ a prime $\fw$ of $E$
above it and put $A=v_\fw(\alpha^n-1)\ge a_\fp$. Distinct $\fp$ give
distinct $\fw$. Since $p\nmid n$, two $\fw$-units with the same residue
and congruent $n$th powers modulo $\fw^A$ are congruent modulo $\fw^A$.
This follows by factoring the difference of powers.

For any fixed nonzero $x\in E$ the weight of ideals with
$v_\fw(x)\ge A$ is at most $[E:\Q]h(x)/d$, by computing the height on
$x^{-1}$. If $\fp$ ramifies, some inertia element at $\fw$ moves
$\alpha$, by the tower formula for ramification and the inertia order
formula. Its image $\beta\ne\alpha$ satisfies
$\beta\equiv\alpha\bmod\fw^A$ by the lifting observation.
Grouping by the at most $d$ conjugates and using
$h(\beta-\alpha)\le 2H+\log 2$ bounds the weight by $n^{o(1)}H$.

For an unramified $\fp$ choose an arithmetic Frobenius lift $\sigma$
at $\fw$, using surjectivity onto the residue Galois group.
Even if $E$ ramifies at $p$, the inertia groups for $\fw/p$
and $\fw/\fp$ coincide since $e(\fp/p)=1$. Thus inertia fixes
$K$ and $\beta=\sigma(\alpha)$ is independent of the lift.
It satisfies
$\beta\equiv\alpha^p\bmod\fw^A$, again by lifting. The residue
$r=p\bmod n$ satisfies $r^j=1\bmod n$ for some $j\le d$, the residue
degree of $\fp$.

We claim there are at most $n^{2/5+o(1)}$ possible $r$. For a fixed $j$
and each $q^a\Vert n$ put $g_q=\gcd(j,\ph(q^a))$.
The prime-power unit groups give at most $2\prod_{q\mid n}g_q$
solutions. Prime powers with $q^a/g_q\le s^{3/4}$ satisfy
$q^a\le s^{5/4}$. We can write $\ph(q^a)=g_qh_q$ with
$h_q\le s^{3/4}$. Each triple $(a,g_q,h_q)$ determines at most one $q$,
since $q^{a-1}(q-1)$ is strictly increasing. There are at most
$O((\log s)\tau_0(j)s^{3/4})=s^{3/4+o(1)}$ such triples, so the
corresponding terms contribute $o(s)$ to $\sum\log g_q$. For the rest,
$\log g_q\le\frac12\log s$ and
$\log(q^a)>\log g_q+\frac34\log s$, giving
$\log g_q\le\frac25\log(q^a)$. This proves the claim, also after
summing over $j$. The counting step follows \cite[Lemma A.5]{PM}.

For each such residue choose integers $a,b$, not both zero, with
$|a|,|b|\le\ceil{\sqrt n}$ and $a+rb\equiv0\bmod n$ by pigeonholing.
Then $\alpha^a\beta^b-1$ vanishes modulo $\fw^A$. If nonzero its height
is at most $2\ceil{\sqrt n}H+\log2$. Grouping by $(r,\beta)$ bounds
the weight of these cases by $n^{2/5+1/2+o(1)}H$.

Otherwise $\alpha^a\beta^b=1$, so comparison of heights gives
$|a|=|b|>0$. Thus $\beta=\zeta\alpha^\epsilon$ for a root of unity
$\zeta$ of order $t$. Since $\zeta\in\Q(\alpha,\beta)$ and
$\ph(t)^2\ge t/2$, we have $t\le2d^4$. The latter totient inequality
follows by checking each prime power. Raising to the $T$th power gives
$\sigma(\theta)=\theta^\epsilon$. This yields the order and the
divisibility in \eqref{eq:sign}. The valuation comparison follows from
$\alpha^n-1\mid\alpha^{Tn}-1$ in the local ring and lack of ramification.
The restriction of $\sigma$ to $M$ preserves $\fq$ and has order one or
two according to the sign, since $\theta$ is nontorsion. It extends to
the completion with the same order and there induces arithmetic
Frobenius. The order equals the residue degree in an unramified local
extension. This argument requires no normality of $M/\Q$.
\end{proof}

For fixed $D$ and $d\le D$ we use
\begin{equation}\label{eq:T}
             T=\lcm(1,\ldots,2D^4).
\end{equation}
Then $[M:\Q]=m$. Indeed two conjugates of $\alpha$ have the same $T$th
power exactly when their quotient is torsion, by the same degree bound
on its order. No other power identifies more conjugates. If the negative
sign occurs, inversion on $\theta$ gives an automorphism of $M$ of
order two, so $m$ is even. For growing degree we take $T=t$ separately
for each ideal, as in \cite[Appendix A]{PM}.

\section{Local logarithms and auxiliary elements}\label{sec:local}

Throughout this section $b$ denotes the degree of the field
generated by the local auxiliaries and $\iota$ the residue
index used in the bound. We use Yu's estimate for $p$-adic logarithms with Stewart's choice
of auxiliary variables \cite{Yu,Stewart}. Let $x_1,\ldots,x_k$ be
multiplicatively independent, $k\ge10$, generating a number field
$J'$ of degree $b$. Suppose they are units at a prime of $J'$ unramified
over $p\ge5$, with residue cardinality $U$. Let $x_0$ generate the
$2$-primary roots of unity of $J'$, and let $G$ be the group generated
by the reductions of $x_0,\ldots,x_k$. If $x_0,\ldots,x_k$ are
independent in $J'^\times/J'^{\times2}$ put $\iota=(U-1)/|G|$.
Otherwise put $\iota=1$. In both cases set
\[
 \Omega=\max\left\{\frac{U}{\iota}
       \left(\frac{k}{\log U}\right)^k,e^k\log U\right\}.
\]
By Kummer theory the square classes are independent precisely when
adjoining all their square roots gives degree $2^{k+1}$.

For an integer $B\ge2$ we will use
\begin{equation}\label{eq:yu}
 v(x_1^B-1)\ll
 P\left(7e\,\frac{p-1}{p-2}\,b\right)^k
                \Omega\prod_{i=1}^k h(x_i)
\end{equation}
with an absolute implied constant, where
\[
 P=\sqrt{k+1}\,b^2\logstar b\,
    \frac{\max\{\log(e^4(k+1)b),\log U\}}{(\log U)^2}
    \max\{\log B,(k+1)(k+\log b),(k+1)\log U\}
\]
and $\logstar b=\max(1,\log b)$. We can increase $U/\iota$ in
$\Omega$ to any convenient upper bound.

Here are the details from Yu's main theorem
\cite[(1.6)--(1.18), (1.28)--(1.31), pp.~320--324]{Yu}.
Use the $C_1$ bound in case (III), with Kummer prime $2$,
putting $x_1$ last and taking its exponent $B$, all other
exponents zero. Condition (1.17) holds since $v(0)=+\infty$.
For odd $p$, (1.5) needs no extension of the ground field.
In the independent square-class case Yu's index equals $\iota$
by (1.8). In the other case replacing his index by one increases
the bound weakly. In (1.9) we have $a^{(1)}=7(p-1)/(p-2)$ and
\[
 k^k\max\left\{\frac{U}{\iota(\log U)^{k+1}},\frac{e^k}{k^k}\right\}
       =\frac{\Omega}{\log U},\qquad
 \frac{(k+1)^{k+1}}{k!}\ll e^k\sqrt{k+1}.
\]
The second denominator $\log U$ in $P$ is already outside the
maximum in (1.9). Finally the height lower bound in
Lemma~\ref{lem:mass} gives $h(x_i)\ge1/(4b^4)$, so the first entry
of (1.13) is $O(\log B+\log b)$ from above. Its other entries are
bounded by an absolute constant times the last maximum in $P$.
This proves \eqref{eq:yu}. Keeping the two residue logarithms, as
in the proof of \cite[Lemma 3.1, pp.~301--302]{Stewart}, matters for
the individual bound.

In all applications $b,k$ are bounded by powers of $s$,
$k=o(s)$ and $\log U\asymp s$, so that
\begin{equation}\label{eq:prefactor}
 P\ll \sqrt{k+1}\,b^2\logstar b\,
                       \big((\log B)/s+k+1\big).
\end{equation}

\axis{Positive sign}
When $M_\fq=\Q_p$, take $x_1=\theta$, $B=n$ and $k-1$ rational primes.
One can choose these from any $k$ distinct primes different from $p$.
Their classes in the rational vector space of $M^\times$ modulo torsion
are independent. If the class of $\theta$ lies in their span, remove
a prime appearing with nonzero coefficient, and otherwise remove any
one. The generated field is $M$, with $U=p$.

\axis{Negative sign}
We will have a field $F$ of degree $f$, an involution $\tau$, and a
prime $\ff$ above $p$ with $F_\ff/\Q_p$ unramified quadratic and
$\tau$ inducing Frobenius there. Fix embeddings at $\fq,\ff$ into a
common algebraic closure of $\Q_p$. Both completions and the completion
of $J=MF$ coincide, by uniqueness of the unramified quadratic extension.
The local Frobenius restricts to an automorphism $\rho$ of $J$ sending
$\theta$ to its inverse and acting as $\tau$ on $F$. Write
$w=|\mu(J)|$, where $\mu$ denotes the group of roots of unity. Then
$w\le2(fd)^2$ by the totient bound.

Extract
\[
     \theta=\xi x_1^{2^j},\qquad \xi\in\mu(J),\quad x_1\in J^\times ,
\]
with $j\ge0$ maximal. Such a maximum exists by the height lower bound in
bounded degree, applied for this $J$. Thus $x_1$ is a unit at the prime
and its class modulo $\mu(J)J^{\times2}$ is nonzero. Moreover
$x_1\rho(x_1)$ is torsion because its $2^j$th power is torsion. We have
\begin{equation}\label{eq:extraction}
 B=w2^j n,\qquad h(x_1)=2^{-j}T H,\qquad
 v(x_1^B-1)=v(\theta^{wn}-1)\ge a_\fp .
\end{equation}
Valuations here agree in the common unramified completion.

Suppose we have a collection of $\ff$-units $y\in F$ with
$\tau(y)=y^{-1}$, spanning dimension at least $k+1+\log_2 d$ in
$F^\times/F^{\times2}$. Passage to $J^\times/J^{\times2}$ loses at most
$\log_2 d$ dimensions, since $r$ independent classes becoming squares
would give a degree-$2^r$ subextension of $J/F$. Passage modulo torsion
loses at most one more. Choose $k-1$ elements $x_2,\ldots,x_k$ from the
collection independent together with $x_1$ modulo torsion and squares
in $J$. This independence persists in $J'=\Q(x_1,\ldots,x_k)$. It
implies multiplicative independence, since dividing the exponents in
a relation by the largest common power of two would give a torsion
product with an odd exponent. The generator $x_0$ of the $2$-primary
roots of unity in $J'$ is a nonsquare there. Including it gives
independence modulo squares.

The completion of $J'$ is still unramified quadratic. Otherwise
Frobenius would fix $x_2$ and hence $x_2=x_2^{-1}$, a contradiction.
Thus $U=p^2$ and $b\le f[M:\Q]$. Every generator of $G$ has norm to
$\F_p$ in the reduction of $\mu(J)$, giving $|G|\le w(p+1)$. If the
chosen $y$ also have residues in the subgroup of order $u$ generated
by $\overline\theta$, we have the stronger bound
\begin{equation}\label{eq:group}
                    |G|\le w\min\{u2^j,p+1\}.
\end{equation}
In fact every residue generator has order dividing $wu2^j$ by
\eqref{eq:extraction}, and the residue group is cyclic. This use of the
order $u$ is what permits a bound essentially proportional to $n$ even
when $p/n$ is large.

\section{Square classes in one residue coset}\label{sec:box}

The following consequence of the algebraic nonresidue method in
\cite{Brox,Cogentic} is proved in Appendix~\ref{sec:witness}.

\begin{lemma}[Auxiliary field]\label{lem:field}
For every sufficiently large prime $p$ there are a number field $F$ of
degree $f\le8$, an involution $\tau$ of $F$ and a prime $\ff$ above $p$
such that
\[
  \log(2|\Delta_F|)\ll\sqrt{\log p\log\log p},\qquad
  F_\ff/\Q_p\text{ is unramified quadratic},\qquad
  \tau\text{ induces Frobenius at }\ff .
\]
Here $\Delta_F$ denotes the field discriminant and the constant is
absolute.
\end{lemma}

\begin{lemma}[Square classes in a box]\label{lem:box}
Let $F$ be any number field of degree $f\le8$ with an involution $\tau$
of order two. Suppose $Z\to\infty$ and $|\Delta_F|\le Z^{1/100}$.
The elements
\[
 y(z)=\frac{z}{\tau(z)},\qquad
 0\ne z\in\OO_F,\quad |\sigma z|\le Z^{1/f}
                       \quad\text{for every embedding }\sigma
\]
represent at least $Z^{9/10}$ distinct classes in $F^\times/F^{\times2}$
for all sufficiently large $Z$. If $\log(2|\Delta_F|)=o(\log Z)$, they
represent at least $Z^{1-o(1)}$ classes.
\end{lemma}
\begin{proof}
The lattice of algebraic integers has covolume at most
$\sqrt{|\Delta_F|}$ in the real and complex embedding coordinates.
Its shortest nonzero vector has length at least one by the norm.
Minkowski's second theorem gives $f$ independent algebraic integers
with all coordinates $O(\sqrt{|\Delta_F|})$. Taking nonnegative integer
coefficients up to a sufficiently small absolute multiple of
$Z^{1/f}/\sqrt{|\Delta_F|}$ gives
$\gg Z|\Delta_F|^{-f/2}$ nonzero elements in the box.

Each absolute norm is at most $Z$. For a prescribed norm $1\le b\le Z$
there are at most $Z^{o(1)}$ elements in the box. Indeed at most
$\tau_0(b)^f$ ideals have norm $b$ by prime ideal factorization.
Generators of the same ideal differ by units. Every absolute conjugate
of a box element lies between $Z^{-(f-1)/f}$ and $Z^{1/f}$, again by
the norm. Relative to a fixed generator in the box, the logarithms of
the absolute conjugates of the units lie in $[-\log Z,\log Z]^f$.
Divide this cube into boxes of side less than $1/(4\cdot8^4)$.
Two units in the same small box have quotient of height less than
$1/(4\cdot8^4)$, hence a root of unity by \cite[Lemma 4.2]{BGH}.
The roots of unity are bounded in number in these degrees, and there
are $O((1+\log Z)^8)$ small boxes.

If $y(z),y(w)$ have the same square class, $y(zw)$ is a square. In
particular, with $E=F^{\langle\tau\rangle}$,
\[
          \N_{F/E}(zw)=\frac{(zw)^2}{y(zw)}
\]
is a square in $F$. Its valuation at every prime of $E$ away from
$\Delta_F$ is even by lack of ramification. On taking norms from $E$
to $\Q$, the squarefree part of
$|\N_{F/\Q}z|\cdot|\N_{F/\Q}w|$ thus divides $|\Delta_F|$.
The number of ordered pairs of possible norms is at most
\[
       \sum_{b\mid|\Delta_F|}\ \sum_{r\le Z/\sqrt b}\tau_0(br^2)
            \le Z^{1+o(1)}
\]
by the ordinary divisor bound. Multiplicities cost $Z^{o(1)}$ as shown
above. Cauchy--Schwarz on the class sizes now gives at least
$Z^{1-o(1)}|\Delta_F|^{-f}$ classes. Since $f/100\le0.08$, this proves
both claims.
\end{proof}

If $Z<p$ in Lemma~\ref{lem:box}, all the $y(z)$ are $\ff$-units, since
their two coordinates have nonzero norm of size less than $p$. Their
heights are at most $(\log Z)/f$ by using the integral projective
coordinates $[z:\tau(z)]$. Under the local assumptions of
Lemma~\ref{lem:field} the residues lie in the cyclic norm-one group of
size $p+1$. Let $u\mid p+1$. Among $A$ distinct square classes there is
a residue coset modulo the subgroup of order $u$ meeting at least
$Au/(p+1)$ of them. Divide representatives of those classes by one fixed
representative from that coset. The resulting ratios retain the same
number of distinct square classes and have residues in the subgroup of
order $u$. Their heights are at most $2(\log Z)/f$, either by
subadditivity or by the coordinates $[z\tau(w):w\tau(z)]$.

\subsection{An individual prime at the larger cutoff}

For the individual bound and the direct estimates at the larger
cutoff we work up to
$\mathcal X_m^+(n)$, which exceeds the cutoff in
Theorem~\ref{thm:individual}.

Use \eqref{eq:T} and the negative sign. Put $Q=\mathcal X_m^+(n)/n$. Then
\[
          \log Q\sim\frac{\lambda s}{2mY},\qquad
          n/T-1\le p\le nQ,\qquad \log p\sim s .
\]
For a fixed $\kappa>1$ take $Z=Q^\kappa<p$ in the field of
Lemma~\ref{lem:field}. There $\log(2|\Delta_F|)\ll\sqrt{sY}=o(\log Q)$.
The subgroup generated by $\overline\theta$ has index
$(p+1)/u\le (T+1)Q$ in the norm-one group. We obtain at least
$Q^{\kappa-1-o(1)}$ distinct square classes of ratios as above, with
\begin{equation}\label{eq:L}
                 h(y)\le L=\frac{2\kappa}{f}\log Q .
\end{equation}
Their span has dimension at least
$(\kappa-1-o(1))\log_2 Q$. This suffices for the negative-sign construction
of Section~\ref{sec:local} with $k=\floor{2Y/\kappa}$, since
$(\log Q)/Y\to\infty$.

By \eqref{eq:group}, $U/\iota=p^2|G|/(p^2-1)$ can be majorized by
$2w\min\{u2^j,p+1\}$. In the enlarged maximum the first term dominates,
as $\log u\sim s$ and $k\log s=O(Y^2)=o(s)$. To see why the extraction
in \eqref{eq:extraction} costs no uniformity, note that
\begin{equation}\label{eq:cancel}
  2^{-j}\min\{u2^j,p+1\}\big((\log B)/s+k+1\big)\ll_D n(k+1).
\end{equation}
For $j\le3s$ use the first entry in the minimum. Otherwise use
$p\le\exp((1+o(1))s)$ and the exponential decay in $j$.
Substituting \eqref{eq:L} and \eqref{eq:prefactor} in \eqref{eq:yu},
keeping the exponent $k-1$ on $L$, gives
\begin{equation}\label{eq:one}
 a_\fp\ll_D \frac{(k+1)^{3/2}}{L}\,nH
       \left(7e\frac{p-1}{p-2}\frac{mf kL}{2\log p}\right)^k .
\end{equation}
Since $L\asymp_{D,\kappa}s/Y$, the prefactor outside $nH$ and
the $k$th power is $s^{-1+o(1)}$. The base of that power is at most
\[
    (1+o(1))\,7e\frac{m\kappa k\log Q}{s}
               \le (1+o(1))\,7e\lambda=e^{-1}(1+o(1)).
\]
This gives $a_\fp\le nH s^{-1-2/\kappa+o(1)}$.
Taking $\kappa$ arbitrarily close to one proves
\eqref{eq:individual} for this sign. The discarded ideals satisfy a
stronger bound by Lemma~\ref{lem:actions}, since $\log\N\fp\ge\log 2$.
We handle the positive sign in Section~\ref{sec:positive}.

\section{A bound at every order}\label{sec:all}

We prove Theorem~\ref{thm:all}. We will count cofactors in a single
progression. In the proof at the larger cutoff we will use the same
sieve with the roles of the order and the cofactor interchanged.

\begin{lemma}[Gallagher's larger sieve {\cite{Gallagher}}]\label{lem:Gallagher}
Suppose a set of $M_0>0$ distinct integers in an interval of length $X\ge2$
occupies at most $\nu_q$ residue classes modulo each prime $q$ in a
finite set $\mathcal Q$. Then
\[
      M_0\left(\sum_{q\in\mathcal Q}\frac{\log q}{\nu_q}-\log X\right)
                 \le \sum_{q\in\mathcal Q}\log q .
\]
\end{lemma}
\begin{proof}
Sum $\log|u-v|$ over ordered distinct pairs from the set. The sum is
at most $M_0^2\log X$. For each $q$, Cauchy--Schwarz gives at least
$M_0^2/\nu_q-M_0$ congruent ordered distinct pairs. Each contributes
at least $\log q$ to the sum, with contributions from distinct primes
adding by factorization of the difference. Rearranging proves the bound.
\end{proof}

\subsection{Two local estimates}

Put
\[
      A=R/d,\qquad L=\log(dY),\qquad W=\sqrt{sY},\qquad E=cAL .
\]
We choose a small absolute $\kappa>0$ in the first estimate, then a
constant $0<b_0<\kappa$ for the range of sieving primes, then
$c>0$ sufficiently small in terms of $b_0$. Finally take $\eta_0$
sufficiently small in terms of the preceding constants. Uniformly in
the degree range of Theorem~\ref{thm:all},
\[
                 A\ge Y/\eta_0,\qquad Y=o(AL),\qquad AL=o(W).
\]
For the last estimate use $\log(dY)/d\le\log Y$ for large $Y$.
Take the individual $T=t\le 2d^4$ of Lemma~\ref{lem:actions}.
For $p\le X=n\exp(E)$ retained there we have
\[
    p=uh\pm1,\qquad u=n/\gcd(n,t),\qquad
    1\le h\le(2d^4+1)e^E,\qquad \log p\sim s .
\]
There are $O(d^8 e^E)$ candidate rational primes. For each $p$, the
local degree formula gives
\begin{equation}\label{eq:localcount}
                  \sum_{\fp\mid p}\log\N\fp\le d\log p .
\end{equation}

\axis{Saving relative to the order}
For the negative sign we have, with absolute implied constants,
\begin{equation}\label{eq:pointwiseall}
                 a_\fp\le s^{O(1)}nH\exp(-2\kappa A).
\end{equation}
Indeed, choose the field of degree at most eight from
Lemma~\ref{lem:field} and the box of Lemma~\ref{lem:box} with
$Z=\exp(C_0 W)<p$, where $C_0$ is an absolute constant large enough for
$|\Delta_F|\le Z^{1/100}$. The logarithm of the cofactor $(p+1)/u$ is
$O(Y+E)=o(W)$. The selection in Section~\ref{sec:box} thus gives at
least $Z^{9/10-o(1)}$ square classes of ratios with residues in the
subgroup of order $u$ and heights $O(W)$. The dimension of their span
is $\gg W$, greater than $k+1+\log_2d$ for $k=\floor{\kappa A}$.

In \eqref{eq:yu} the degree is at most $8d$, the residue cardinality
is $p^2$, and $U/\iota\ll d^2\min(u2^j,p+1)$ by \eqref{eq:group}.
In the enlarged maximum the first term dominates since $k\log s=o(s)$
and $\log u\sim s$. For $j\le3s$ use $2^{-j}u2^j=u$, and for larger
$j$ use $2^{-j}(p+1)$ to absorb the factor $j$ in the logarithm of the
exponent. As $t\le2d^4$ we obtain, with an absolute constant $C_1$,
\[
        a_\fp\le s^{O(1)}nH(C_1dkW/s)^k .
\]
Choose $\kappa$ so that $C_1\kappa<e^{-3}$. Since $dAW=s$ and
$A\to\infty$, this proves \eqref{eq:pointwiseall}.

\axis{Saving relative to the prime}
Suppose, still with negative sign, that a field $F$ of degree
$f\le(dY)^{1/4}$ admits a prime with unramified quadratic completion
at $p$ and a global involution $\tau$ inducing Frobenius there. Suppose
it has $\gg s^3/f$ independent square classes represented by local
units $y$ with $\tau(y)=1/y$ and $h(y)\ll A$, with absolute constants.
Then
\begin{equation}\label{eq:primeall}
                         a_\fp\le s^{O(1)}pH e^{-6E}.
\end{equation}
Take $k=\ceil{6E}$. The field and torsion arguments in
Section~\ref{sec:local} apply also to this $f$, with degree at most
$fd$ and $w\le2(fd)^2$. The supply of classes exceeds $k+1+\log_2d$.
We have $k\log s=o(s)$ and $U/\iota\ll(fd)^2p$. All factors outside
the power in \eqref{eq:yu} cost at most $s^{O(1)}pH$, since $d,f,k,t$
are polynomial in $s$ and $2^{-j}j\ll1$. The base of the power is
\[
               O(dfk A/s)=O(fL/(dY))
                   =O(\log(dY)/(dY)^{3/4})=o(1).
\]
This proves \eqref{eq:primeall}. For the positive sign use the same
$k$ and rational auxiliary primes below $s^2$. Their heights are
$O(Y)=O(A)$ and the degree is at most $d$, so \eqref{eq:primeall}
holds as well. By \eqref{eq:localcount}, all primes satisfying this
estimate contribute at most $s^{O(1)}e^{-4E}=o(1)$ after division by
$\ph(n)H$.

\subsection{Cyclic fields and power residues}

Put
\[
      J=\floor{\tfrac14\log_2(dY)},\qquad M_0=\exp(b_0 A).
\]
We claim that every remaining prime $p$ must satisfy
\begin{equation}\label{eq:cyclic}
 p\in(\F_q^\times)^{2^\ell}
       \qquad\text{for every prime }\sqrt{M_0}\le q\le M_0
       \text{ with }\ell=v_2(q-1)\le J.
\end{equation}
Here $q\ge s^{10}$ upon taking $\eta_0$ small enough, and $q<p$.

If \eqref{eq:cyclic} fails, Frobenius at $p$ acts nontrivially on the
cyclic subfield of $\Q(\zeta_q)$ of degree $2^\ell$. This follows
from the action $\zeta_q\mapsto\zeta_q^p$. In the chain of subfields
choose the smallest $F$ on which it is nontrivial. The restriction to
$F$ has order two since it fixes the subfield of index two. Thus $F$
has the desired unramified quadratic completion and involution $\tau$.
Its degree $f$ is at most $2^J$.

\begin{lemma}[Short elements in a cyclic field]\label{lem:cyclicshort}
Let $q$ be an odd prime and $F\subseteq\Q(\zeta_q)$ of degree $f$
with an involution $\tau$ of order two. Suppose
$f\log q=o(s)$, $\log p\sim s$ and $p\ne q$. There is an absolute
constant $C_*$ such that for all sufficiently large $s$ there are
at least $s^{9/8}$ independent classes modulo squares in $F$,
represented by elements $y$ that are units above $p$ and satisfy
\begin{equation}\label{eq:cyclicshort}
          \tau y=1/y,\qquad f h(y)\le\tfrac54Y+C_*f\log q .
\end{equation}
If $q\ge s^{10}$ there are at least $s^3$ such classes.
\end{lemma}
\begin{proof}
Use the geometry-of-numbers construction in
\cite[Lemmas 5.2 and 7.4]{PM}, now in a cyclic auxiliary field.
The discriminant satisfies $|\Delta_F|\le q^f$ by the tower law
and the cyclotomic discriminant $q^{q-2}$.
Take $x=s^{5/4}q^{C f}$, where $C\ge10$ is an absolute
constant chosen sufficiently large. Ford and Luca
\cite[Lemma 7, p.~4]{FL}, with prime base $q$ and exponent one,
give
\[
           \pi(x;q,1)\gg\frac{x}{q^{3/2}\log q\log x}.
\]
The finitely many small $q$ outside their range are covered by
the prime number theorem in fixed progressions. The bound
dominates $\sqrt x$ uniformly, and after removing primes
$\le\sqrt x$ there remain at least $s^{9/8}$ choices, or
at least $s^3$ when $q\ge s^{10}$. For instance,
$\log x\ll Y f\log q$, and $q^{C f-3/2}/(f\log^2 q)$ is
bounded below by an absolute positive multiple of $q^2$.

Each such prime $r$ splits completely in $F$. At a chosen prime
$\mathfrak r$ above it, Minkowski's convex body theorem gives
$0\ne z_r\in\mathfrak r$ with
\[
             |\sigma z_r|\le2|\Delta_F|^{1/(2f)}r^{1/f}
                      \qquad(\sigma:F\hookrightarrow\mathbb C).
\]
Indeed use real intervals and complex disks of this radius in the
embedding lattice of the ideal, of covolume
$2^{-r_2}\sqrt{|\Delta_F|}r$ for $r_2$ complex pairs.
The residual ideal $(z_r)/\mathfrak r$ has norm at most
$2^f q^{f/2}<\sqrt x$. Thus the only prime above any selected
rational prime that occurs in $(z_r)$ is $\mathfrak r$, to exponent one.
Since $\tau\mathfrak r\ne\mathfrak r$, the ratios $z_r/\tau z_r$
have an identity matrix of valuations at the chosen ideals.
Their coordinates have norms less than $x^{3/2}<p$ for large $s$.
The displayed embedding bound gives \eqref{eq:cyclicshort}
with $C_*=C+2$.
\end{proof}

Applying the lemma to the smallest field above is valid since
$f\log q\le(dY)^{1/4} b_0R/d=o(s)$. The resulting heights
are $O(A)$ and the supply exceeds $s^3/f$. Hence failure of
\eqref{eq:cyclic} implies \eqref{eq:primeall}, as claimed.

\subsection{The contribution of each level}

There are absolute $c_2,C_5>0$ such that for every sufficiently large
$2^\ell$ and all $x\ge (2^\ell)^{C_5}$,
\begin{equation}\label{eq:FordLuca}
 \pi_\ell(x)=\#\{q\le x:q\text{ prime},\ v_2(q-1)=\ell\}
               \ \ge\ c_2\,\frac{x}{2^\ell\log x}.
\end{equation}
This is \cite[Lemma 7]{FL} with prime base two. The difference of
their two progression counts imposes exact valuation, and the factor
$\sqrt2\log 2$ is absorbed into the constant. Fix an absolute lower
threshold $\ell_0$. For $\ell_0\le\ell\le J$ the bound applies from
$\sqrt{M_0}$ onward, on decreasing $\eta_0$ if necessary, because
$A\ge Y/\eta_0$ and $2^J\le s^{1/8}$. Uniformly in these $\ell$,
\begin{equation}\label{eq:levels}
          \sum_{\substack{\sqrt{M_0}\le q\le M_0\\v_2(q-1)=\ell}}
                   \frac{2^\ell\log q}{q}\gg\log M_0 .
\end{equation}
Indeed on $M_0^{3/4}\le x\le M_0$ subtract the trivial bound
$\pi_\ell(\sqrt{M_0})\le\sqrt{M_0}$ from \eqref{eq:FordLuca}.
Since $M_0^{1/4}/(2^J\log M_0)\to\infty$, the difference is at least
$(c_2/2)x/(2^\ell\log x)$. Partial summation against the decreasing
function $(\log x)/x$ yields \eqref{eq:levels}.

Fix $t$ and hence $u$. For each prime in \eqref{eq:levels} the
surviving $h$ occupy at most $(q-1)/2^\ell$ residue classes. Here we sieve only the negative sign.
For $q\nmid u$ this follows from \eqref{eq:cyclic} by the invertible
affine change $h\mapsto uh-1$. For $q\mid u$ there are no survivors,
as $-1$ has order two and the subgroup in \eqref{eq:cyclic} has odd
order. In the nonempty case, writing $\nu_q$ for the number of classes
occupied, we obtain
\[
                  \sum_q\frac{\log q}{\nu_q}
                    \gg J\log M_0\gg b_0 AL .
\]
Choose $c$ small enough in terms of $b_0$ that this exceeds
$2\log((2d^4+1)e^E)$ for large $n$. Lemma~\ref{lem:Gallagher} gives
at most $O(M_0)$ surviving $h$, since $\sum_{q\le M_0}\log q=O(M_0)$.
Summing \eqref{eq:pointwiseall} over these primes and at most $2d^4$
choices of $t$, the normalized mass is at most
\[
                   s^{O(1)}\exp((b_0-2\kappa)A)=o(1)
\]
by taking $\eta_0$ sufficiently small, since $A\ge Y/\eta_0$.
In fact the last estimate is $O(s^{-10})$ by decreasing $\eta_0$,
since $b_0<\kappa$ and all polynomial costs are absolute.
The other two contributions, from \eqref{eq:primeall} and
Lemma~\ref{lem:actions}, are smaller than any fixed inverse power
of $s$. Together with Lemma~\ref{lem:mass} this proves
Theorem~\ref{thm:all}.
\hfill$\square$

\section{The positive sign and the fourth coefficient}\label{sec:positive}

Fix $D$ as in Theorem~\ref{thm:thin} and use \eqref{eq:T}.
We refine \cite[Corollary 4.5 and Lemma 6.1]{PM} by retaining the
geometric mean of the auxiliary heights. We need one term beyond
the fourth both to evaluate the saving at the upper limit for $p$
and to pass to a nearby order.

Consider a retained positive-sign ideal above $p\le X=\mathcal X_m^+(n)$.
Thus $\log p\sim s$. Write
\[
 Z=(\log p)/m,\quad V=\log Z,\quad
 y=\lambda Z\exp(-1/V),\quad l=\log y,\quad k=\pi(y).
\]
Choose $k-1$ of these $k$ primes by the positive-sign construction
in Section~\ref{sec:local}. Write $A=A_0$, $t=1/V$,
$b=kV/(\lambda Z)$ and $M_y=k^{-1}\sum_{q\le y,\ q\ {\rm prime}}\log\log q$.
The prime number theorem with its classical error gives
\begin{equation}\label{eq:primechoice}
 k/y=l^{-1}+l^{-2}+2l^{-3}+6l^{-4}+24l^{-5}+O(l^{-6}).
\end{equation}
By partial summation $k(\log l-M_y)=\int_2^y\pi(u)/(u\log u)\,du$.
Successive integrations by parts give the integral divided by $y$ as
$l^{-2}+3l^{-3}+11l^{-4}+50l^{-5}+O(l^{-6})$. Indeed the coefficient
of $l^{-j-1}$ is $j!\sum_{i=1}^j1/i$ for $1\le j\le4$.
Dividing by \eqref{eq:primechoice} gives
\begin{equation}\label{eq:mean}
 \log l-M_y=l^{-1}+2l^{-2}+7l^{-3}+33l^{-4}+O(l^{-5}).
\end{equation}

In \eqref{eq:yu} take $x_1=\theta$, $B=n$ and enlarge $U/\iota$
to $p$. The first term dominates as
$k\log((\log p)/k)=o(s)$. Omitting one prime from the product
of all $k$ heights costs at most $1/\log 2$.
Apart from $pH$ the prefactors cost at most $s^{O_D(1)}$.
Since $7e\lambda=e^{-1}$, the saving in the exponent, in units
of $\lambda Z/V$, is $D(t)+O(1/p)$, where
\[
 D(t)=b(1-\log b+\log V-M_y).
\]
To expand this expression set $u=1/l$ and $P(u)=1+u+2u^2+6u^3+24u^4$.
Then $l=V-(A-1)-t$ and $b=e^{-t}Vu(P(u)+O(u^5))$. Consequently
\begin{align*}
 D(t)&=e^{-t}Vu P(u)
  \big(1+t-\log P(u)+u+2u^2+7u^3+33u^4\big)+O(t^5)\\
 &=1+At+(A^2+2)t^2+K_0't^3+Et^4+O(t^5),\\
 E&=A^4+\tfrac{23}2A^2+\tfrac{27}2A+\tfrac{509}{24}.
\end{align*}
Let $D_-$ be this polynomial through degree four with $E$ replaced
by $E-1$. It bounds the saving from below for large $V$, including
the error from $(p-1)/(p-2)$. Thus
\begin{equation}\label{eq:D0}
 a_\fp\le s^{O_D(1)}pH\exp(-D_0(Z)),\qquad
 D_0(Z)=\frac{\lambda Z}{V}D_-(1/V).
\end{equation}
Since $D_0'(Z)=O(1/\log Z)$, the function
$p\exp(-D_0((\log p)/m))$ increases for large $Z$.

\axis{Evaluation at the cutoff}
Put $T_0=1/V_m$, $r=r_m$ and, for $0\le\rho\le1$, set
\[
 F=1+(A+r)T_0+C_mT_0^2+K_mT_0^3+\rho T_0^4,\qquad
 X=n\exp(\lambda z_m T_0 F/2).
\]
The direct estimate uses $\rho=1$. Write $Z_X=(\log X)/m$,
$q=Z_X/z_m=1+rT_0F$ and $U=1+T_0\log q$, so $\log Z_X=V_m U$.
Expanding $U^{-1}$ and collecting coefficients gives
\begin{align*}
 \frac qU D_-(T_0/U)-F&=(E_m-1-\rho)T_0^4+O(T_0^5),\\
 E_m&=E+r(4A^3-6A^2+16A-1)+r^2(6A^2-10A+8)\\
 &\hspace{2em}{}+r^3(4A-13/3)+r^4 .
\end{align*}
For instance $q/U=q-T_0q\log q+T_0^2q(\log q)^2+O(T_0^6)$.
Both this factor and the argument $T_0/U$ affect the fourth coefficient.
All errors are uniform for $0<r\le\lambda/2$. Since $A>4$,
$E_m\ge E>2$, whence
\begin{equation}\label{eq:margin}
 D_0(Z_X)-2\log(X/n)
   =\frac{\lambda z_m}{V_m^5}\big(E_m-1-\rho+O(1/V_m)\big)
   \gg z_m/V_m^5 .
\end{equation}
This gives $a_\fp\ll_D nH/(X/n)$, stronger than
\eqref{eq:individual}. Together with Section~\ref{sec:box}
this proves Theorem~\ref{thm:individual}, including the
distinct-prime assertion by \eqref{eq:localcount} and
$n/\ph(n)\ll Y$.

There are $O_D(X/n)$ candidates in the positive progression
\eqref{eq:sign}. By \eqref{eq:localcount} their relative mass is at most
\[
 s^{O_D(1)}\exp\big(2\log(X/n)-D_0(Z_X)\big)=o(1)
\]
using \eqref{eq:margin}. This disposes of the positive sign in
Theorems~\ref{thm:thin} and~\ref{thm:conditional}.

\subsection{A uniform prime-ideal calculation}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
First take a base whose powers all generate $M$, and write $n$ for
the order. Thus $d=m$, $v=n$. We prove the estimate with normalized
error $O(s^{-10})$. Condition \eqref{eq:control} gives
$m\ll Y^{1-\epsilon}$ and $m^2\ll Y^{1-\epsilon}$, the latter
by Minkowski's discriminant bound $\log(2|\Delta_M|)\gg m$.
In Lemma~\ref{lem:actions} take $T=t\le2m^4$ separately.
The power used there still generates $M$. For either sign we have
$O(m^8 X/n)$ candidate primes, $X=\mathcal X_1^+(n)$, and
$\log p\sim s$ throughout.

We need a prime number theorem uniform on $\sqrt s\le x\le 2s$.
Let $\pi_M^{(1)}$ count prime ideals of degree one above rational
primes unramified in $M$. For every fixed $B>0$,
\begin{equation}\label{eq:pit}
     \pi_M^{(1)}(x)=\operatorname{Li}(x)
                        +O_{\epsilon,A,B}(xY^{-B}).
\end{equation}
For $M=\Q$ this is classical. Otherwise apply Thorner and Zaman
\cite[Theorem 1.1]{TZ} to the identity extension $M/M$, as in
\cite[Lemma 7.2]{PM}. With $Q_M=|\Delta_M|m^m$, the error relative
to the main term, including a possible exceptional-zero term in
that main term, is
\[
 \ll \exp(-c\log x/\log Q_M)+\exp(-c\sqrt{(\log x)/m})
\]
for $x\ge Q_M^{C}$ and absolute $c,C>0$. Here
$\log Q_M=O(Y^{1-\epsilon}\log Y)$, so this applies with error
smaller than every fixed negative power of $Y$.
If a real exceptional zero $\beta$ has
$1-\beta\le(16c_M\log|\Delta_M|)^{-1}$, Stark's argument
\cite[proof of Theorem 1$'$, (26), p.~148]{Stark}
gives a quadratic subfield $E\subseteq M$ with $\zeta_E(\beta)=0$.
This is a zero of the quadratic Dirichlet $L$-function of conductor
$|\Delta_E|$. Siegel's theorem \cite{Siegel} gives
$1-\beta\gg_A|\Delta_E|^{-1/(2A)}\ge Y^{-1/2}$
with an ineffective constant. Outside that range
$1-\beta\gg Y^{-1+\epsilon}$. In either case
$\operatorname{Li}(x^\beta)$ is absorbed by the error
in \eqref{eq:pit}. Higher residue degrees and primes over
ramified rational primes cost $O(m\sqrt x+m\log|\Delta_M|)$.
This proves \eqref{eq:pit}.

For an ideal $\fl$ counted here with norm $\sqrt s<\ell\le 2s$,
use \cite[Lemma 5.2]{PM} or the Minkowski argument in
Lemma~\ref{lem:cyclicshort} to choose $z\in\OO_M$ with
\[
 (z)=\fl\fb,\qquad \N\fb\le C_M^m,\qquad
 C_M^{1-m}\ell^{1/m}\le|\rho z|\le C_M\ell^{1/m},
 \qquad C_M=2|\Delta_M|^{1/(2m)}
\]
for every embedding $\rho$. The lower bound follows by taking
norms. We have $m^2\log C_M=O(Y^{1-\epsilon})$, in particular
$C_M^m<\sqrt s$. Put $b=\N\fb$. As $b\OO_M\subseteq\fb$,
the only positive valuation of $z/b$ is one at $\fl$.
Every archimedean modulus of $z/b$ exceeds one because
$m(2m-1)\log C_M<\log\ell$. Computing the height on the inverse
therefore gives exactly
\[
                         m h(z/b)=\log\ell .
\]
The valuation matrix on the selected ideals is the identity.
All elements are units above $p$.

For the positive sign use these elements for $\sqrt s<\ell\le y$
with $Z=\log p$, $V=\log Z$ and $y=\lambda Z\exp(-1/V)$.
Use all eligible ideals, counting different ideals over the same
prime separately. Their number $k$ and the mean of $\log\log\ell$
satisfy \eqref{eq:primechoice}--\eqref{eq:mean} by
\eqref{eq:pit} and the same partial summation, since the lower
endpoint costs $O(\sqrt s\log Y)$ in the sum. Drop one element
to retain independence with the prescribed base power.
In \eqref{eq:yu} the degree $m$ is cancelled in $k-1$ factors
by the exact heights, and the remaining factor $m$ is harmless.
Thus \eqref{eq:D0}--\eqref{eq:margin} apply with subscript one
and at most polynomial costs in $s$.

For the negative sign take $F=M$ with the involution from
Lemma~\ref{lem:actions}. Use one representative from each orbit
on the ideals with $s<\ell\le2s$. No such ideal is fixed, since
its completion is $\Q_\ell$. The elements $z/\tau z$ have
independent square classes by their valuations on the representatives,
and $m h(z/\tau z)\le\log\ell+m\log C_M\le(1+o(1))Y$.
Indeed both projective coordinates $[z:\tau z]$ are integral
and at every embedding their maximum modulus is at most
$C_M\ell^{1/m}$. There are $(1/2+o(1))s/Y$ orbits. Use
$k=\floor{3\lambda s/(2Y)}$ in Section~\ref{sec:local}.
Here $J=M$, so the degree is at most $m$, $U=p^2$ and
$U/\iota\ll m^2 p$. The base of the $k$th power in
\eqref{eq:yu} is at most $(1+o(1))3/(4e)$, giving
$a_\fp\le s^{O(1)}pH\exp(-3\lambda s/(2Y))$.
Indeed $k\log((2\log p)/k)=o(s)$, and the extraction exponent
is absorbed by $2^{-j}(s+j)\ll s$. This is stronger than
needed since $2\log(X/n)\sim\lambda s/Y$.
Together with \eqref{eq:localcount}, the candidate count and the
discard in Lemma~\ref{lem:actions}, both signs give the claimed
$O(s^{-10})$ error.

Finally take arbitrary ambient degree. Apply \eqref{eq:transfer}
with $s=\log v$, discarding $J>\exp(s/Y^6)$ using \eqref{eq:tail}.
For every remaining $L\ge v\exp(-2s/Y^6)$, the same field $M$
satisfies \eqref{eq:control} at $L$ with $\epsilon/2$ and $2A$.
Since $s/Y^6+\log w=o(s/Y^5)$, the comparison in the proof of
Theorem~\ref{thm:lift} gives $\mathcal X_1(v)\le\mathcal X_1^+(L)$.
The bound just proved at $L$ absorbs $mw\le 2m^3$, including
the nonprimitive error of Lemma~\ref{lem:mass}. Use
Lemma~\ref{lem:twistmass} and \eqref{eq:Z} to conclude.
\end{proof}

\subsection{A relative degree in the cutoff}

When a fixed subfield detects inversion, the cutoff needs only
the relative degree, with no discriminant condition on $M$.

\begin{proposition}[Relative degree]\label{prop:relative}
Fix a number field $E$ and $\delta>0$. Suppose $E\subseteq M$
and $b=[M:E]$ is odd. With $x=v$ as in Theorem~\ref{thm:lift},
uniformly with no bound on $d$ and
\begin{equation}\label{eq:relrange}
              b\le c_\delta\,\frac{s}{(Y\log Y)^2}
\end{equation}
for a sufficiently small $c_\delta>0$, one has
$W_n(p\le X_b(v;C_b-\delta))=o(\ph(n)H)$ at every large $v$.
The complementary assertion of Theorem~\ref{thm:lift} holds at
this cutoff. With $x=n$, the conclusion of
Corollary~\ref{cor:original}, part 2, holds without exceptions
on replacing $m$ by $b$ throughout that part and $m\le D$ by
\eqref{eq:relrange} with a smaller constant. Here only the
third-term assertion of that part is intended.

More generally, the oddness assumption may be replaced by the
absence of an $E$-automorphism of $M$ taking some positive power
of $\alpha$ in $M$ to its inverse.
\end{proposition}

For instance if $M$ has odd degree $b$ over $\Q(i)$, this gives
$X_b$ in place of $X_{2b}$, even when inversion occurs. Taking
$E=\Q$ covers every odd $m$ in the stated range.
For bases without inverse conjugacy, \cite[Theorem A.1, p.~51]{PM}
reaches a wider range of ambient degrees at a smaller leading
coefficient. Here only the relative degree is restricted.

\begin{proof}
First take a base all of whose powers generate $M$ and write $n$
for the order. Put $f_0=[E:\Q]$, $z=s/b$, $V=\log z$ and
$X=X_b(n;C_b-\delta)$. In this direct step allow any fixed
constant in \eqref{eq:relrange}. Then
$z/V^3\gg Y^2/\log Y$ by monotonicity of $z/(\log z)^3$.
Here we retain a fixed loss in the third coefficient to allow the
wider degree range.
We give the extension of Lemma~\ref{lem:actions}
following \cite[Lemmas A.3--A.8]{PM}. Here $m=f_0 b=o(s/(Y\log Y))$,
so the normal closure still has degree $n^{o(1)}$. In the residue
count of Lemma~\ref{lem:actions}, $g_q\le s$, so $q^a/g_q\le s^{3/4}$ implies
$q^a\le s^{7/4}$ and the same triple count costs $\exp(o(s))$.
For the remaining factors $\log g_q\le(4/7)\log(q^a)$.
There are at most $n^{4/7+o(1)}$ residues $r$.

Take a Frobenius lift $\sigma$ as before. If the first three
iterates $\alpha,\sigma\alpha,\sigma^2\alpha$ are independent
modulo torsion, pigeonhole a nonzero relation on $1,r,r^2$
modulo $n$ with coefficients bounded by $\ceil{n^{1/3}}$.
The corresponding product of iterates minus one is nonzero,
has height $O(n^{1/3}H+1)$ and vanishes to order at least $A$
by the same lifting argument. Grouping by the residue and the two
conjugates costs total weight at most $n^{19/21+o(1)}H$.
Otherwise the rational span modulo torsion of the entire orbit
has dimension at most two, by translating the first dependence.
The induced finite-order linear map has order dividing $12$,
since the only cyclotomic polynomials of degree at most two have
indices $1,2,3,4,6$. Thus $\sigma^{12}\alpha/\alpha$ has torsion
order $j\le2m^4$. Reduction gives $n\mid j(r^{12}-1)$, allowing
at most $\sum_{j\le2m^4}2j\,12^{\omega(n)}=n^{o(1)}$ residues.
The two-variable argument now applies to these residues.
The ramified estimate is unchanged. This proves the two actions
with $T=t\le2m^4$ and the stated larger discard.
All powers still generate $M$.
There are $O(m^8X/n)$ candidates and $\log p\sim s$.

For the positive sign apply the ideal construction in the proof
of Theorem~\ref{thm:field} in $E$, now with $Z=(\log p)/b$
and $\sqrt Z<\ell\le \lambda Z\exp(-1/\log Z)$.
As $\sqrt Z\to\infty$ and $E$ is fixed, all height and
unramifiedness conditions above hold. Each height is
$(\log\ell)/f_0$. Thus in \eqref{eq:yu} the degree $m$ of
$M$ becomes $b$ except for the polynomial cost of the base. Equations~\eqref{eq:primechoice}--\eqref{eq:mean}
apply by the fixed-field prime
ideal theorem. At the present $X$, expansion through $V^{-2}$
in the parenthesis gives $D_0((\log X)/b)-2\log(X/n)
=(\delta+O_\delta(1/V))\lambda z/V^3$. This is uniform in
$r_b\le\lambda/2$, and
$k\log((\log p)/k)\ll(z/V)(\log b+\log V)=o(s)$.
As $Y=o(z/V^3)$, even after the candidate count the relative
weight is $\ll\exp(-c'_\delta z/V^3)$ with $c'_\delta>0$.

For the negative sign, the involution $\tau$ of $M$ cannot fix
$E$ pointwise by the hypothesis. Indeed such an involution
would force $[M:E]$ even by the fixed field theorem.
The $\tau$-stable field $F=E\tau(E)\subseteq M$ lies in the
normal closure of $E$, so only finitely many $F$ occur.
Since $\tau$ fixes the chosen prime and acts nontrivially on $F$,
the completion of $F$ is the same unramified quadratic field
as that of $M$.

Take one degree-one ideal per orbit in $F$ with norm in
$[z,2z]$. As $z\to\infty$, the thresholds in Theorem~\ref{thm:field}
hold for all these $F$. This gives $(1/2+o(1))z/V$ independent
classes with $fh(y)\le V+O_E(1)$, $f=[F:\Q]\ge f_0$.
Here $J=MF=M$.
Use $k=\floor{3\lambda z/(2V)}$ in \eqref{eq:yu}. The base of
the $k$th power is at most $(1+o(1))3f_0/(4ef)$ because the
generated degree is at most $m$ and $\log U\sim2s$.
This saves at least $3\lambda z/(2V)$ in the exponent before
polynomial costs, whereas $2\log(X/n)\sim\lambda z/V$.
This proves the direct estimate, also for $Z_n$ since
$n\ge2^{m+1}$ and the nonprimitive estimate in the proof of
Lemma~\ref{lem:mass} still applies.

For the descent, put $s=\log v$. The automorphism hypothesis
persists for $\theta$ in \eqref{eq:transfer}, since some power
of $\theta$ is a positive power of $\alpha$. In \eqref{eq:moment}
use $\sigma=(\log Y)/(2Y)$ instead. The same geometric sum gives
\[
       \log\mathbb E J^\sigma\ll
          \sigma\sum_{\ell\mid a,\ \ell\ {\rm prime}}
                    \frac{\log\ell}{\ell^{1-\sigma}}=o(Y).
\]
Indeed the terms up to $s^{3/2}$ cost
$O(Y^{3/4}\log Y)$ by Mertens' estimate, and the rest cost
$O(\sigma s/(s^{3/2})^{1-\sigma})$. The contribution from
$\log J>40Y^2/\log Y$ is therefore
$O(m^7s^{-20+o(1)})=o(1)$. Otherwise
$L\ge v\exp(-41Y^2/\log Y)$. At $v$, \eqref{eq:relrange} gives
\[
         z_b/V_b^3\ge (1+o(1))\frac{Y^2}{8c_\delta\log Y}.
\]
Hence the margin $\delta\lambda z_b/(4V_b^3)$ pays for the
change in order on comparing to $X_b(L;C_b-\delta/2)$,
for $c_\delta$ small enough. For $L\ge v$ monotonicity suffices.
The direct estimate at $L$ with twice the degree constant absorbs
$mw$ in \eqref{eq:transfer}. Apply Section~\ref{sec:descent} for
the complementary and original-order comparisons, shrinking
$c_\delta$ for the halved margin. The starting order in the
latter case may depend on $E,\delta,\mathcal L$.
\end{proof}

\section{Small quadratic nonresidues}\label{sec:small}

We give the bounds needed in the negative case under information on
$b(p)$. The following function records the height cost of the
auxiliaries, in units of $Y$,
\[
 L(a)=
 \begin{cases}
     \tfrac12+\tfrac a4,&1<a\le2,\\
     a/2,&a\ge2 .
 \end{cases}
\]
Here $a$ describes an upper bound $s^a$ for the least nonresidue.
For $a<2$, allowing both integer coordinates of a quadratic element to
vary gives a strict saving over height $Y$.

\begin{lemma}\label{lem:small}
Fix $a>1$ and $\eps>0$. At every retained negative-sign ideal with
$p\le \mathcal X_m^+(n)$ and $b(p)\le s^a$, for all sufficiently large $n$ in
terms of $D,a,\eps$ we have
\begin{equation}\label{eq:small}
     a_\fp\le pH\exp\left(-\left(\frac{1}{L(a)}-\eps\right)
                                      \frac{\lambda s}{mY}\right).
\end{equation}
\end{lemma}

\begin{proof}
Fix a small $\sigma>0$ and put $A=a+\sigma$, $R_0=10s^{\max(1,A/2)}$.
Let $\mathcal Q$ be the primes in $[R_0,2R_0]$ and call a positive
squarefree integer $\ell\le s^A$ good if $(\ell/q)=1$ for at least
$|\mathcal Q|/4$ of these primes. In the following symbol sums the
denominator is odd and we use the Jacobi symbol, with zero allowed.

\axis{Choice of a good radicand}
There are $O_{A,\xi}(s^\xi)$ exceptions to goodness for every fixed
$\xi>0$. Indeed at an exception the symbol sum over $\mathcal Q$ has
absolute value at least $|\mathcal Q|/3$ for large $n$, since at most
$O_A(1)$ terms vanish. Squaring and dropping the diagonal gives
\[
      \left|\sum_{\substack{q,q'\in\mathcal Q\\q<q'}}
                     \leg{\ell}{qq'}\right|\gg|\mathcal Q|^2.
\]
The quadratic large sieve of Heath-Brown \cite[Theorem 1]{HB} gives
\[
 \sideset{}{^*}\sum_{r\le R_1}
        \left|\sideset{}{^*}\sum_{t\le R_2}b_t\leg rt\right|^2
    \ll_\varepsilon (R_1 R_2)^\varepsilon(R_1+R_2)
                  \sideset{}{^*}\sum_{t\le R_2}|b_t|^2
\]
for $R_1,R_2\ge2$, with stars restricting to positive odd squarefree
integers. We use its dual form as in \cite[Lemma 8.1]{PM}. Take
$R_1=s^A$, $R_2=4R_0^2$ and coefficients supported on the products
$qq'$ with $q<q'$. The sum of the squares of the preceding symbol sums
over odd squarefree $\ell$ is
$\ll_{A,\xi}s^{\xi/2}(s^A+R_0^2)|\mathcal Q|^2$, choosing the sieve
exponent sufficiently small. For $\ell=2\ell'$ use $\ell'$ odd with
the coefficients multiplied by $(2/qq')$. Since
$|\mathcal Q|\gg R_0/\log R_0$ and $s^A\le R_0^2$, division by
$|\mathcal Q|^4$ proves the assertion.

The least nonresidue $b(p)$ is prime by multiplicativity. Choose a prime
$r\le s^\sigma$ different from $b(p)$ such that $r$ and $b(p)r$ are both
good, possible by the preceding estimate with $\xi=\sigma/2$ and the
prime number theorem. One of the two, say $\ell$, is a nonresidue modulo
$p$. Thus $F=\Q(\sqrt{\ell})$ has the required unramified quadratic
completion at $p$ and many split primes $q\in\mathcal Q$. Write $\tau$
for conjugation.

\axis{Short vectors}
For each of these split primes construct
\[
     z_q=u_q+v_q\sqrt\ell,\qquad y_q=z_q/\tau(z_q),\qquad
     D_q=|u_q^2-\ell v_q^2|
\]
with $q\mid D_q$ and $0<D_q<q^2$. If $A\ge2$, take $v_q=1$ and
$u_q$ a centered square root of $\ell$ modulo $q$. Then
$D_q\le q^2/4+s^A<q^2$ and
$\log(|u_q|+\sqrt\ell)\le (A/2)Y+O(1)$.

For $A<2$ take a root $w$ of $\ell$ modulo $q$ and put
$J_0=\floor{s^{1/2-A/4}}$. Among $0,w,\ldots,J_0w$ modulo $q$ two
residues lie in the same one of $J_0$ equal subintervals of $[0,q)$.
Taking their difference with positive index difference gives
\[
    1\le v_q\le J_0,\qquad |u_q|\le q/J_0,\qquad
                    u_q\equiv wv_q\pmod q .
\]
Thus $|u_q|+v_q\sqrt\ell\ll s^{1/2+A/4}$ and
$D_q\ll s^{1+A/2}<q^2$ for large $n$. In both cases $D_q$ is nonzero
since $\ell$ is nonsquare, and the projective coordinates
$[z_q:\tau(z_q)]$ give
\[
                         h(y_q)\le L(A)Y+O(1).
\]

Exactly one prime over $q$ divides $z_q$, with valuation one. At that
prime $y_q$ also has valuation one. For a smaller selected prime $q'$,
the integer $D_{q'}/q'$ is smaller than $q'$, hence $q\nmid D_{q'}$.
The largest prime in any nonempty product of distinct $y_q$ therefore
detects a nonsquare, as in \cite[Lemma 8.4]{PM}. We have independence
modulo squares, and $\tau(y_q)=y_q^{-1}$. All are units at $p$ since
$D_q<p$.

\axis{The local estimate}
Take $k=\floor{\lambda s/(mL(A)Y)}$. The supply $|\mathcal Q|/4$
is sufficient for Section~\ref{sec:local}. When $A\le2$ it is
asymptotic to $(10/4)s/Y$, while $\lambda/(mL(A))<1$.
When $A>2$ it is larger still. The generated degree is at most $2m$,
$U=p^2$ and $U/\iota$ in \eqref{eq:yu} is at most a constant times
$p$ by the norm argument of Section~\ref{sec:local}. In the enlarged maximum the first term dominates since
$k\log((2\log p)/k)=o(s)$. Thus
\[
  a_\fp\le s^{O_D(1)}pH
     \left(7e\frac{p-1}{p-2}
      \frac{2mk(L(A)Y+O(1))}{2\log p}\right)^k .
\]
The polynomial cost follows from \eqref{eq:extraction} and the
boundedness of $2^{-j}j$. The base is at most $e^{-1}(1+o(1))$ and
$Y=o(k)$. First take the parameter $\sigma$ so small that
$1/L(A)>1/L(a)-\eps/2$, then take $n$ sufficiently large. This proves
\eqref{eq:small}.
\end{proof}

\section{Counting primes along one progression}\label{sec:oneorder}

Let $X$ be $\mathcal X_m^+(n)$ or the smaller cutoff of
Theorem~\ref{thm:conditional}. Write
\[
      B_0=\frac{\lambda s}{mY},\qquad
      Q_0=\ceil{(T+1)X/n},\qquad \log Q_0=(c_1+o(1))B_0 ,
\]
where $c_1=1/2$ at $\mathcal X_m^+(n)$. A retained negative-sign prime satisfies
$p=uh-1$ with $1\le h\le Q_0$ and $u=n/\gcd(n,T)$.

\begin{lemma}\label{lem:progression}
For fixed $a>1$, the number of primes $p\le X$ in this progression with
$b(p)>s^a$ is at most
\[
                 Q_0^{\beta(a)+o(1)},\qquad
                 \beta(a)=\frac{a}{2a-1}.
\]
\end{lemma}
\begin{proof}
Select the primes $q$ in $[s^a/2,s^a]$ not dividing $u$. Their number
$K_0$ is $\gg_a s^a/Y$, since $\omega(u)\ll s/Y$.
At each prime being counted, $(q/p)=1$ for every selected $q$.
After fixing $p$ modulo four, quadratic reciprocity supplies signs
$\epsilon_q$ with
\[
                   \sum_q\epsilon_q\leg{uh-1}q=K_0 .
\]
Raise the sum to the power $2l$ and sum over all integers
$1\le h\le Q_0$. Tuples with square product contribute at most
$Q_0(2l)^l K_0^l$, by pairing the positions. For a tuple with nonsquare
product $b$, the Jacobi character modulo $b$ is nonprincipal. Since
$\gcd(u,b)=1$, its sum along $uh-1$ is a constant of modulus one times
its sum over an interval of integers. The Pólya--Vinogradov inequality
bounds this by $O(\sqrt b\log b)$, also for imprimitive characters.
Indeed, if $b=dr^2$ with $d>1$ squarefree, remove the coprimality
condition with $r$ by inclusion-exclusion. Each nonzero term reduces to
the primitive interval bound $O(\sqrt d\log d)$ for $(\cdot/d)$ by a
change of variable, and the number of terms is at most $r$.
Here $b\le s^{2al}$. Dividing by $K_0^{2l}$
and allowing both classes modulo four gives the bound
\[
                 \ll Q_0(2l/K_0)^l+s^{al}l\log s .
\]
Take $l=\floor{\log Q_0/((2a-1)Y)}$. Then
$\log(K_0/(2l))\ge(a-1+o(1))Y$, giving the claim.
\end{proof}

\begin{proposition}\label{prop:pointwise}
Fix $\nu\ge2$. Take $X=\mathcal X_m^+(n)$ if $\nu<\nu_*$,
or the smaller cutoff of Theorem~\ref{thm:conditional} for any
$\nu\ge2$ with $c_1$ in its stated range. At every order the mass up
to $X$ from retained negative-sign ideals with $b(p)\le s^\nu$ is
$o_{D,\nu,c_1}(\ph(n)H)$. This estimate does not assume \eqref{eq:nr}.
\end{proposition}
\begin{proof}
For $b(p)\le s^{3/2}$ apply Lemma~\ref{lem:small} with $a=3/2$,
count all $Q_0$ candidates and use \eqref{eq:localcount}. After
division by $\ph(n)H$ the resulting bound is
\[
           s^{O_D(1)}\exp\big((2c_1-8/7+\eps+o(1))B_0\big)=o(1)
\]
for small enough $\eps$. On a range $s^a<b(p)\le s^{a'}$ with
$3/2\le a<a'\le\nu$, apply Lemma~\ref{lem:progression} at $a$ and
Lemma~\ref{lem:small} at $a'$. The normalized bound becomes
\[
      s^{O_D(1)}
      \exp\big((c_1(1+\beta(a))-1/L(a')+\eps+o(1))B_0\big).
\]
On the compact interval $[3/2,\nu]$ we have
$c_1(1+\beta(a))<1/L(a)$. Indeed for $a\le2$ use $\beta(a)<1$ and
$L(a)\le1$. For $a\ge2$ the condition reads
\[
              c_1<\frac{2(2a-1)}{a(3a-1)} .
\]
The right side decreases for $a\ge2$ and equals $1/2$ precisely at
$a=(9+\sqrt{33})/6$ in that range. A sufficiently fine fixed partition
therefore gives a strict uniform margin for consecutive endpoints $a,a'$.
Taking $\eps$ smaller than half this margin proves the claim after
summation.
\end{proof}

Under \eqref{eq:nr}, the uniform relation $\log p\sim s$ gives
$b(p)\le s^{\nu+o(1)}$ throughout the retained range. Increasing $\nu$
slightly preserves the strict inequalities in the proposition.
Combining with Section~\ref{sec:positive} and
Lemma~\ref{lem:actions} proves Theorem~\ref{thm:conditional}.
\hfill$\square$

\subsection{Orders with a suitable divisor}

\begin{proof}[Proof of Theorem~\ref{thm:divisor}]
Consider first $d\le D$, $T=T_D$ and $u=n/\gcd(n,T)$.
By the positive-sign estimate and Proposition~\ref{prop:pointwise},
it suffices to bound the negative sign for $p=uh-1$ with $b(p)>s^\nu$.
If $p\equiv3\bmod4$, the field $\Q(i)$ supplies independent classes
of height $(1/2+o(1))Y$ by using the quotients of Gaussian primes by
their conjugates above the primes $r\equiv1\bmod4$ in
$[s\log s,2s\log s]$. They have distinct detecting valuations and
are units at $p$. The local argument below applies to this field as well.
We may thus assume $p\equiv1\bmod4$, excluding $4\mid u$.

If $P(n)\nmid 2T$, there is now an odd prime $q\mid u$ satisfying
\eqref{eq:test}. In the first case quadratic reciprocity gives
$(q/p)=(p/q)=(-1/q)=-1$, contradicting the condition on $b(p)$.
In the second case take the cyclic subfield of $\Q(\zeta_q)$ of
degree $f=2^{v_2(q-1)}$. Since $p\equiv-1\bmod q$ and the subgroup
fixing this field has odd order, Frobenius is an involution of
order two. Choose $\kappa_0$ with $2C_*\kappa_0<1/4$.
Lemma~\ref{lem:cyclicshort} gives more than $s$ independent
classes with $fh(y)\le(3/2)Y$. This works even with $2\kappa_0$
in the test.

For either field take $k=\floor{4\lambda s/(3mY)}$ in
Section~\ref{sec:local}. The generated degree is at most $mf$,
$f=O(Y)$, $U=p^2$ and $U/\iota\ll_D f^2p$. The first entry in
the enlarged maximum dominates since $k\log((2\log p)/k)=o(s)$.
The remaining power in \eqref{eq:yu} has base at most
\[
      (1+o(1))\,7e\frac{mfk}{2s}\frac{3Y}{2f}
                    \le e^{-1}(1+o(1)).
\]
All prefactors apart from $pH$ cost $s^{O_D(1)}$ as in
Lemma~\ref{lem:small}. Summing over $O_D(\mathcal X_m^+(n)/n)$ candidates
gives normalized mass at most
$\exp((-1/3+o(1))\lambda s/(mY))$, as required.

For arbitrary $d$, return to the notation of \eqref{eq:transfer}
with $m\le D$. In the intervening range of its proof,
$\log L\sim\log v$. Use any slightly larger admissible $\nu$ in
the preceding argument and $2\kappa_0$ in place of $\kappa_0$.
Every prime selected at $v$ therefore still qualifies at $L$
if it divides $L$. The bounded-degree conclusion for $\theta$
can fail to apply only if $P(v)$ divides $2T_D w J$, because
$v=\gcd(v,w)J\gcd(a,L)$. Consequently
\[
       P(v)/\gcd(P(v),2T_D w)\ \mid\ J .
\]
The probability of this event is bounded by the reciprocal totient
of the left side, by Lemma~\ref{lem:loss} if that side divides
$a$, and is zero otherwise. It tends to zero if $P(v)\to\infty$, uniformly
for $m\le D$. Use $Z_L(\theta)\ll_D1$ for this event in
\eqref{eq:transfer}. The tail and the nonintervening orders are
already covered in the proof of Theorem~\ref{thm:lift}.
\end{proof}

\section{Forcing quartic residues}\label{sec:quartic}

We now prove Theorem~\ref{thm:thin}. Fix an even $m\le D$ and use the
common $T$ from \eqref{eq:T}. Throughout the rest of this proof put
\[
 S=\log N,\qquad Y_0=\log S,\qquad \Lambda=\frac{Y_0}{\log2},
 \qquad Q=\ceil{\max_{n\in[N,2N]}(T+1)\mathcal X_m^+(n)/n}.
\]
Thus $\log Q=(c_0+o(1))S/Y_0$ with $c_0=\lambda/(2m)$.
By Lemma~\ref{lem:actions}, Section~\ref{sec:positive} and
Proposition~\ref{prop:pointwise} at $\nu=11/5$, it suffices to handle
negative-sign primes
\begin{equation}\label{eq:admit1}
 p=uh-1,\qquad u=n/\gcd(n,T),\qquad
 h\le Q,\qquad p\ge N/T-1,\qquad b(p)>S^{11/5}.
\end{equation}
In particular every positive integer up to $S^{11/5}$ is a square
modulo $p$.

We will use Section~\ref{sec:local} in a convenient form. Suppose a
field $F$ of degree $f\le4$ has a prime with unramified quadratic
completion at $p$ and a global involution $\tau$ inducing Frobenius.
If it has $\gg S$ independent square classes represented by local
units $y$ with $\tau(y)=1/y$ and $h(y)\le L Y_0+O(1)$, for fixed
$L>0$, then
\begin{equation}\label{eq:quarticlocal}
                   a_\fp\le nH Q^{\,1-4/(fL)+o(1)}.
\end{equation}
Indeed, take $k=\floor{2\lambda S/(mfLY_0)}$, $U=p^2$, degree at most
$mf$ and $U/\iota\ll_D p$ in \eqref{eq:yu}. The $k$th power has
base at most $(1+o(1))/e$ as in the proof of Lemma~\ref{lem:small}.
The other factors apart from $pH$ cost $S^{O_D(1)}$, giving a saving
of $Q^{-4/(fL)+o(1)}$ relative to $pH$.

For $p\equiv3\bmod4$ take $F=\Q(i)$ and use one Gaussian prime $\rho$
above each prime $r\equiv1\bmod4$ in $[S\log S,2S\log S]$. This gives
$\gg S$ independent $y=\rho/\bar\rho$ of height $(1/2+o(1))Y_0$.
Formula \eqref{eq:quarticlocal} with $L=2/3$ suffices to sum over all
$Q$ choices at normalized cost $o(1)$. We may thus assume
$p\equiv1\bmod4$.

Fix $\eps\in(0,1/100)$ and set
\[
                 a_0=4/3+\eps,\qquad a_1=2+\eps .
\]
Here the symbols $a_0,a_1$ denote exponents for two ranges of primes.
In either range we obtain a penalty for a prime failing a fourth-power
condition. It is larger for the smaller range.

\begin{proposition}\label{prop:fourth}
For either $a\in\{a_0,a_1\}$ put $Z=S^a$. There is a set
$\mathcal R_a$ of $\gg Z/\log Z$ primes $q\equiv1\bmod4$ in
$[Z,2Z]$, depending only on $S,a$. For a prime $p\equiv1\bmod4$
in \eqref{eq:admit1}, failure of
\begin{equation}\label{eq:pass}
                 p\in(\F_q^\times)^4 \quad
                   \text{for every }q\in\mathcal R_a
\end{equation}
implies
\begin{equation}\label{eq:betafour}
             a_\fp\le nH Q^{-\beta_a+o(1)},\qquad
             \beta_a=\frac1{1/2+a/8}-1 .
\end{equation}
In particular $\beta_{a_0}>1/2-\eps$ and $\beta_{a_1}>1/3-\eps$.
\end{proposition}

We first construct many independent classes in $\Q(\sqrt[4]q)$.
We then handle the Gaussian prime factors of $q$, to reverse the
arguments of the quartic symbol.

\subsection{An additive large sieve}

Here is the estimate needed for both constructions. For $l=1$ or 2,
let $\xi_j\in(\R/\Z)^l$ have mutual Euclidean torus distance at least
$1/R_0$, $R_0\ge1$. For $X\ge1$,
\begin{equation}\label{eq:als}
 \sum_{\substack{x\in\Z^l\\\|x\|_\infty\le X}}
      \left|\sum_j c_j e^{2\pi i x\cdot\xi_j}\right|^2
               \ll (X+R_0)^l\sum_j|c_j|^2 .
\end{equation}
Indeed, majorize the box indicator by
$2^l\prod_\nu(1-|x_\nu|/B)_+$ with $B=\ceil{2X+2R_0}$.
The Fourier sum in one coordinate is the Fej\'er kernel, bounded by
$O(B/(1+B\|\xi\|)^2)$, where $\|\xi\|$ denotes distance to the
nearest integer. For any fixed frequency divide the torus of
differences into cubes of side $1/B$. Each contains $O(1)$ points
by separation. Summing the product of the one-dimensional squared tails
gives $O(B^l)$ for the sum of the absolute values of the transformed
weights in each row. Expand the square and use
$2|c_jc_k|\le |c_j|^2+|c_k|^2$ to obtain \eqref{eq:als}.

\subsection{Short elements in a pure quartic field}

Let $P$ denote the primes $q\equiv1\bmod4$ in $[Z,2Z]$. For a positive
fraction of $P$ we shall construct $\gg S$ independent square classes
represented by
\[
          y=\frac{x+v\gamma}{x-v\gamma},\qquad \gamma=\sqrt[4]q,
          \qquad h(y)\le (1/2+a/8)Y_0+O(1).
\]
Put $L=1/2+a/8$, $U_0=10 S^L$, $V_0=S^{1-L}$. Let $\mathcal B$
consist of the coprime integer pairs
$U_0\le x\le2U_0,\ V_0\le v\le2V_0$. Their count $M_1$ is
$(6/\pi^2+o(1))U_0V_0\asymp S$ by M\"obius inversion. For each
pair and each $q$ the norm
\[
                  B_q(x,v)=x^4-qv^4
\]
is positive and has logarithm $(2+a/2)Y_0+O(1)$ uniformly, by the
factor 10 in $U_0$. The projective coordinates give the height bound.

Give equal weight to the choices in $P\times\mathcal B$. Recall
$|P|\asymp Z/\log Z$. We show that for a positive fraction of the
choices the integer $B_q(x,v)$ has a prime factor $r>S^{1+\eps}$
of valuation exactly one.

\axis{Small prime powers}
Put $\theta_0=1/1000$. For $r^j\le S^{\theta_0}$, $r$ prime and
$j\ge1$, all pairs contributing to divisibility have $r\nmid v$.
A unit has at most eight fourth roots modulo $r^j$ by the unit group
structure, including $r=2$. For fixed $v$ the permitted $x$ occupy
at most eight classes. The fraction of pairs with $r^j\mid B_q$
is therefore at most $40/r^j$ for large $S$, uniformly in $q$.
Their contribution to the average logarithm is at most
\[
                  40\sum_{r^j\le S^{\theta_0}}\frac{\log r}{r^j}
                           =(40\theta_0+o(1))Y_0 .
\]

For $j\ge2$, $r^j>S^{\theta_0}$, the contribution is $o(Y_0)$, even
counting the entire logarithm of $B_q$ whenever any such power occurs.
For each fixed pair the possible $q$ lie in at most one class modulo
$r^j$. Their proportion is $O(Y_0(1/r^j+1/Z))$. We have
$r\ll S^{1+a/4}$, $j=O(Y_0)$. The $1/Z$ term costs
$O(Y_0^2 S^{1-3a/4})=o(1)$ since $a>4/3$. The sum of $r^{-j}$ in
this range is $O(S^{-\theta_0/2})$. For $r>S^{\theta_0/2}$ sum
the tails starting at $j=2$, and for smaller $r$ each tail starts
below $S^{-\theta_0}$. The exceptional fraction is thus $o(1)$.

\axis{The remaining small primes}
For $S^{\theta_0}<r\le S^{1+\eps}$ write
\[
 m_r(b)=\#\{(x,v)\in\mathcal B:r\nmid v,\ x^4\equiv b v^4\bmod r\}.
\]
We have
\begin{equation}\label{eq:mr}
           \sum_{b\bmod r}m_r(b)^2
                  \ll S^{o(1)}(M_1^2/r+M_1).
\end{equation}
Indeed the counted quadruples satisfy $xv'\equiv\omega x'v\bmod r$
for one of at most four fourth roots of unity $\omega$, also when both
products vanish modulo $r$. Both products are $O(M_1)$, giving
$O(M_1^2/r+M_1)$ pairs of products for each $\omega$. Each positive
integer so obtained has $S^{o(1)}$ factorizations by the divisor bound.

The constant Fourier coefficient of $m_r$ is at most $M_1/r$.
By \eqref{eq:mr} and Parseval, the sum of squares of the Fourier
coefficients of $(\log r)m_r/M_1$ over all primes in a dyadic block
$[A_1,2A_1]$ is
\[
                \ll S^{o(1)}(1/A_1+1/M_1).
\]
The nonconstant frequencies $j/r$ are distinct at spacing at least
$1/(4A_1^2)$. Apply \eqref{eq:als} with $X=2Z$. Cauchy--Schwarz over
$P$ bounds the average absolute nonconstant contribution of this
block by
\[
           \ll S^{o(1)}\sqrt{(1+A_1^2/Z)(1/A_1+1/M_1)} .
\]
This is polynomially small uniformly over the blocks, since
$A_1\gg S^{\theta_0}$, $A_1\le S^{1+\eps}$ and $a\ge4/3+\eps$.
The sum of the constant terms is at most $(1+\eps+o(1))Y_0$.
For each $q$, $m_r(q)$ counts precisely the pairs with $r\mid B_q$.

The average contribution from primes $r>S^{1+\eps}$ of valuation
exactly one is consequently at least
\[
                    (2+a/2-40\theta_0-1-\eps-o(1))Y_0 .
\]
This is a positive fraction of the total, which is uniformly $O(Y_0)$.
Averaging again, a positive fraction of $q$ have $\gg S$ good pairs.

\axis{Independent classes}
Fix such a $q$. A prime $r$ as above differs from $q$ since $q>x$.
Above it a prime ideal of norm $r$ divides $x+v\gamma$ to exponent
one. It does not divide $x-v\gamma$, since $r\nmid 2xv$. For a
different selected pair $(x',v')$, divisibility of $x'\pm v'\gamma$
by the same ideal would give $r\mid xv'\pm x'v$ with a choice of
sign. Its absolute value is at most $8U_0 V_0<r$ for large $S$.
Positivity and coprimality therefore force identical pairs. Each
selected ratio has an odd valuation at which all other ratios have
valuation zero, proving independence modulo squares.

If $q$ is a square but not a fourth power modulo $p\equiv1\bmod4$,
both square roots in $\F_p$ are nonsquares. Lifting a root and
adjoining its square root yields an unramified quadratic completion
of $F=\Q(\gamma)$ with Frobenius induced by $\gamma\mapsto-\gamma$.
All ratios are local units since the absolute norms of the projective
coordinates are $O(S^{2+a/2})<p$. Applying \eqref{eq:quarticlocal}
proves \eqref{eq:betafour} in this case.

\subsection{Gaussian factors and reciprocity}

Choose for each $q\in P$ a primary Gaussian prime $\pi_q$ of norm $q$.
For all but $o(|P|)$ of them we construct $\gg S$ independent classes
in $\Q(i,\sqrt{\pi_q})$ of the form
\[
                  y=\frac{w+\sqrt{\pi_q}}{w-\sqrt{\pi_q}},
                  \qquad h(y)\le(1/2+\eps)Y_0+O(1).
\]
Put $R_0=10\max\{S\log S,\sqrt{2Z}\}$. For every rational prime
$r\equiv1\bmod4$ in $[R_0,2R_0]$, choose one Gaussian prime $\rho$
of norm $r$. Denote the set of choices by $\mathcal P$ and let
$J=|\mathcal P|\asymp R_0/\log R_0\gg S$. We have $r\ne q$ for
all large $S$.

\axis{Split primes}
Let $\chi_\rho$ be the quadratic character modulo $\rho$, extended
by zero. Then
\begin{equation}\label{eq:alsgauss}
 \sum_{\substack{z\in\Z[i]\\|\Re z|,|\Im z|\le\sqrt{2Z}}}
             \left|\sum_{\rho\in\mathcal P}\chi_\rho(z)\right|^2
                          \ll (Z+R_0^2)J .
\end{equation}
Indeed expand each $\chi_\rho$ in the additive characters
$\exp(2\pi i\Re(kz/\rho))$, $k\bmod\rho$. The zero-frequency
coefficient vanishes and the sum of squared coefficients is at most
one by Parseval. Frequencies correspond to the real and negative
imaginary parts of $k/\rho$. For nonzero frequencies from different
$\rho,\rho'$ their torus difference has length at least
$1/|\rho\rho'|\ge1/(2R_0)$ since the primes are nonassociate.
For frequencies with the same denominator the separation is larger.
Apply \eqref{eq:als} in dimension two.

If $\chi_\rho(\pi_q)=1$ for fewer than $J/4$ choices, the absolute
inner sum at $\pi_q$ is at least $J/2$. Thus \eqref{eq:alsgauss}
bounds the number of exceptions by
$O((Z+R_0^2)/J)=O(R_0\log R_0)=o(|P|)$. Intersect the qualifying
$q$ with the positive fraction in the preceding subsection to
obtain $\mathcal R_a$.

\axis{Independent classes}
For each successful $\rho$, choose a Gaussian integer $w$ representing
a root of $w^2\equiv\pi_q\bmod\rho$ with $|w|\le\sqrt{r/2}$, by taking
the nearest point of the lattice $\rho\Z[i]$. In $F=\Q(i,\sqrt{\pi_q})$
the nonzero norm
\[
          |\N_{F/\Q}(w+\sqrt{\pi_q})|=|w^2-\pi_q|^2
                    \le (r/2+\sqrt{2Z})^2<r^2
\]
is divisible by $r$. Thus one ideal above $r$ divides $w+\sqrt{\pi_q}$
with valuation one. It does not divide the conjugate over $\Q(i)$
since $r\nmid2q$. For a smaller selected $r'$, its norm divided by
$r'$ is less than $r'$, so $r$ divides neither coordinate of that
ratio. Taking the largest prime in a product proves independence
modulo squares. The coordinates give the stated height since
$|w|+|\sqrt{\pi_q}|\ll\sqrt{R_0}$. Again the norm bound gives units
at $p$.

Choose a primary Gaussian prime $\varpi$ over $p$. If
$(\pi_q/\varpi)_2=-1$, the completion of $F$ over $\varpi$ is
unramified quadratic with Frobenius induced by fixing $i$ and
negating $\sqrt{\pi_q}$. Estimate \eqref{eq:quarticlocal} with
$f=4$ and $L=1/2+\eps$ is stronger than \eqref{eq:betafour}.

\axis{Reversing the quartic symbol}
For the primes under consideration $(q/p)=(p/q)=1$. The Gaussian
quartic reciprocity law gives
\[
                      (q/p)_4(p/q)_4=(\pi_q/\varpi)_2 ,
\]
where the left side uses rational quartic symbols for quadratic
residues. To check the signs, let $A=(\pi_q/\varpi)_4$ and
$B=(\bar\pi_q/\varpi)_4$ with Gaussian symbols. The first rational
symbol is $AB$. The second is $A\bar B$ by quartic reciprocity
applied to $\varpi,\bar\varpi$ against $\pi_q$, since their reciprocity
signs multiply to one. The product is $A^2$, as in the proof of
Burde's law \cite[Theorem 6.9]{Mollin}. Thus failure of \eqref{eq:pass}
entails either the pure quartic case or the Gaussian case. This
proves Proposition~\ref{prop:fourth}.
\hfill$\square$

\section{Counting orders by their cofactors}\label{sec:many}

Write $\mathcal R_j^*=\mathcal R_{a_j}$ for $j=0,1$.
Given $1\le u\le2N$, call $h$ admissible if $p=uh-1$ is prime and
satisfies the bounds in \eqref{eq:admit1} and $p\equiv1\bmod4$.
This test on the integers $u,h$ is independent of $\alpha$. Say that
$h$ passes level $j$ if \eqref{eq:pass} holds on $\mathcal R_j^*$.

Our aim is to count $u$ admitting too many such cofactors. A longer
tuple imposes more congruences on $u$, while a shorter tuple is cheaper
to enumerate. We use three lengths,
\[
      t_*=4\ceil{\frac{(1+\eps)\Lambda}{4}},\qquad
      t=\tfrac34t_*,\qquad t_1=\tfrac12t_*,
      \qquad \gamma_0=\tfrac12-2\eps,\qquad
      \gamma_1=\tfrac13-2\eps .
\]
Tuples are ordered and have distinct coordinates in $[1,Q]$ unless
specified otherwise.

\subsection{Two counts using the larger primes}

For a fixed tuple of length $t_*$ the number of $u$ for which all
its cofactors are admissible is at most $S^{O(1)}$. The same holds
for a tuple of length $t_1$ if we require all cofactors to be admissible
and to pass level 1.

Indeed in the first case $u h_i-1$ is a nonzero square for every
$q\in\mathcal R_1^*$ by ordinary reciprocity. In the second case
it is a nonzero fourth power there. Omit primes dividing any $h_i$
or $h_i-h_j$ for $i\ne j$. The sum of their logarithms is at most
$O(t_*^2\log Q)=O(SY_0)=o(S^{a_1})$. For each remaining $q$ the
numbers of permitted residue classes in the two cases are bounded by
\[
            q/2^{t_*}+O(t_*\sqrt q),\qquad
            q/4^{t_1}+O(t_1\sqrt q),
\]
respectively. To see this, majorize the indicator of nonzero $k$th
powers, $k=2$ or 4, by
$k^{-1}\sum_{j=0}^{k-1}\chi(x)^j$
for a character of exact order $k$, with zeroth power identically one.
Expand the product. Every nonconstant term has at least one root
multiplicity strictly between zero and $k$, and at most $t_*$
distinct roots. The Weil bound \cite{Weil} gives the indicated
error after division by $k$ to the tuple length. Both class counts
are $O(q/S^{1+\eps/3})$ since $t_*=O(Y_0)=o(S^{\eps/6})$.

If a prime permits no classes, there is no compatible integer.
Otherwise, whenever a positive fraction of primes of size $S^a$ permit
$O(q/S^{1+\delta})$ classes with a fixed $\delta>0$, we have
$\sum_q(\log q)/\nu_q\gg S^{1+\delta}$, whereas $\log(2N)\sim S$.
Lemma~\ref{lem:Gallagher} therefore bounds the number of compatible $u$
by $S^{O(1)}$, as claimed.

Two exceptional sets follow immediately.
\begin{enumerate}
\item The number of $u$ with at least $t_1$ admissible cofactors passing
level 1 is at most $S^{O(1)}Q^{t_1}$.
\item There are at most
$S^{O(1)}Q^{t_*}/(Q^{\gamma_0}/2)^{t_*}$ integers $u$ with
at least $Q^{\gamma_0}$ admissible cofactors. Each such $u$
supplies at least $(Q^{\gamma_0}/2)^{t_*}$ admissible tuples
of length $t_*$.
\end{enumerate}
In each case the logarithm of the bound divided by $\Lambda\log Q$
is at most $1/2+O(\eps)+o(1)$. We prove the same estimate for $u$
supporting at least $Q^{\gamma_1}$ admissible cofactors passing
level 0. These smaller primes do not give a sufficiently strong
uniform Weil estimate for a fixed short tuple. We instead bound the
number of tuples for which the residue count is too large.

\subsection{Irregular tuples at the smaller primes}

For an ordered tuple $\mathbf h=(h_1,\ldots,h_t)$ and
$q\in\mathcal R_0^*$ put
\[
       \nu_q(\mathbf h)=\#\{x\in\F_q^\times:
                    h_i x-1\in(\F_q^\times)^4\text{ for all }i\}.
\]
Call the tuple regular if at least half the $q$ have
$\nu_q(\mathbf h)\le q/S^{1+\eps}$. For regular tuples the preceding
larger sieve argument gives $S^{O(1)}$ compatible $u$ for which the
whole tuple passes level 0. We can add one to the class count to allow
$u=0\bmod q$ since $q/S^{1+\eps}\to\infty$.

Let $I\subseteq\{1,\ldots,Q\}^t$ denote all irregular tuples,
repetitions allowed. We claim
\begin{equation}\label{eq:irregular}
     |I|\le Q^{t-(\omega_0+o(1))\Lambda},\qquad
     \omega_0=\frac{(1/2+\eps/2)(a_0/2-\eps)}{2a_0}
                    =\tfrac18+O(\eps).
\end{equation}

First sample the $h_i$ independently and uniformly modulo one $q$.
Take
\[
                  r=\floor{\frac{(a_0/2-\eps)Y_0}{\log4}}.
\]
For any $r$ distinct nonzero residues $x_1,\ldots,x_r$, the probability
that $h x_j-1$ is a nonzero fourth power for all of them is at most
\[
                4^{-r}+O(r/\sqrt q)
                     \le 4^{-r}(1+O(rS^{-\eps})).
\]
This is the same Weil calculation, now summing in $h$ with the
distinct $x_j$ fixed. Write $(z)_r=z(z-1)\cdots(z-r+1)$. Independence
over the tuple coordinates gives
\[
              \mathbb E\big[(\nu_q(\mathbf h))_r\big]
                      \le q^r4^{-rt}(1+o(1)).
\]
As $q/S^{1+\eps}\gg S^{1/3}$ and $r=O(Y_0)$, the falling factorial
above this threshold is at least $(1-o(1))(q/S^{1+\eps})^r$.
Markov's inequality yields
\begin{align}
 \Pr(\nu_q(\mathbf h)>q/S^{1+\eps})
     &\le(1+o(1))(S^{1+\eps}/4^t)^r \notag\\
     &\le\exp\big(-(1/2+\eps/2+o(1))rY_0\big).                 \label{eq:localir}
\end{align}

Set $Z_0=S^{a_0}$ and $k=\floor{\log Q/\log(2Z_0)}$.
Since $k=o(|\mathcal R_0^*|)$, every irregular tuple violates the
threshold for some $k$-subset of $\mathcal R_0^*$. We take a union over all such subsets,
so the choice may depend on the tuple. For a fixed subset,
the bound \eqref{eq:localir} multiplies over the primes by the Chinese
remainder theorem when the tuple is uniform modulo their product.
The product is at most $Q$, so lifting to $\{1,\ldots,Q\}^t$ costs a
factor at most $2^t$. There are at most $(2Z_0)^k\le Q$ subsets.
Consequently
\[
          |I|\le Q^t 2^t Q
              \exp\big(-(1/2+\eps/2+o(1))krY_0\big).
\]
Since $krY_0/(\Lambda\log Q)\to(a_0/2-\eps)/(2a_0)$, this proves
\eqref{eq:irregular}.

\subsection{Four projections}

Let $H_u$ be the set of admissible cofactors passing level 0.
Consider $u$ with $|H_u|\ge Q^{\gamma_1}$. Divide the coordinates
of a $t_*$-tuple into four consecutive blocks of equal length.
Omitting any block leaves a $t$-tuple.

If at least a fraction $1/8$ of the ordered distinct $t$-tuples
from $H_u$ are regular, the count for regular tuples bounds the
number of such $u$ by
\[
                  8 S^{O(1)} Q^t/(Q^{\gamma_1}/2)^t .
\]
Its logarithm divided by $\Lambda\log Q$ is at most
$(1-\gamma_1)\tfrac34(1+\eps)+o(1)=1/2+O(\eps)+o(1)$.

For every other such $u$ choose an ordered distinct $t_*$-tuple
uniformly from $H_u$. Each of its four projections is uniform on
the ordered distinct $t$-tuples. By a union bound, at least half
the full tuples have all four projections irregular. Among all
possible full tuples there are at most $|I|^{4/3}$ with this
property by the discrete Loomis--Whitney inequality on the four
blocks. Indeed, choose uniformly from this set if it is nonempty.
Expand the entropies of the four projections by the chain rule in
block order. Each block appears three times, conditioned each time
on a subset of its predecessors in full block order. Since conditioning
decreases entropy, the sum of the projected entropies is at least
three times the full entropy. Each projected entropy is at most
$\log|I|$, proving the bound.

Using the full-tuple quadratic estimate, the number of $u$ in this
second case is at most
\[
                  2 S^{O(1)} |I|^{4/3}/(Q^{\gamma_1}/2)^{t_*}.
\]
By \eqref{eq:irregular} its logarithm divided by $\Lambda\log Q$
is at most
\[
                 (1-\gamma_1)(1+\eps)-\tfrac43\omega_0+o(1)
                         =1/2+O(\eps)+o(1).
\]

\begin{proof}[Proof of Theorem~\ref{thm:thin}]
Outside the union of the three exceptional sets of $u$ just counted,
fewer than $t_1$ admissible cofactors pass level 1. Their normalized
contribution is $o(1)$ by the proof of Theorem~\ref{thm:individual}
at $\mathcal X_m^+(n)$, since
$t_1=O(Y_0)$, $n/\ph(n)\ll Y_0$ and $\log p\sim S$. Even a multiplicity bound $nH S^{-2+o(1)}$
would suffice.
Fewer than $Q^{\gamma_0}$ admissible cofactors fail level 0, and
fewer than $Q^{\gamma_1}$ pass level 0 but fail level 1. In both groups
\eqref{eq:betafour} gives $o(1)$ after normalization because
$\beta_{a_j}>\gamma_j+\eps$ and the remaining factors cost
$S^{O_D(1)}$ by \eqref{eq:localcount}. This covers all the primes
left at the beginning of Section~\ref{sec:quartic}.

Each exceptional $u$ accounts for at most $\tau_0(T)$ possible
orders $n$ in the dyadic interval. As $\Lambda\log Q\sim c_0 S/\log2$,
the exponent for fixed even $m$ is at most
$\lambda/(4m\log2)+O_D(\eps)+o(1)$. Take $\eps$ sufficiently small,
then take the finite union over even $m\le D$. The largest limiting
power is $\lambda/(8\log2)=1/(56e^2\log2)$. The sets being counted
were defined by integer congruences and bounds independent of the base.
\end{proof}

\axis{A limitation}
The larger sieve does not place a pointwise bound on the number of
qualifying cofactors at a single exceptional order. This is precisely
where Theorem~\ref{thm:thin} differs from the all-order implication in
Theorem~\ref{thm:conditional}. Neither proof asserts a matching example
for the numerical exponent of the exceptional set.

\section{Letting the least power degree grow}\label{sec:growing}

\begin{proof}[Proof of Theorem~\ref{thm:growing}]
The point is to use the scale $z=s/m$ for constructing auxiliaries,
but the full $s$ for counting orders. Choose
$\sigma<\sigma'<\sigma_*$ and $2<\nu'<\nu_*$ with
$(1-\sigma')\nu'>2$. In the conditional assertion make the last
quantity greater than $\nu$ as well. First work directly with a
base of degree $m\le s^{\sigma'}$ all of whose powers generate
the same field $M$, using $s=\log n$, $Y=\log s$ and $V=\log z$.
Here $V\asymp Y$. Put $X=\mathcal X_m^+(n)$ and $Q=X/n$.

\axis{Dependence on the degree}
Use Lemma~\ref{lem:actions}. The torsion factor in the surviving
relation $\beta=\zeta\alpha^{\pm1}$ lies in $M$, since
$\Q(\beta^t)=M$ and $[\Q(\beta):\Q]=m$. Thus we may take
$T=|\mu(M)|$ for both signs. In any field of degree $O(m)$
the number of roots of unity is $O(m\log(2m))$ by
$\ph(w)\ll m$, $w\ll m^2$ and the totient bound.
We may count all possible $T$ at polynomial cost in $s$.
In particular $p=uh\pm1$, $u=n/\gcd(n,T)$, with $h\le (T+1)Q$.
The positive sign gives normalized weight
$O(\exp(-c z/V^5))$ by Section~\ref{sec:positive}.
Indeed the expansion is uniform for $0<r_m\le\lambda/2$,
$k\log((\log p)/k)\ll (z/V)(\log m+\log V)=o(s)$,
and all polynomial costs are absorbed by the margin
in \eqref{eq:margin}. Odd $m$ has no negative sign.

We give the degree costs for the negative sign explicitly.
For every fixed $\kappa>1$, use $Z=Q^\kappa$ in
Lemma~\ref{lem:box} and take $k=\floor{2V/\kappa}$.
Here $\sqrt{sY}=o(\log Q)$, and the logarithm of the index of the
residue subgroup is at most $\log Q+O(Y)$.
This gives at least $Q^{\kappa-1-o(1)}$ classes, more than
enough after a loss of $1+\log_2 m$ dimensions.
Write $L_0=2\kappa\log Q/f$. In \eqref{eq:one} the degrees
of $J,J'$ are at most $8m$. The prefactor \eqref{eq:prefactor}
costs $m^2s^{o(1)}$ apart from $(\log B)/s+k+1$.
The torsion order in \eqref{eq:group} and the multiplier $T$
in \eqref{eq:extraction} each cost $ms^{o(1)}$.
The split at $j=3s$ in \eqref{eq:cancel} is unchanged.
Consequently
\[
 a_\fp\le nH\,m^4s^{o(1)} L_0^{-1}
          \left((1+o(1))\,7e\frac{m\kappa k\log Q}{s}\right)^k
       \le nH\,m^5s^{-1+o(1)} z^{-2/\kappa}.
\]
As $\kappa$ can be arbitrarily close to one, at each rational
prime $p\le X$ the normalized weight is at most
$m^7s^{-2+o(1)}$ by \eqref{eq:localcount}. This includes the
positive sign and the discarded ideals.

\axis{Small nonresidues}
The negative sign with $b(p)\le z^{\nu'}$ has normalized mass
$O(\exp(-c z/V))$ for some $c>0$.
Here are the changes to Sections~\ref{sec:small} and~\ref{sec:oneorder}.
In Lemma~\ref{lem:small} use $z,V$ for the scales $s,Y$ in
the radicands and split primes. The auxiliary height is at most
$L(a+\epsilon')V+O(1)$ for an arbitrarily small fixed $\epsilon'>0$,
and we take $k=\floor{\lambda z/(L(a+\epsilon')V)}$.
The local denominator is still $2\log p\sim2s$.
Thus the same saving holds with $\lambda z/V$ in place of
$\lambda s/(mY)$, as $Y=o(z/V)$ absorbs polynomial costs.
For the progression moment use just primes $q\equiv1\bmod4$
in $[z^a/2,z^a]$, so the reciprocity signs are all positive.
The prime number theorem in this fixed progression suffices.
For $a\ge3/2$ we have $z^a\gg s^{1+\xi}$ for a fixed $\xi>0$,
so excluding divisors of $u$ leaves $\gg z^a/V$ primes.
With $Q_0=\ceil{(T+1)Q}$ take
$l=\floor{\log Q_0/((2a-1)V)}$. The two bounds are now
$Q_0(O(lV/z^a))^l$ and $O(z^{al}lV)$, giving the same
$\beta(a)$. Since $\log Q_0\sim\lambda z/(2V)$,
the partition of Proposition~\ref{prop:pointwise} works unchanged.
Under the stated hypothesis on $b(p)$ this handles every prime,
since $\log p\sim s$ and $\nu<(1-\sigma')\nu'$.

\axis{Counting the remaining orders}
Use $S=\log N$ and choose $2<a<(1-\sigma')\nu'$.
For all remaining primes in the dyadic interval we have
$b(p)>2S^a$. Use just the primes $q\equiv1\bmod4$ in
$[S^a,2S^a]$, numbering $\gg S^a/\log S$. For these
$(p/q)=(q/p)=1$ by reciprocity, regardless of $p\bmod4$.
For fixed $m$ the cofactors are bounded by a common $Q_*$ with
\[
          \log Q_*=(1+o(1))\,\frac{\lambda S}{2m\log(S/m)}.
\]
Put $\epsilon'=(\log S)^{-1/2}$, so $2+2\epsilon'<a$
for large $S$.
An ordered tuple of $\ceil{(1+\epsilon')\log_2 S}$ distinct such
cofactors determines at most $S^{O(1)}$ possible $u$ by the
quadratic calculation of Section~\ref{sec:many}. Indeed the log cost
of collisions is $O(S\log S)$, and the number of allowed classes
at each remaining prime is $O(q/S^{1+\epsilon'})$ since
$S^{1+\epsilon'}\log S=o(S^{a/2})$. Hence the sum in the larger
sieve dominates $\log(2N)$ by a factor $\gg S^{\epsilon'}\to\infty$.
Each $u$ gives only $S^{O(1)}$ possible $n$.
Counting all tuples gives \eqref{eq:varcount}, since $\epsilon'$
tends to zero and $\log S=o(S/m)$. For every other $n$ the few
remaining primes have total normalized weight
$m^7s^{-2+o(1)}$ by the individual bound.
For any fixed even $m$, in particular $m=2$, one can instead
use the stronger count of Theorem~\ref{thm:thin}. Its proof gives
the same $s^{-2+o(1)}$ bound for the remaining normalized mass,
since the only term without exponential decay involves $O(Y)$ primes.
For $m\ge4$ the exponent in \eqref{eq:varcount} is largest at four
since $m\log(S/m)$ is increasing in this range. Its limiting value
there is $\lambda/(8\log2)$. Summing over $O(S^{\sigma'})$
possible degrees preserves the stated common exponent.

\axis{Descent and the count of preimages}
Return to $x=v$ and $s=\log v$, with $m\le s^\sigma$.
In \eqref{eq:tail} take $B=s/(mY^6)$. Its contribution is smaller
than any fixed inverse power of $s$. On $J\le e^B$ we have
$L\ge v e^{-2B}$, $m\le(\log L)^{\sigma'}$ and
$\mathcal X_m(v)\le \mathcal X_m^+(L)$, since
$B+\log w=o(z/V^5)$. For $L>2m^4(\mathcal X_m(v)+1)$
only the discarded and nonprimitive terms occur.
In \eqref{eq:transfer} the loss $mw\le m^2s^{o(1)}$ gives the
single-prime bound and still leaves $m^9s^{-2+o(1)}=o(1)$
for the whole small-prime weight outside the exceptional set.

For an intervening $L$ put $b=\gcd(a,L)$ as in the proof of
Theorem~\ref{thm:lift}, now with $a=v/\gcd(v,w)$. Then
\[
      v=\gcd(v,w)\,J\,\frac{L}{L/b},\qquad
      L/b\le wJ L/v\le\exp(O(s/(mY))).
\]
The three integer factors $\gcd(v,w),J,L/b$ therefore cost
only $\exp(o(s/m))$ possibilities at fixed $L,m$. This detail
keeps the error in \eqref{eq:varcount} uniform even when the
ordinary divisor bound is too expensive. Dyadic covering costs
$O(s)$ intervals with $\log L\sim s$. In
Corollary~\ref{cor:original} the additional number of possible
$g$ is also $\exp(o(s/m))$. The comparison in its proof applies
since $V_m\asymp Y$. For the direct assertion with
$d\le(\log n)^\sigma$ we can keep the full fourth coefficient
even at $n$. Indeed $\log g\le\log d=O(Y)$, so
$\log(n/L)\le\log g+B+\log w=o(z/V^5)$ whenever $L<n$.
Thus $\mathcal X_m(n)\le\mathcal X_m^+(L)$ as well. In the count
of preimages use $2m^4(\mathcal X_m(n)+1)$ as upper limit for $L$,
which leaves $L/v\le\exp(O(s/(mY)))$ unchanged. Use an intermediate
exponent between $\sigma$ and $\sigma'$ when passing from $n$ to $v$.
The complementary weight follows from \eqref{eq:Z} and
Lemma~\ref{lem:twistmass}.
\end{proof}

\subsection{Coincidences with prime divisors of the order}

\begin{proof}[Proof of Corollary~\ref{cor:common}]
Take $N\le n\le2N$, $v\ge T=T(N)\to\infty$ and $Y_N=\log\log N$.
It suffices to treat $1/(56e^2\log2)<\eta<1$. For $m\le D$ take $\sigma=\sigma_*/2$, as eventually
$D\le(\log T)^\sigma$. Apply Theorem~\ref{thm:growing} on fixed
dyadic blocks. The multiples of exceptional $v\ge T$ number
\[
       \ll N\sum_{2^j\ge T/2} (2^j)^{\eta-1}
                        \ll NT^{\eta-1}.
\]
Otherwise $Z_n(\alpha;p\le \mathcal X_m(v))=o(1)$ by that
proof. By Lemma~\ref{lem:twistmass} only the loss at $p\mid n$
above the cutoff remains.

For $B\ge3$ remove orders with $\gcd(n,p\pm1)\ge B$ for some
prime $p\mid n$ and either sign. This costs at most
\begin{equation}\label{eq:coincidences}
  2N\sum_{B\le r\le 2N}\frac1r
         \sum_{\substack{p\le2N\\p\equiv\pm1\bmod r}}\frac1p
           \ll N Y_N\sum_{r\ge B}\frac1{r\ph(r)}
           \ll N Y_N/B .
\end{equation}
Indeed $pr\mid n$. Primes up to $2r$ cost $O(1/r)$ in the inner
sum. On $(2^ir,2^{i+1}r]$, $i\ge1$, Brun--Titchmarsh
\cite[Theorem 2, p.~121]{MV} gives $O(1/(i\ph(r)))$.
Finally $\sum_{r\le t} r/\ph(r)\ll t$ by
$r/\ph(r)=\sum_{j\mid r}\mu(j)^2/\ph(j)$ and $\ph(j)\ge\sqrt{j/2}$.

In \eqref{eq:transfer} take $s=\log v$, $Y=\log s$. As before,
$\log J>s/(mY^6)$ contributes $o(1)$. Otherwise
$L\ge v^{1-o(1)}$ and $m\le\sqrt{\log L}$, so nonprimitive
terms and the discard in Lemma~\ref{lem:actions} cost $o(1)$
even with the factor $mw$. All powers of $\theta$ generate $M$,
so the multiplier $w=|\mu(M)|$ gives $L/\gcd(L,w)\mid p\pm1$
for each remaining prime. Since $a/J\mid L$ and $a\mid v$,
\[
              r=\frac{a/J}{\gcd(a/J,w)}\ge\frac{v}{w^2J}
\]
divides both $n$ and $p\pm1$. Thus $p\mid n$ forces $r<B$,
so $J>v/(w^2B)$.

For $v\ge n^\vartheta$, take $T=N^\vartheta$ and $B=T^{1-\eta/2}$.
Since $w^2J\le v^{o(1)}$, we have $r\ge B$ for all retained $J$.
The two counts suffice as $NY_N/B=o(NT^{\eta-1})$.

Take $c=2/5$ in the growing range and $c=0$ for $m\le D$.
Then $w^2,mw\ll(\log v)^c$ by $2\sigma_*<2/5$ and
$w\ll m\log(2m)$. For all $v\mid n$ in $[U,2U)$ the remaining
normalized loss at $p\mid n$ is bounded by
\[
       C(\log U)^c\sum_{\substack{j\mid n\\
                              j>U/(CB(\log U)^c)}}\frac1{\ph(j)} .
\]
Here $C$ may depend on $D$ when $c=0$. We have $Z_L(\theta)\ll1$ by
Lemma~\ref{lem:mass} including its nonprimitive estimate,
$J\mid n$ and $\Pr(J=j)\le1/\ph(j)$ by Lemma~\ref{lem:loss}.
Each $j$ divides at most $2N/j$ orders, so the mean is
$\ll B(\log U)^{2c}/U$ by \eqref{eq:coincidences}.
The sum over dyadic $U\ge T/2$ bounds the maximum over admissible
$v\mid n$ and has mean $\ll B(\log T)^{2c}/T$.

Choose $T=Y_N\log Y_N$ in the growing range and
$T=Y_N\inf_{n\ge N}G(n)$ in bounded degree. Then
$Y_N(\log T)^{2c}=o(T)$, so we can take $Y_N=o(B)$ with
$B(\log T)^{2c}=o(T)$. The average of the majorant tends to zero
and \eqref{eq:coincidences} removes $o(N)$ integers.
Discarding a further $o(N)$ integers at the square root of the
average makes the estimate uniform. Taking dyadic $N$ proves
the density-one assertion.
\end{proof}

\section{A maximal estimate over multiples}\label{sec:maximal}

We deduce Theorem~\ref{thm:mean} from Sections~\ref{sec:descent}--\ref{sec:reduction}
and the single-base mean bound of Pineda Montoya.

\subsection{A single generator}\label{sec:generator}

On $(M^\times\cap\mathcal D_\beta)\cup\mu(M)$ the relation
$\alpha^i=\beta^j$ defines a homomorphism $\alpha\mapsto j/i$
into $\Q$, allowing $j=0$. It is well defined since $\beta$ is
nontorsion, with kernel $\mu(M)$. Some power of $\beta$ lies in $M$,
so the image is nonzero. It is discrete since
$h(\alpha)=|j/i|h(\beta)\ge1/(4m^4)$ off the kernel. Take $b$ mapping
to its least positive element. The group is generated by $b$ and $\mu(M)$.

For each $\alpha$ counted in the theorem the element $\theta$
of Lemma~\ref{lem:radical} belongs to this group.
Absorb its torsion factor into $\xi$ there, so $\theta=b^r$
for some $r\in\Z\setminus\{0\}$. Until the end of the proof of Theorem~\ref{thm:mean},
suppress $\mathcal S=\{p:p\le X\}$ in $Z_l$. Let $A_v^+(X)$
be the supremum defining $A_v(X)$ with the normalized weight
replaced by $Z_n(\alpha;\mathcal S)$. Then
$A_v(X)\le A_v^+(X)$. Crucially, $b$ is fixed before taking
this supremum. Put
\[
                         F(u)=\sup_{c\ge1} Z_{cu}(b),
\]
where $c$ is integral. We have $F(u)\ll_m1$ by the elementary
bound following \eqref{eq:tail}. For $r>0$,
\[
           \Phi_l(x^r)=
              \prod_{\substack{c\mid r\\lc/\gcd(lc,r)=l}}\Phi_{lc}(x).
\]
Indeed the orders of the roots are exactly those on the right
and all roots are simple. Comparing degrees and taking positive
valuations at units, $Z_l(b^r)$ is a convex combination of the
$Z_{lc}(b)$ with weights $\ph(lc)/(r\ph(l))$. For $r<0$ use
$|r|$ by inversion, since $x^{\ph(l)}\Phi_l(1/x)=\pm\Phi_l(x)$.
If $a=v/\gcd(v,w)$ with $w=|\mu(M)|$, a loss $J=j$ in
\eqref{eq:transfer} forces $a/j\mid L$. Thus
Lemma~\ref{lem:loss} gives the uniform majorant
\begin{equation}\label{eq:convolution}
                   A_v^+(X)\le mw\sum_{j\mid a}\frac{F(a/j)}{\ph(j)}.
\end{equation}

\subsection{Counting overlapping multiples}

Put $D(u)=\sum_{d\mid u}d^{-1/8}$. We use
\[
  u/\ph(u)\ll D(u),\qquad
  \sum_{u\le 2U}D(u)^r\ll_r U\qquad (r>0) .
\]
The first bound follows on expanding
$u/\ph(u)=\sum_{d\mid u}\mu(d)^2/\ph(d)$ and using
$\ph(d)\ge\sqrt{d/2}$. For the second, round $r$ up to an
integer, expand the power and group the divisors by their least
common multiple $l$. Their product is at least $l$, giving the
convergent majorant $2U\sum_{l\ge1}\tau_0(l)^{\ceil{r}}/l^{1+1/8}$.

We claim, for $X^{2/3}\le U\le X$, that
\begin{equation}\label{eq:maxweight}
        \sum_{U\le u\le2U}\frac{F(u)}{D(u)^2}
                                  \ll_m X/\sqrt U .
\end{equation}
Bounded $U$ are trivial. At $l\ge U$ the nonprimitive part of
$Z_l(b)$ is $O_m(\log(2l)/\ph(l))=O_m(U^{-3/4})$
by the proof of Lemma~\ref{lem:mass}. This costs $O_m(U^{1/4})$
in total, acceptable since $U\le X$.

For the primitive part use dyadic ranges $C\le c<2C$, $C=2^i$,
$i\ge0$. Within one range fix $l=cu$ and sum over the representations
with $U\le u\le2U$. Write $B_H(u)=\#\{d\mid u:d\le H\}$.
For the representations in this block we have
\begin{equation}\label{eq:overlap}
 \sum_{cu=l}\frac{\ph(c)\ph(u)}
          {\ph(l)\tau_0(c)B_{2C}(u)}\le1 .
\end{equation}
Indeed, for \emph{each} representation the number $R_l$ of
representations is at most $\tau_0(c)B_{2C}(u)$. Every alternative
$c'\mid cu$ is a product of a divisor of $c$ and a divisor $d$ of
$u$ with $d\le2C$. Also $\ph(c)\ph(u)\le\ph(l)$ by the prime-power
formula. Thus each summand is at most $1/R_l$ when $R_l>0$.

Now $\tau_0(c),c/\ph(c)\ll C^{1/8}$ and
$B_{2C}(u)\le(2C)^{1/8}D(u)$. Consequently
\[
 \frac{\tau_0(c)B_{2C}(u)}{\ph(c)\ph(u)}
    \ll \frac{C^{3/8}D(u)^2}{l},
 \qquad
 \sum_{cu=l}\frac{1}{D(u)^2\ph(l)}
    \ll\frac{C^{3/8}}{CU},
\]
the latter by \eqref{eq:overlap} and $l\ge CU$.
For the fixed base $b$ write $W_l^b$ for its primitive weight.
Majorize the supremum over all $c$ by the sum over blocks
of the supremum in each block, then by the sum over $c$ within
that block. The contribution of one block to \eqref{eq:maxweight} is at most
\[
 \ll \frac{C^{3/8}}{CU}
           \sum_{2\le l\le 4CU}\frac{W_l^b(p\le X)}{h(b)}
 \ll_m \frac{C^{3/8}X\sqrt{CU}}{CU}
       = C^{-1/8}X/\sqrt U .
\]
The second bound is \eqref{eq:singlemean}, applicable since
$X\le U^{3/2}\le(4CU)^2$. Summation over $C$ proves
\eqref{eq:maxweight}.

Since $F\ll_m1$, H\"older's inequality gives
\[
 \sum_{U\le u\le2U} F(u)
 \ll_m \left(\sum_{U\le u\le2U}F(u)/D(u)^2\right)^{3/4}
            \left(\sum_{U\le u\le2U}D(u)^6\right)^{1/4}.
\]
Using the trivial bound below $X^{2/3}$, we therefore have for
$1/2\le U\le X$
\begin{equation}\label{eq:maxmean}
 \sum_{U\le u\le2U}F(u)
       \ll_m U\min\{1,(X/U^{3/2})^{3/4}\}.
\end{equation}
For $0<\rho<1$ and the same $U$ we also have
\begin{equation}\label{eq:Fweighted}
 \sum_{U\le u\le2U} D(u) F(u)^2
           \ll_{m,\rho} U(X/U^{3/2})^\rho .
\end{equation}
Indeed $D F^2\ll_m (F/D^2)^\rho D^{1+2\rho}$, so use
H\"older with the moment of order $(1+2\rho)/(1-\rho)$ and
\eqref{eq:maxweight}, or the trivial estimate when $U<X^{2/3}$.

\subsection{Summing over losses}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:mean}]
Fix $h=\gcd(v,w)\mid w$, put $P=N/h$ and sum
\eqref{eq:convolution}. For $j\le2P$ take $U=P/j$ in
\eqref{eq:maxmean}. The contribution for this $h$ is at most
\[
    \ll_m P\sum_{j\le2P}\frac{1}{j\ph(j)}
                  \min\{1,(j/J_0)^{9/8}\},
              \qquad J_0=P/X^{2/3}.
\]
This is $O_m(X^{2/3})$ by dyadic summation on both sides of
$J_0$, since $\sum_{j\le t}j/\ph(j)\ll t$ by the divisor expansion
above. In detail, a block $B\le j<2B$ costs
$O_m((P/B)\min\{1,(B/J_0)^{9/8}\})$. The strict inequality
$9/8>1$ avoids a logarithmic loss.

For the second bound, Cauchy--Schwarz in \eqref{eq:convolution}
gives
\[
  A_v^+(X)^2\ll_m D(a)\sum_{j\mid a}
                       \frac{j^{1/8}F(a/j)^2}{\ph(j)^2}.
\]
Writing $a=ju$, we have $D(a)\le D(j)D(u)$ since each divisor
of $ju$ is a product of divisors of the two factors. Apply
\eqref{eq:Fweighted} with $U=P/j$. The sum at fixed $h$ is
\[
       \ll_{m,\rho} P(X/P^{3/2})^\rho
                    \sum_{j\ge1}\frac{D(j)j^{1/8-1+3\rho/2}}{\ph(j)^2}
       \ll_{m,\rho} N(X/N^{3/2})^\rho .
\]
The summands are $O(j^{-11/8+o(1)})$ since $\rho<1$.
There are only $O_m(1)$ choices of $h$.

Now use dyadic $N$ and
$X=\max\{2N,(2N)^{3/2}/\inf_{v\ge N}G(v)\}$.
We have proved both bounds in \eqref{eq:meanfamily} even for
$A_v^+(X)$. Its average is $o(1)$. In each dyadic block discard
the orders with $A_v^+(X)$ exceeding the square root of that average,
or none if it vanishes. This discards $o(N)$ orders in the block,
hence a set of natural density zero. For $n/v\le v$, every prime
divisor of $n$ is at most $2N$. Thus \eqref{eq:Z} and
Lemma~\ref{lem:twistmass} give the claimed asymptotic above $X$.
The desired lower cutoff follows by monotonicity and the total
cyclotomic upper bound.

For $\alpha=\xi\beta^j$ one has $k_\alpha\mid k_\beta$ by
Lemma~\ref{lem:radical}. Thus $g=n/v$ ranges over divisors of
the fixed integer $k_\beta$. Apply the reduced-order conclusion
with $G(gv)/g^{3/2}$ for each such $g$, omitting the multiples
by $g$ of the corresponding density-zero exceptional set.
Their finite union has density zero, proving the final assertion.
\end{proof}

\subsection{Large prime divisors of the original order}

For Corollary~\ref{cor:allroots} we must handle all $g$ at each $n$
and the weight lost at large primes dividing $g$. Here $Z_l(b)$
again counts all primes.

\begin{lemma}\label{lem:largep}
For the generator $b$ above put $B(p)=\sup_{l\ge1}Z_l(b;\{p\})$.
For $T\ge2$ one has
\[
                       \sum_{p>T}\frac{B(p)}p\ll_m T^{-1/4}.
\]
\end{lemma}
\begin{proof}
Work on $Y<p\le2Y$ with $Y$ large. The sum of the contributions
from $l\le Y^{2/3}$, without $1/p$, is $O_m(Y^{2/3})$
since $Z_l(b)\ll_m1$ for each $l$. For larger $l$ the
nonprimitive contribution is at most $O_m(l^{-3/4})$ at each
prime by Lemma~\ref{lem:mass}, hence $O_m(Y^{1/2})$ on summing
the supremum over the primes. For the primitive terms in a block
$L<l\le2L$ with $L\ge Y^{2/3}$, majorize the supremum by the
sum. By \eqref{eq:singlemean} and $\ph(l)\gg l^{7/8}$, the cost
is at most
\[
   \frac{1}{L^{7/8}}\sum_{2\le l\le2L}
                 \frac{W_l^b(p\le 2Y)}{h(b)}
              \ll_m Y L^{-3/8}
\]
up to an absolute factor. The dyadic sum is $O_m(Y^{3/4})$.
Divide by $Y$ and sum over dyadic $Y\ge T$. Bounded $Y$ cost
$O_m(1)$ by $Z_l(b)\ll_m1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:allroots}]
By \eqref{eq:transfer} and the convex combination for powers,
\[
            Z_n(\alpha;\{p\})\le mw B(p)
        \quad(\alpha\in\mathcal D_\beta,\ n\ge2).
\]
In a block $N\le n\le2N$ put
$T=\inf_{n\ge N}H_0(n)$ and $G_*=\inf_{n\ge N}G(n)$.
Both tend to infinity. By Lemma~\ref{lem:largep},
\begin{equation}\label{eq:primesremoved}
    \sum_{N\le n\le2N}\ \sum_{\substack{p\mid n\\p>T}} B(p)
                    \ll_m N T^{-1/4}=o(N).
\end{equation}
For each $g\le2N/T$ put $U=N/g$ and
\[
                 X_g=\max\left\{2U,\,
           \frac{(2U)^{3/2}}{G_*(1+\log g)^{1+\epsilon}}\right\}.
\]
Since $2U\ge T$, this covers the desired cutoff and all primes
up to $T$. Choose $1/(1+\epsilon)<\rho<1$. The second moment
for the full positive valuations gives
\begin{align*}
 \sum_{g\le2N/T}\ \sum_{U\le v\le2U} A_v^+(X_g)^2
 &\ll_{m,\rho}
    \sum_{g\le2N/T} \frac{N}{g}
       \left((g/N)^{\rho/2}
        +G_*^{-\rho}(1+\log g)^{-(1+\epsilon)\rho}\right)\\
 &\ll_{m,\rho,\epsilon}N(T^{-\rho/2}+G_*^{-\rho})=o(N).
\end{align*}
This counts every admissible $n=gv$, hence bounds the sum over $n$
of the squared maxima over $g$, taking empty maxima as zero.
Let $\epsilon_N$ be this double sum
plus the left side of \eqref{eq:primesremoved}, all divided by $N$.
Discard orders where the maximum exceeds
$\epsilon_N^{1/4}$ or the inner sum in \eqref{eq:primesremoved}
exceeds $\epsilon_N^{1/2}$, at most $2N\epsilon_N^{1/2}=o(N)$
orders. Since $v\ge T$, the total is $1+o(1)$ by
Lemma~\ref{lem:twistmass}. The $o(1)$ loss covers the requested
cutoff and all primes dividing $n$. All remaining positive
valuations are primitive, which proves the assertion.
\end{proof}

\section{Simple ideals under a number-field radical bound}\label{sec:abc}

Only the two results in this section require the following
number-field $abc$ inequality. They do not use \eqref{eq:nr}.
We assume the third conjunct of the project 13 statement
\cite{Fields}, also given as \cite[Hypothesis 10.2]{PMsimple}.
It quantifies over \emph{all} number fields. Even for a rational
base the auxiliary roots of unity can have unbounded degree,
so a rational $abc$ inequality alone does not supply this input.

For a number field $F$ of degree $f$ and $x\in F\setminus\{0,1\}$ put
\[
 R_F(x)=\frac1f\sum_{\substack{\fq\ {\rm finite}\\
          v_\fq(x)\ne0\ {\rm or}\ v_\fq(1-x)\ne0}}\log\N\fq,
 \qquad T_2(y)=2^{2^y}.
\]
Assume, for every such $F,x$ and every integer $t\ge0$, that
\begin{equation}\label{eq:abc}
 h(x)\le\left(1+\frac1{t+1}\right)R_F(x)
 +T_2(2^{16}(t+2))\left(
 \frac{\log|\Delta_F|}{f}+(1+\log f)^{2^{2^{13}(t+2)}}\right).
\end{equation}
In \cite{Fields} the logarithmic height counts complex places twice
before division by $f$, and the multiplicative valuation of a unit
is one. Replacing $x-1$ by $1-x$ leaves the support unchanged.
The published statement file specifies the target. The separate
verification record concerns its proof, which we have not replayed.
We keep \eqref{eq:abc} as an explicit hypothesis.

Let $\mathcal T_\alpha$ consist of the pairs $(\epsilon,t)$ for which
some conjugate of $\alpha$ equals $\zeta\alpha^\epsilon$ with
$\epsilon=\pm1$ and $\zeta$ of order $t$. Define
\begin{align*}
 \mathcal A_n&=\left\{a\in(\Z/n\Z)^\times:
  \left(\epsilon,\frac{n}{\gcd(n,a-\epsilon)}\right)\in\mathcal T_\alpha
                 \text{ for some }\epsilon=\pm1\right\},\\
 R_n^*&=\#\mathcal A_n,\qquad P_n^*=\frac{\ph(n)^2 H}{R_n^*}.
\end{align*}
For each pair there are at most $\ph(t)$ classes, and none unless
$t\mid n$. Indeed $a-\epsilon$ must have additive order $t$ modulo $n$.
Moreover
\[
  1\le R_n^*\le\sum_{(\epsilon,t)\in\mathcal T_\alpha}\ph(t)\le d^2 .
\]
The class $1$ always occurs. For the last bound, Galois conjugation
realizes every primitive $t$th root as $\beta'/(\alpha')^\epsilon$
for an ordered pair of conjugates. Each ordered pair admits at most
one sign, as $\alpha$ is nontorsion.

\begin{proposition}[Conditional simple-ideal estimate]\label{prop:abc}
Assume \eqref{eq:abc}. For each fixed $B>0$, uniformly for
$d\le(\log n)^B$ and $0\le c\le1/4$, we have
\[
 W_n(p>cP_n^*,\ a_\fp=1)
       \ge \big(1-4c-O_B(1/\log\log n)\big)\ph(n)H .
\]
In particular, for every positive $G(n)\to\infty$ the mass from simple
ideals over $p>P_n^*/G(n)$ is $(1+o(1))\ph(n)H$.
\end{proposition}

For a rational base $R_n^*=1$, recovering the constant in
\cite[Corollary 10.4]{PMsimple}, which bounds the ideal norm in general
fields. For $\alpha=\sqrt2$ and odd $n$ the pair $(1,2)$ contributes
no class, so again $R_n^*=1$.

\begin{proof}
We use the case of \cite[Theorem 10.3]{PMsimple} in which the
prescribed root has order one. Its degree condition $d\le n\exp(-\sqrt{\log n})$
holds here. We include the argument in this range, where complete
inclusion--exclusion suffices. Put $s=\log n$, $Y=\log s$,
\[
 r=\prod_{\substack{q\mid n\\q\le\sqrt s\\q\ \mathrm{prime}}}q,
 \qquad k=n/r,\qquad F=K(\zeta_r),\qquad
 P=\prod_{\substack{q\mid k\\q\nmid r\\q\ \mathrm{prime}}}q.
\]
Then $\log r=O(\sqrt s)$ and $\sum_{\ell\mid P}1/\ell=\prod_{q\mid P,\ q\ {\rm prime}}(1+1/q)=O(1)$.
For the latter use Mertens' theorem between $\sqrt s$ and $s$,
then $\omega(n)/s=O(1)$ above $s$.

Fix a primitive $r$th root $\zeta$. For $\ell\mid P$ there is a
unique $\zeta_\ell'\in\mu_r$ with $(\zeta_\ell')^\ell=\zeta$.
Set $x_\ell=\alpha^{k/\ell}/\zeta_\ell'$ and $H_\ell=kh(\alpha)/\ell$.
Let $C_\ell$ be the sum of $(\log\N\fq)/f$ over $\fq\nmid n$
in $F$ with $v_\fq(1-x_\ell)=1$. The total positive finite weight
with multiplicity is at most $H_\ell+\log 2$, while its distinct
support has weight at least $R_F(x_\ell)-2H$ since the nonunit
places of $\alpha$ cost at most $2H$. Subtracting the total from
twice the distinct weight and removing primes over $n$ gives
\[
 2R_F(x_\ell)-4H-H_\ell-\log 2-\log n\le C_\ell\le H_\ell+\log 2 .
\]

Take $t=\floor{Y/(2^{18}\log2)}$ in \eqref{eq:abc}. The additive
term is $n^{o(1)}H$ uniformly. Indeed $f\le dr=\exp(O(\sqrt s))$,
$\log T_2(2^{16}(t+2))=O(s^{1/4})$ and
$2^{2^{13}(t+2)}\log(1+\log f)=O(s^{1/32}Y)$.
For the discriminant, if $A$ is the positive leading coefficient
of the primitive minimal polynomial of $\alpha$, then $A\alpha$
is integral and $\log A\le dH$. Some integer $1\le j\le f^2+1$
makes $A\alpha+j\zeta_r$ a generator of $F$, since each pair of
embeddings rules out at most one $j$. Its conjugates have modulus
at most $\exp(2dH)+f^2+1$. The discriminant of its power basis
therefore gives $\log|\Delta_F|\ll f^2(dH+\log(2f))$.
Use $H^{-1}\le4d^4$ from \cite[Lemma 4.2]{BGH} to absorb the height-independent terms.
Consequently
\[
                C_\ell=H_\ell+O(H_\ell/Y)+O(n^{o(1)}H).
\]

Inside the contacts counted by $C_1$, imposing
$\alpha^{n/q}\equiv1\bmod\fq$ for every prime $q\mid\ell$ is
equivalent to the contact counted by $C_\ell$. Indeed these
congruences give $\alpha^{n/\ell}\equiv1$ and the unique root
above $\zeta$ then identifies $\alpha^{k/\ell}$ modulo $\fq$.
Raising to $\ell$ preserves valuation at a contact since $\fq\nmid n$.
The order of $\alpha^k$ already forces the full prime powers of $n$
at primes dividing $r$. Inclusion--exclusion therefore gives the
simple weight of exact order $n$ on this branch as
\[
 \sum_{\ell\mid P}\mu(\ell)C_\ell
  = kH\prod_{q\mid P,\ q\ {\rm prime}}(1-1/q)
     +O(kH/Y)+O(n^{o(1)}H)
  =\frac{\ph(n)}{\ph(r)}H(1+O(1/Y)).
\]
Here $\tau_0(P)=n^{o(1)}$ and the product is bounded away from
zero. The extension $F/K$ is unramified outside $r$ by the
discriminant of $X^r-1$. Each prime of order $n$ in $F$ selects
exactly one branch, and $v_\fq(\alpha^n-1)$ equals the contact
valuation there. Summing over $\zeta$ and using local degrees
gives $W_n(a_\fp=1)=(1+O(1/Y))\ph(n)H$.

\axis{Frobenius in growing degree}
We need the two actions of Lemma~\ref{lem:actions} up to a discard
of weight $o(\ph(n)H/Y)$. For $d\le s^B$ we adapt
\cite[Lemmas A.3--A.8]{PM}. Keep the notation $\fw,\sigma$ from
Lemma~\ref{lem:actions}. For a fixed nonzero relation value $x$ in
a subfield $F'$ of the normal closure containing $K$, contract $\fw$
to $F'$. The ramification factor cancels in
$v_\fw(x)\ge v_\fw(\alpha^n-1)$. Distinct $\fp$ give distinct
contractions, so their total weight is at most $[F':\Q]h(x)/d$.
Taking $F'=\Q(\alpha,\beta)$ for each moving inertia conjugate
$\beta$ bounds the ramified discard by $d^{O(1)}H$.

The residue count of Lemma~\ref{lem:actions} now gives at most
$n^{\beta_0+o(1)}$ possibilities for $r_0=p\bmod n$, where
$\beta_0=B/(B+3/4)$. Indeed $g_q\le s^B$. For $q^a/g_q\le s^{3/4}$
the same triple count gives $s^{3/4+o(1)}$ prime powers, each
$\le s^{B+3/4}$, contributing $o(s)$ to the logarithm.
Otherwise $\log g_q\le\beta_0\log(q^a)$.

Fix an integer $h>1+4B/3$. For each $r_0$ choose a nonzero
integer vector $(c_i)_{0\le i<h}$ with $|c_i|\le\ceil{n^{1/h}}$
and $\sum c_i r_0^i\equiv0\bmod n$ by pigeonholing.
If the first $h$ iterates $\sigma^i\alpha$ are independent modulo
torsion, $x=\prod_i(\sigma^i\alpha)^{c_i}-1$ is nonzero.
It vanishes to at least the required order by lifting as in
Lemma~\ref{lem:actions} and has height $O_h(n^{1/h}H+\log2)$.
There are at most $d^h$ tuples per residue, each generating a field
of degree at most $d^h$. Contraction bounds this discard by
$n^{\beta_0+1/h+o(1)}H=o(\ph(n)H/Y)$.

Otherwise the first dependence shows that the rational span of
the orbit modulo torsion has dimension less than $h$. The finite-order
action on this span is killed by $C=\lcm\{j:\ph(j)<h\}$, by factoring
its characteristic polynomial into cyclotomic factors. Hence
$\sigma^C\alpha/\alpha$ has torsion order $t\le2d^4$. The congruence
$n\mid t(r_0^C-1)$ permits at most
$\sum_{t\le2d^4}2t C^{\omega(n)}=n^{o(1)}$ residues, by first reducing
modulo $n/\gcd(n,t)$. The two-variable argument of
Lemma~\ref{lem:actions}, with contraction to $\Q(\alpha,\sigma\alpha)$,
now gives $\sigma\alpha=\zeta\alpha^\epsilon$ outside a further
discard of weight $n^{1/2+o(1)}H$.

\axis{Counting rational primes}
For each retained ideal let $t=\ord(\zeta)$. Then
$n\mid t(p-\epsilon)$, so $p\ge n/(2d^4)-1>t$ for large $n$.
Reduction therefore preserves the order of $\zeta$. Since
$\bar\zeta=\bar\alpha^{p-\epsilon}$, we get
$t=n/\gcd(n,p-\epsilon)$ and $p\bmod n\in\mathcal A_n$.

Put $X=\max(c,1/Y)P_n^*$. We have $\log X\ge2s-O_B(Y)$ by
$R_n^*\le d^2$, $H^{-1}\le4d^4$ and $n/\ph(n)\ll Y$.
By \eqref{eq:localcount} simple ideals over $p$ cost at most $\log p$.
For each $a\in\mathcal A_n$, Brun--Titchmarsh \cite[Theorem 2]{MV}
gives
\[
 \sum_{\substack{p\le X\\p\equiv a\bmod n}}\log p
 \le \frac{2X\log X}{\ph(n)\log(X/n)}
 \le (4+O_B(Y/s))\,X/\ph(n).
\]
The ratio $\log X/\log(X/n)$ decreases with $X$, so the estimate
is uniform even for unbounded $H$. Summing over the classes costs at most
$(4c+O_B(1/Y))\ph(n)H$. Subtract this and the discard from the
simple weight. For the matching upper bound use
\[
 W_n(\PP_n)\le h(\Phi_n(\alpha))
 \le \ph(n)H+2^{\omega(n)}\log(\pi n)
\]
by \cite[Proposition 8.1(1)]{BGH}. This avoids any requirement
$n\ge2^{d+1}$. Taking $c=1/G(n)$ completes the proof.
\end{proof}

\begin{corollary}[Conditional descent of simple ideals]\label{cor:abcunbounded}
Assume \eqref{eq:abc}. Fix $D$ and $G(v)\to\infty$.
For $m\le D$ and arbitrary $d$, put
\[
            X=\frac{\ph(v)^2 k_\alpha H}{(\log v)^{G(v)}} .
\]
Then $W_n(p\le X)=o(\ph(n)H)$ uniformly as $v\to\infty$.
Without any restriction on the prime divisors of $n$ we also have
\[
                W_n(a_\fp>1)\ll_D \frac{\ph(n)H}{\log\log v}.
\]
If all prime divisors of $n$ are at most $X$, then
$W_n(p>X,\ a_\fp=1)=(1+o(1))\ph(n)H$.
\end{corollary}
\begin{proof}
Write $s=\log v$ and $g_0=\min(G(v),\sqrt{s})$. In
\eqref{eq:transfer} discard $J>s^{g_0/4}$ at cost
$O_D(e^{-g_0/4})$ by \eqref{eq:tail}. Otherwise $L\ge v^{1-o(1)}$.
Since $a/J\mid L$, we have $\ph(L)\ge\ph(v)/(wJ)$.
Also $h(\theta)=wk_\alpha H$. Thus $X/(\ph(L)^2 h(\theta))
\le wJ^2s^{-G(v)}\le ws^{-G(v)/2}$. In Proposition~\ref{prop:abc}
at order $L$ take $c=X R_L^*/(\ph(L)^2h(\theta))=o(1)$, since
$R_L^*\le D^2$. By Lemma~\ref{lem:mass} the total normalized
weight, including nonprimitive terms, is $1+o(1)$. Thus the weight
below $X$ is $o(1)$ uniformly, and \eqref{eq:transfer} gives the
first assertion.

For the second assertion we restrict all sums in \eqref{eq:transfer}
to places over a specified set of prime ideals of $M$. This is valid
prime by prime in $M$, since all the fields in the norm comparisons
contain $M$. Write $t=\ord(\xi)$ and $k=k_\alpha$. Mark each prime
$\fq$ of $M$ above $p\nmid n$ where $\theta$ is a unit and either
$p\mid wt$ or $v_\fq(\theta^l-1)>1$ for $l=\ord_\fq(\theta)$.

Every nonsimple primitive $\fp$ lies above a marked prime. To see
this, suppose $\fq$ below $\fp$ is unmarked. Here $\theta$ is a
unit since $\alpha^{kw}=\xi\theta$. Write $k=p^j e$ with $p\nmid e$
and put $b=\alpha^{p^j}$. Its residue order is $n$ since $p\nmid n$. The field
$\Q(b)=M(\xi,b)$ is unramified here over $M$. Indeed $M\subseteq\Q(b)$
and $\xi=b^{ew}/\theta$. The polynomials $X^t-1$ and
$X^{ew}-\xi\theta$ have unit discriminants since $p\nmid ewt$.
In $\Q(b)$ we have
\[
                    (b^n)^{ewtl}=(\theta^l)^{nt}.
\]
Both outer exponents are prime to $p$. Factoring the differences
from one shows that $b^n-1$ has valuation one. If $j=0$ we are done.
Otherwise $(1+U)^{p^j}-b^n$ is Eisenstein at this prime. Its root
$\alpha^n-1$ generates a totally ramified local extension of degree
$p^j$ and is a uniformizer there. Since $[K:\Q(b)]\le p^j$, it
remains a uniformizer at $\fp$.

Apply the restricted comparison with $B=(\log v)/2$ in \eqref{eq:tail}.
Outside the tail $L\ge\sqrt v/w$. A marked prime with $p\mid w$
cannot have order $L$ for large $v$, since then $L\le p^m-1$ would
be bounded. If $p\mid t$, then $p\nmid a$ as $a\mid n$, so every
possible $L$ is divisible by $p$, also impossible for a residue order
at $p$. Thus the marked part of $Z_L(\theta)$ contains no simple
primitive term. By Proposition~\ref{prop:abc} at $c=0$ and
Lemma~\ref{lem:mass}, including its nonprimitive estimate, this part
is $O_D(1/\log\log L)$. The tail costs $O_D(e^{-s/(2Y)})$ with $Y=\log s$,
proving the second assertion. For the last use \eqref{eq:Z} and
Lemma~\ref{lem:twistmass}, then subtract the nonsimple weight.
The example following Corollary~\ref{cor:original} explains why the
condition on prime divisors matters.
\end{proof}

\appendix
\section{An involution above a given prime}\label{sec:witness}

We prove Lemma~\ref{lem:field}. The sparse positive semidefinite family
and the small-norm nonresidue are due to Brox
\cite[Sections 3--4 and Appendix A.2--A.3]{Brox}, following Cogentic
\cite[Part I, Section 5]{Cogentic}. For existence at a prime it suffices
to average over a full period. This avoids the short character sum
estimate used for the algorithmic result. We also omit the ramified rows
at a cost small enough for this application.

\subsection{The target and the family of fields}
For the rest of this appendix let $p$ be a large odd prime and put
\[
   X=\log p,\qquad L=\sqrt{X\log X}.
\]
We will find a field $E$ equal to $\Q$, a real quadratic field or a
totally real biquadratic field, a degree-one unramified prime of $E$
above $p$, and a nonzero $\beta\in\OO_E$ with
\begin{equation}\label{eq:normwitness}
    \log(2|\Delta_E|)+\log|\N_{E/\Q}\beta|\ll L
\end{equation}
whose reduction there is a quadratic nonresidue. This suffices. At that
prime $T^2-\beta$ has separable irreducible reduction, so
$F=E(\sqrt\beta)$ has the required unramified quadratic completion.
The nonidentity involution over $E$ induces Frobenius. The relative
discriminant divides $(4\beta)$, hence
\[
        |\Delta_F|\le|\Delta_E|^2 4^{[E:\Q]}|\N_{E/\Q}\beta| .
\]
This uses the norm in \eqref{eq:normwitness}. Even a unit of large
archimedean height is allowed.

Choose
\[
  K_0=\ceil{e^{4L}},\qquad
  u_0=\floor{\sqrt{X/\log X}},\qquad Y_0=p^{4/u_0}.
\]
Take $K_0$ distinct odd primes $q_i$ in $[e^{5L}/2,e^{5L}]$, possible
by the prime number theorem. Consider
\[
    E_{ij}=\Q(\sqrt{q_iq_j})\quad(i\ne j),\qquad
    E_{ijk}=E_{ij}E_{ik}\quad(i,j,k\text{ distinct}).
\]
The latter fields have degree four and contain $E_{jk}$. Include
$\Q$ in the family. Every absolute field discriminant is at most
$M_0=\exp(100L)$ for large $p$. For example, the order generated by
$\sqrt{q_iq_j},\sqrt{q_iq_k}$ has discriminant
$256(q_iq_j)^2(q_iq_k)^2$. Put $Z_0=M_0^3Y_0^2<p$.

If any $q_i$ is a nonresidue, take $E=\Q$. Otherwise $p$ splits
completely in the compositum of the $\Q(\sqrt{q_i})$, since it is
unramified and its Frobenius is trivial on every generator. Choose a
prime over $p$ there, giving compatible reductions
$\pi_E:\OO_E\to\F_p$ on all fields of the family. Write $\chi$ for
the quadratic character modulo $p$, extended by zero. Suppose for a
contradiction that in every field $E$ in the family,
\begin{equation}\label{eq:trivial}
  \chi(\pi_E\beta)=1\qquad
     \big(0\ne\beta\in\OO_E,\ |\N_{E/\Q}\beta|\le Z_0\big).
\end{equation}
This includes every unit.

\subsection{Compatible characters on ideals}

For each ideal class $C$ in $E$ choose an integral ideal $\fb_C$ in the
inverse class, of norm at most $M_0$ by the Minkowski bound, taking
$\fb_1=(1)$. For each nonzero integral ideal $\fa$ define
\[
      \psi_E(\fa)=\chi(\pi_E\gamma),\qquad
      (\gamma)=\fb_{[\fa]}\fa.
\]
This is independent of the generator by \eqref{eq:trivial}. On a
principal ideal the value is the character of its generator. On any
ideal of norm at most $Z_0/M_0$ it is one.

For ideals $\fa,\fa'$ of classes $C,C'$ choose an integral ideal
$\fc$ in class $CC'$ of norm at most $M_0$. Both $\fb_C\fb_{C'}\fc$
and $\fb_{CC'}\fc$ are principal with norms at most $M_0^3$, so their
generators have character one. Applying the principal character to
\[
  (\fb_C\fa)(\fb_{C'}\fa')(\fb_{CC'}\fc)
    =(\fb_{CC'}\fa\fa')(\fb_C\fb_{C'}\fc)
\]
proves complete multiplicativity, even when one value is zero.
Also if $E'$ is one of the three quadratic subfields of $E_{ijk}=E$,
then
\begin{equation}\label{eq:compatible}
                  \psi_E(\fa\OO_E)=\psi_{E'}(\fa) .
\end{equation}
Indeed, the norm of the extension of $\fb_{[\fa]}$ from $E'$ is at
most $M_0^2$, so its character in $E$ is one. Apply multiplicativity and
compatibility of reductions to a generator of $\fb_{[\fa]}\fa$.

\subsection{Positivity on pairs}

For $i\ne j$ let
\[
       B_{ij}(n)=\sum_{\substack{0\ne\fa\subseteq\OO_{E_{ij}}\\
                                  \N\fa=n}}\psi_{E_{ij}}(\fa).
\]
These are symmetric in $i,j$, multiplicative on coprime arguments and
bounded in absolute value by $\tau_0(n)$. For odd $n$ with $p\nmid n$
restrict the indices to $I(n)=\{i:q_i\nmid n\}$. On these indices the
diagonal can be filled so the matrix is positive semidefinite with
diagonal at most $\tau_0(n)$.

To prove this consider an odd prime power $r^a\Vert n$ and put
$\sigma_i=(q_i/r)$ on $I(n)$. The prime $r$ splits in $E_{ij}$ precisely
when $\sigma_i=\sigma_j$. First suppose $\chi(r)=1$. In the split case
the two primes above $r$ have the same sign $\epsilon_{ij}$ under
$\psi_{E_{ij}}$, since their product is $(r)$. Within either sign class
of $\sigma_i$, these signs have the form $\epsilon_{ij}=t_it_j$.
In fact for three distinct indices in that class, $r$ splits completely
in $E_{ijk}$. Take the primes of the three quadratic fields lying under
a single prime $\fl$ of $E_{ijk}$ above $r$. The product of their
extensions is $(r)\fl^2$, since each other prime occurs once and $\fl$
occurs three times. Equation \eqref{eq:compatible} gives
$\epsilon_{ij}\epsilon_{ik}\epsilon_{jk}=1$. Choosing signs relative
to one reference index gives the assertion, also for classes of size
at most two.

If $\chi(r)=1$ and $a$ is odd the prime-power matrix thus has entries
$(a+1)t_it_j$ within the two classes and zero between classes. It is
positive semidefinite. If $a$ is even, its entries are $a+1$ within
each class and $1$ between classes, giving the matrix
$(1+a/2)\one\one^\top+(a/2)\sigma\sigma^\top$. These formulas follow
by summing the $a+1$ ideals in the split case or the single ideal for
even $a$ in the inert case.

If $\chi(r)=-1$, the split signs are opposite. For odd $a$ the matrix is
zero. For $a=2b$ the split sum is $1$ and the inert contribution is
$(-1)^b$. This gives $\one\one^\top$ or $\sigma\sigma^\top$. In every
case use these expressions also on the diagonal, bounded by $a+1$.
Entrywise multiplication over the prime powers proves the assertion by
the Schur product theorem. For $n=1$ use the all-ones matrix.

Consequently for every $(n,2p)=1$,
\begin{equation}\label{eq:offdiag}
   \sum_{i\ne j} B_{ij}(n)
        \ge -K_0(1+2\omega(n))\tau_0(n).
\end{equation}
Indeed the diagonal costs at most $K_0\tau_0(n)$, and at most
$2K_0\omega(n)$ ordered pairs have a deleted index.

There is extra mass for $n$ a product of $u_0$ distinct primes in
$[Y_0/2,Y_0]$. These primes avoid $2,p$ and the seed list, since
$\log Y_0=(4+o(1))L$. By \eqref{eq:trivial}, $\chi(r)=1$ for each,
and every split sign is $+1$ by the bound on small ideals. Its full
matrix has entries $1+\sigma_i\sigma_j$. Expanding the entrywise
product gives the all-ones matrix plus a positive semidefinite matrix.
Thus \eqref{eq:offdiag} improves by adding $K_0^2$ to the right for
each such $n$. All these products are at most $p^4$, and by the prime
number theorem their number is at least
\[
    \left(\frac{cY_0}{u_0\log Y_0}\right)^{u_0}\ge p^4e^{-2L}
\]
for an absolute $c>0$, since $u_0\log Y_0=4X$ and
$u_0\log(4X/c)=(1+o(1))L$. Summing \eqref{eq:offdiag} and using
$\sum_{n\le x}\tau_0(n)\le x(1+\log x)$ gives
\begin{equation}\label{eq:forced}
 \max_{i\ne j}\sum_{\substack{n\le p^4\\(n,2p)=1}}B_{ij}(n)
       \ge p^4e^{-2L}-O(p^4 X^2/K_0)\ge \tfrac12p^4e^{-2L}.
\end{equation}

\subsection{Cancellation over a full period}

Let $E=E_{ij}$ be one of the real quadratic fields, $D_E=|\Delta_E|$,
and $\psi=\psi_E$. We show uniformly for $1\le x\le p^4$ that
\begin{equation}\label{eq:period}
        \left|\sum_{\N\fa\le x}\psi(\fa)\right|
          \ll (p\sqrt x+p^2)\exp(O(L)).
\end{equation}
The class number $h_E$ and regulator $R_E$ satisfy
$h_E(1+R_E)\le\exp(O(L))$. Indeed the analytic class number formula
gives $h_E R_E\ll\sqrt{D_E}\log(2D_E)$, using the elementary bound on
the Dirichlet $L$-value at one obtained by truncation at the conductor
and partial summation. The regulator has an absolute positive lower
bound, for instance by the degree-two height bound on a fundamental
unit.

Fix a class $C$, put $\fb=\fb_C$ and $B=\N\fb$. Ideals in that class
of norm at most $x$ correspond to elements $\gamma\in\fb$ with
$0<|\N_{E/\Q}\gamma|\le Bx$ modulo multiplication by units. The summand
is $\chi(\pi_E\gamma)$. Choose the two real embeddings $\sigma_1,\sigma_2$
and a unit generator modulo signs whose first embedding exceeds one.
Exactly one representative satisfies
\[
     \sigma_1\gamma>0,\qquad
        0\le\log|\sigma_1\gamma/\sigma_2\gamma|<2R_E .
\]
Divide the latter interval into half-open pieces $[t,t+\delta)$ with
$0<\delta\le1$, using $O(1+R_E)$ pieces. On each piece use coordinates
\[
        w=(e^{-t/2}\sigma_1\gamma,\ e^{t/2}\sigma_2\gamma).
\]
The lattice image of $\fb$ has covolume $\sqrt{D_E}B$.
Its shortest length is at least $\sqrt B$, since
$|\N_{E/\Q}\gamma|/B$ is a positive integer for nonzero
$\gamma\in\fb$. The region satisfies
\[
     w_1>0,\qquad e^{-\delta}w_1<|w_2|\le w_1,\qquad
                         0<|w_1w_2|\le Bx .
\]
Its boundary consists of a bounded number of segments and monotone
hyperbola arcs with total length $O(\sqrt{Bx})$, uniformly in $t$.

Minkowski's theorem gives a nonzero lattice vector $h$ coming from
$\beta\in\fb$, of length $\ll D_E^{1/4}\sqrt B$. In particular
$|\N_{E/\Q}\beta|\ll\sqrt{D_E}B<p$ for large $p$, so $\pi_E\beta\ne0$.
The sum of $\chi(\pi_E(\gamma+j\beta))$ for $0\le j<p$ vanishes for
every $\gamma$. Comparing the original sum with a translate of its
region by $jh$ costs at most the number of lattice points in a boundary
strip of width $p|h|$. Packing disjoint disks of radius $\sqrt B/3$
around those points bounds this by
\[
  \ll\frac{\sqrt{Bx}(p|h|+\sqrt B)+(p|h|+\sqrt B)^2}{B}
       \ll D_E^{1/4}p\sqrt x+D_E^{1/2}p^2 .
\]
For the area bound cover the boundary arcs by consecutive disks of
radius comparable to the enlarged strip width. Averaging the $p$
translated sums, which vanish in aggregate, bounds the original sum by
the same quantity. Summing over pieces and classes gives
\eqref{eq:period}.

To impose $(n,2p)=1$ in the norm sum, use inclusion-exclusion over the
at most four prime ideals above $2$ and $p$. Complete multiplicativity
gives at most sixteen unrestricted sums with smaller cutoffs and
coefficients of absolute value at most one. Thus the left side of
\eqref{eq:forced} is $O(p^3\exp(O(L)))$, impossible since $L=o(\log p)$.
This proves Lemma~\ref{lem:field}.
\hfill$\square$

\section{The single-base mean estimate}\label{sec:minor}

For completeness we prove the part of Pineda Montoya's
\cite[Theorem 1.4 and Section 9]{PM} used in
Section~\ref{sec:maximal}, following the interpolation argument
there and in \cite{Jaswal}. For $\alpha$ of degree $d$, $M\ge2$
and $2\le X\le M^2$ we need
\begin{equation}\label{eq:singlemean}
             \sum_{2\le n\le M} W_n(p\le X)\ll_d HX\sqrt M .
\end{equation}
Each ideal occurs at most once. Write $n_\fp$ for its residue
order and $a_\fp=v_\fp(\alpha^{n_\fp}-1)$.
In the normal closure $E$ choose a prime $\fw$ above each $\fp$
and a Frobenius lift with image $\beta$ of $\alpha$. The lifting
observation of Lemma~\ref{lem:actions} gives
$v_\fw(\alpha^p-\beta)\ge a_\fp$ also at ramified primes.
The difference is nonzero by heights. Applying the height bound
to it and to $\alpha^{n_\fp}-1$, using
$\N\fp\ge n_\fp+1$ and $H^{-1}\ll_d1$, gives
\[
 a_\fp/H\ll_d \min\{p/\log(2p),\,M/\log(2M)\}
                        \qquad(2\le n_\fp\le M).
\]

Fix a conjugate $\beta$, an integer $Y\ge2$ and a real $u\ge1$.
We claim that over the chosen ideals with this conjugate,
$Y<p\le2Y$ and $a_\fp\ge uH$,
\begin{equation}\label{eq:dist}
                \sum\log\N\fp\ll_d Y\sqrt{\log(4Y)/u}.
\end{equation}
For a nonempty set $u\ll_d Y/\log(4Y)$. Bounded $Y$ thus cost
a bounded constant. For large $Y$ put
\[
 S=\ceil{uH},\quad B=\ceil{\sqrt{u\log(4Y)}},\quad
 C=\ceil{2S(2Y-B+1)/B},\quad R=BC .
\]
Then $2\le B\le Y/8$, $0\le4SY-R<2SB$.
Take the $4SY$ by $R$ matrix with entries
\[
 (\alpha^x b_x)^i [Z^j](x+Z)^h,\quad
 -2Y\le x<2Y,\quad 0\le j<S,\quad 0\le i<B,\quad 0\le h<C,
\]
where $b_x=\beta$ for negative $x$ and $1$ otherwise.
Rows are indexed by $(x,j)$.

A column dependence gives polynomials $P_i$ of degree below $C$,
not all zero, with $(T-x)^S\mid\sum_i(\alpha^x b_x)^i P_i(T)$
at every $x$. On the $r$ nonzero columns of polynomials form
\[
               \Psi(T)=\det\big(\alpha^{i\nu}P_i(T+\nu)\big)_
                   {0\le\nu<r,\ i:\,P_i\ne0}.
\]
Its leading coefficient is a nonzero Vandermonde determinant
times the leading coefficients. For each $x$ with $b_x$ constant
on the $r$ consecutive sites starting there, replace one column
by the sum of all columns weighted by $(\alpha^x b_x)^i$.
This scales $\Psi$ by a nonzero constant, and every entry of the
new column is divisible by $(T-x)^S$. Hence
$2S(2Y-r+1)\le\deg\Psi\le B(C-1)<2S(2Y-B+1)$, impossible.
Fix a nonzero maximal minor $\Delta$. Its expansion gives
\[
 h(\Delta)\le R\big(\log R+C\log(4Y)+(4Y+1)BH\big).
\]
Indeed integral coefficients in each product are bounded by
$(4Y)^{CR}$, the exponents of $\alpha$ have absolute value at most
$2YBR$, and those of $\beta$ lie in $[0,BR]$. Use both $\alpha$
and its reciprocal at the places of $E$.

Write $U_{x,j}$ for the rows. For each selected prime make the changes
\[
 U_{x,j}\longleftarrow U_{x,j}-
 \sum_{\ell=j}^{S-1}\binom{\ell}{j}p^{\ell-j}U_{x-p,\ell}
                    \qquad(0\le x<p,\ 0\le j<S).
\]
The resulting row is divisible by $\fw^{S-j}$ by Taylor
translation and $\alpha^p\equiv\beta\bmod\fw^S$.
These operations are invertible over the local ring since their
source rows are unchanged. Every maximal minor of the new matrix
has valuation at least $pS(S+1)/2-S(4SY-R)\ge YS^2/4$.
By multilinearity this holds for the original minor as well,
even when the row set of that minor omits some source rows.

The primes $\fw$ are distinct and $\N\fw\ge\N\fp$. Consequently
\[
 \sum\log\N\fp\ll_d\frac{h(\Delta)}{YS^2}
 \ll \frac{\log(4SY)}S+\frac{Y\log(4Y)}B+\frac{YB}u
 \ll Y\sqrt{\log(4Y)/u}.
\]
This proves \eqref{eq:dist}. Sum over the conjugates and integrate
the tail in $u$ up to $O_d(M/\log(2M))$. The range $0\le u<1$
costs $O_d(Y)$ by the elementary prime sum. Since $Y<X\le M^2$,
the resulting weight on this block is $O_d(HY\sqrt M)$.
Sum over dyadic $Y<X$ and use the individual height bound at
$p=2$ to get \eqref{eq:singlemean}.
\hfill$\square$

\medskip
\axis{Verification}
The accompanying Lean proofs
cover selected finite identities and inequalities. The asymptotic
arguments and number-field proofs are informal. This preprint has
not been refereed.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\bibitem{Ankeny}
N.\ C. Ankeny,
\href{https://doi.org/10.2307/1969420}{The least quadratic non residue},
\emph{Ann. of Math.} (2) \textbf{55} (1952), 65--72.

\bibitem{Artin}
L. Alp\"oge, an anonymous collaborator and Claude,
\href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/further/statements/ArtinGeneralizedRiemannHypothesis.lean}{Regularized Artin GRH},
project 14, further statement extracted by A. Sutherland,
\href{https://math.mit.edu/~drew/alpoge-anon-claude/further/index.html\#ArtinGeneralizedRiemannHypothesis}{verification record}, 16 December 2026.

\bibitem{Fields}
L. Alp\"oge, an anonymous collaborator and Claude,
\href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/statements/AbcInequalityFields.lean}{Number-field $abc$ inequalities},
project 13, revision 91ea0fd, third conjunct of \texttt{AbcInequalityFields.Statement},
\href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/13-abc-number-fields/index.html}{verification record for the separate proof}, December 2026.

\bibitem{BGH}
Y. Bilu, S. Gun and H. Hong,
\href{https://arxiv.org/abs/2108.09857v5}{Uniform explicit Stewart's theorem
on prime factors of linear recurrences},
\emph{Acta Arith.} \textbf{206} (2022), 223--243.
Numbering follows arXiv:2108.09857v5.

\bibitem{Brox}
J. Brox,
\href{https://github.com/JoseBrox/Factoring_after_Google/blob/main/papers/quadratic_nonresidues.pdf}{Deterministic quadratic nonresidue construction},
\emph{Factoring after Google}, version 0.1.0, 25 November 2026, CC BY 4.0.

\bibitem{Cogentic}
Cogentic,
\href{https://github.com/google-research/google-research/blob/master/cogentic_research_papers/deterministic_factoring_l34/paper.pdf}{Unconditional deterministic subexponential integer factoring and
quadratic nonresidue construction}, Google Research, 2026, CC BY 4.0.

\bibitem{FL}
K. Ford and F. Luca,
\href{https://math.colgate.edu/~integers/a7int2009/a7int2009.pdf}{The
number of solutions of $\lambda(x)=n$},
\emph{Integers} \textbf{11A} (2011), Article 9.

\bibitem{Gallagher}
P.\ X. Gallagher,
\href{https://doi.org/10.4064/aa-18-1-77-81}{A larger sieve},
\emph{Acta Arith.} \textbf{18} (1971), 77--81.

\bibitem{HB}
D.\ R. Heath-Brown,
\href{https://doi.org/10.4064/aa-72-3-235-275}{A mean value estimate
for real character sums},
\emph{Acta Arith.} \textbf{72} (1995), 235--275.

\bibitem{Jaswal}
M. Jaswal,
\href{https://hexagonmath.org/pdf/2612.00638v1}{The largest prime factor
of $a^n-b^n$ exceeds $n^{3/2-\varepsilon}$ for almost all $n$},
Hexagon 2612.00638v1, December 2026.

\bibitem{LLS}
Y. Lamzouri, X. Li and K. Soundararajan,
\href{https://arxiv.org/abs/1309.3595}{Conditional bounds for the least
quadratic non-residue and related problems},
\emph{Math. Comp.} \textbf{84} (2015), 2391--2412.

\bibitem{Mollin}
R.\ A. Mollin,
\href{https://www.routledge.com/Algebraic-Number-Theory/Mollin/p/book/9781032919829}{\emph{Algebraic Number Theory}},
2nd ed., CRC Press, 2011, pp.\ 288--289.

\bibitem{MV}
H.\ L. Montgomery and R.\ C. Vaughan,
\href{https://personal.science.psu.edu/rcv4/personal/Publications/large_sieve.pdf}{The large sieve},
\emph{Mathematika} \textbf{20} (1973), 119--134.

\bibitem{ERH}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{The extended Riemann hypothesis for Dedekind zeta functions},
preprint, 11 December 2026. See also the
\href{https://github.com/openai/math/blob/main/lean/docs/384.md}{formal statement guide}.

\bibitem{PM}
S. Pineda Montoya,
\href{https://hexagonmath.org/pdf/2612.01833v1}{Large rational primes
below primitive divisors of algebraic powers},
Hexagon 2612.01833v1, December 2026.

\bibitem{PMbig}
S. Pineda Montoya,
\href{https://hexagonmath.org/pdf/2612.02055v1}{Large primitive prime factors of
cyclotomic values and Stewart's 1977 conjecture},
Hexagon 2612.02055v1, December 2026.

\bibitem{PMsimple}
S. Pineda Montoya,
\href{https://hexagonmath.org/pdf/2612.02704v1}{Small multiplicities in
homogeneous cyclotomic values},
Hexagon 2612.02704v1, December 2026.

\bibitem{Schinzel}
A. Schinzel,
\href{https://doi.org/10.4064/aa-32-3-245-274}{Abelian binomials,
power residues and exponential congruences},
\emph{Acta Arith.} \textbf{32} (1977), 245--274.

\bibitem{Siegel}
C.\ L. Siegel,
\href{https://doi.org/10.4064/aa-1-1-83-86}{\"Uber die Classenzahl
quadratischer Zahlk\"orper},
\emph{Acta Arith.} \textbf{1} (1935), 83--86.

\bibitem{Stark}
H.\ M. Stark,
\href{https://geodesic.mathdoc.fr/item/IM_1974__23_142257/}{Some
effective cases of the Brauer--Siegel theorem},
\emph{Invent. Math.} \textbf{23} (1974), 135--152.

\bibitem{Stewart}
C.\ L. Stewart,
\href{https://doi.org/10.1007/s11511-013-0105-y}{On divisors of Lucas
and Lehmer numbers},
\emph{Acta Math.} \textbf{211} (2013), 291--314.
The published Lemma 3.1 corresponds to Lemma 5 of
\href{https://arxiv.org/abs/1008.1274}{arXiv:1008.1274}.

\bibitem{TZ}
J. Thorner and A. Zaman,
\href{https://doi.org/10.2140/ant.2019.13.1039}{A unified and improved
Chebotarev density theorem},
\emph{Algebra Number Theory} \textbf{13} (2019), 1039--1068.

\bibitem{Weil}
A. Weil,
\href{https://pmc.ncbi.nlm.nih.gov/articles/PMC1079093/}{On some exponential sums},
\emph{Proc. Natl. Acad. Sci. USA} \textbf{34} (1948), 204--207.

\bibitem{Yu}
K. Yu,
\href{https://doi.org/10.1007/s11511-013-0106-x}{$p$-adic logarithmic
forms and a problem of Erd\H{o}s},
\emph{Acta Math.} \textbf{211} (2013), 315--382.
\end{thebibliography}
\end{document}